\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  10pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{mathrsfs}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=19mm]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdftitle={Second-Order Cesàro Averages of Pair Singular Series for Irreducible Quadratic Polynomials},
  pdfauthor={Valerio Piattelli and Jasper Reichardt},
  pdfcreator={LaTeX via pandoc}}

\author{}
\date{}

\begin{document}
\setlength{\emergencystretch}{3em}
\sloppy

\section{Second-Order Cesàro Averages of Pair Singular Series for
Irreducible Quadratic
Polynomials}\label{second-order-cesuxe0ro-averages-of-pair-singular-series-for-irreducible-quadratic-polynomials}

\noindent\textbf{Valerio Piattelli and Jasper Reichardt}\footnote{This typeset edition carries the byline
agreed by both authors in December 2026. The canonical text, the Markdown source Rev.213 of 2 December 2026
(SHA-256 \texttt{b0cd6e7dc9d529e84f367ff1aa7a8b749d67f5d5653e585c9861cd47badd1ad7}), is unchanged.
The proof is due to V.~Piattelli.}\par
\vspace{0.4em}

\emph{Revised manuscript, 2 December 2026 (Rev.213). Based on the frozen
V2 source and the ratified G1--G10 formalization dossier. Final version
of the conservative manuscript revision, prepared for subsequent human
specialist assessment; see the verification statement below.}

\subsection{Abstract}\label{abstract}

For an admissible irreducible quadratic polynomial \(f\in\mathbb Z[t]\),
we study the second-order triangular Cesàro average of its normalized
pair singular series. We establish a fixed-modulus limit together with a
summable bound, and derive an asymptotic expansion with an explicit
constant: \[
W_f(H)=-\frac{\log H}{2\mathfrak S_f}+C_f^\star+O_{f,A}\bigl((\log\log H)^{-A}\bigr)
\] for every fixed \(A>0\) and integers \(H\ge16\). The result treats
quadratic polynomials with non-square discriminant of either sign. The
argument combines an exact local Fourier decomposition, estimates for
moving moduli, bilinear exponential sums and a geometric analysis of
quadratic-form representations. The statement concerns singular-series
averages, rather than the primality of polynomial values.

\subsection{Introduction and relation to earlier
work}\label{introduction-and-relation-to-earlier-work}

The singular series associated with the simultaneous congruence
conditions for \(f(t)\) and \(f(t+d)\) supplies the local factor in the
corresponding Hardy--Littlewood/Bateman--Horn heuristic {[}HL, BH{]}.
Averaging this local arithmetic quantity is a distinct, unconditional
problem, and does not itself establish the existence of infinitely many
prime values of \(f\).

Classical work on singular-series averages, including
Friedlander--Goldston, Montgomery--Soundararajan and
Goldston--Suriajaya, provides a background for second-order Cesàro and
related weighted means of prime-pair series {[}FG, MS, GS1, GS2{]}. A
closely related series of 2026 research preprints and drafts by J.
Reichardt {[}Re1--Re5{]} studies the pair singular series of polynomial
values. In the present notation that series is
\(\mathfrak S_f^2\,PR_f(h)\), and the Cesàro sum of {[}Re1, Conjecture
1{]} equals \(\mathfrak S_f^2\,W_f(H)\) for integers \(H\); Theorem 2
therefore gives that conjecture, for the polynomials considered here and
along integers \(H\), with \(A_f=\mathfrak S_f^2\,C_f^\star\). For monic
irreducible quadratics, {[}Re3{]} proves the logarithmic leading term
unconditionally and the constant term under a hypothesis on weighted
Weyl sums (Hypothesis W there); the draft {[}Re5, Theorems 5 and 8{]}
gives power savings on further ranges: \(H^{0.47}<u\le H^{0.53}\) (with
the contribution above \(H^{0.47}\) handled using {[}Re3{]}), and, for
negative discriminants, \(u\le H^{1/3-c}\) for fixed \(c>0\) in the
range of Theorem 8. These bounds do not cover a neighbourhood of
\(u=H^{1/3}\). On the central scale \(MK/H\in[L^{-20},L^{20}]\),
\(M\asymp H^\alpha\) gives \(\theta=\alpha/(1-\alpha)+O(\log L/\log H)\)
for fixed \(\alpha<1\); thus \(\alpha=1/3\) corresponds to \(\theta\)
close to \(1/2\), treated by the row route of §6 (with the priorities of
Proposition 8.1). This is a correspondence of scales, not an
identification of individual summands. The present statement concerns an
unconditional constant term with a quantitative remainder, for
admissible irreducible quadratics in \(\mathbb Z[t]\), monic or not,
with non-square discriminant of either sign. References {[}Re1--Re5{]}
are cited in their available form as research preprints and drafts.

The proof first isolates the diagonal and fixed-modulus contributions,
then partitions the moving-modulus range into regions controlled by
bilinear estimates or estimates along quadratic-form rows. Both signs of
the discriminant require the same arithmetic bounds but different
geometric bookkeeping. The detailed hypotheses and tools are stated
below. We retain the technical derivations and explicit parameter
constraints so that all claimed uniformities can be checked directly.

\subsection{Research process, use of AI tools and verification
status}\label{research-process-use-of-ai-tools-and-verification-status}

This manuscript was developed with substantial assistance from large
language models, including OpenAI ChatGPT and Anthropic Claude. Their
contributions included the drafting and revision of mathematical
arguments, checks of identities and estimates, literature comparison,
computational diagnostics, and preparation of the text. The author
guided the research objectives and editorial decisions but is not a
specialist in analytic number theory and has not independently verified
every technical step of the proof. The manuscript has undergone
AI-assisted critical reviews and a Lean formalization (G1--G10,
certified at project level CL-C on 2 December 2026). The terminal formal
statements \texttt{MersenneV5D.Next.g10\_Theorem2} and
\texttt{g10\_Theorem2\_corollary} establish the stated asymptotic and
its corollary conditional on four explicit propositions representing
restricted forms of the published results {[}NT, Corollary 3{]}, {[}MM,
Theorem 2{]}, {[}BG, Theorem 3{]} and {[}FS, Lemma 2.2, integer
cutoff{]}. These propositions are assumptions of the formal theorem, not
additional kernel axioms; they have not themselves been proved in Lean.
The audited standard axioms are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The mathematical
argument uses published results rather than new conjectural hypotheses;
the formal certification is conditional on the four inputs and is not a
claim of fully internal kernel verification of the literature. Some
auxiliary correspondences are established by mathematical/documentary
attestations or alternative formal routes, rather than literal
proof-term identity. The authenticated build and proof-term audit used
Lean v4.36.0-rc2 and Mathlib commit
\texttt{9d581dfff2e41de989072ea63abf3daf69311520}. Independent
reproduction of the complete distributable repository and human
specialist review remain pending. No human specialist has yet assessed
the full argument. The author takes responsibility for the decision to
circulate this manuscript and for accurately disclosing its development
and current verification status.

\subsection{0. Conventions}\label{conventions}

\begin{itemize}
\tightlist
\item
  \textbf{Constants.} \(C_f\), \(c_f\) denote positive constants
  depending only on \(f\), the fixed auxiliary choices of §1.2 (special
  set, modulus, class representatives, sectors, smooth partition),
  \(\sigma\) and \(\varepsilon_0\). Their values may change from line to
  line. \(c_*\) and \(C\) denote absolute constants.
\item
  \textbf{Thresholds.} ``For \(H\ge H_0\)'' means for all \(H\) beyond a
  threshold \(H_0=H_0(f,\sigma,\varepsilon_0)\). That threshold is the
  maximum of the finitely many thresholds named in the text. All of them
  are listed in §11.2 (conditions c1--c28), each with its principal use
  locations (consequences used elsewhere are recorded in the entries of
  §11.2) and with a proof that it holds for all sufficiently large
  \(H\); it is very large. For fixed computable auxiliary choices and
  parameters, and effective constants in the cited estimates, \(H_0\) is
  effective in principle (no Siegel-type bound is used; the conductor of
  \(L(s,\chi_{D_0})\) is fixed). This is not a claim of an extracted
  Lean algorithm or a computed threshold. It has not been computed,
  because \(C_f\), the constant \(c_{\mathrm{FS}}\) of {[}FS, Lemma
  2.2{]} at \(\varepsilon_{\mathrm{FS}}=1/16\) and the implied constant
  of {[}NT{]} were not extracted.
\item
  \textbf{Notation.}

  \begin{itemize}
  \tightlist
  \item
    \(e(t)=e^{2\pi it}\) and \(e_q(t)=e(t/q)\).
  \item
    \(\bar u\) is a modular inverse, the modulus being indicated or
    clear.
  \item
    \(\tau,\omega,\Omega,\mu\) are the usual arithmetic functions.
  \item
    \(\overline B_2(t)=\{t\}^2-\{t\}+\tfrac16\) is the periodic
    Bernoulli function. It is continuous, 1-Lipschitz and takes values
    in \([-\frac1{12},\frac16]\).
  \end{itemize}
\item
  \textbf{Sums} over \(j\) are over nonzero integers unless stated
  otherwise.
\end{itemize}

\subsection{1. Objects and statements}\label{objects-and-statements}

\subsubsection{1.1 The canonical object}\label{the-canonical-object}

Let \(f(t)=at^2+bt+c\in\mathbb Z[t]\) be irreducible over \(\mathbb Q\)
and admissible, i.e.~\(r_p:=\#\{t\bmod p:f(t)\equiv0\}<p\) for every
prime \(p\). Put \(\Delta=b^2-4ac\); it is not a square. For
\(d\in\mathbb Z\) and a prime \(p\) let
\[\kappa_p(d)=\#\{t\bmod p:\ f(t)\equiv f(t+d)\equiv0\pmod p\},\]
\[PR_{f,p}(d)=\frac{p\,(p-2r_p+\kappa_p(d))}{(p-r_p)^2},\] For
\(d\in\mathbb Z\setminus\{0\}\) define the global product
\[PR_f(d)=\prod_pPR_{f,p}(d).\] For each fixed \(d\ne0\) this product
converges absolutely (Lemma 2.1); the global product for \(d=0\)
diverges and is not used below. The local quantities \(\kappa_p(d)\) and
\(PR_{f,p}(d)\) remain defined for every \(d\in\mathbb Z\). Put
\[\mathfrak S_f=\prod_p\frac{1-r_p/p}{1-1/p}\quad(\text{natural order}),\qquad W_f(H)=\sum_{1\le d<H}\bigl(1-\frac dH\bigr)\bigl(PR_f(d)-1\bigr)\qquad(H\in\mathbb Z_{\ge2}).\]
These definitions are used throughout.

\textbf{Normalisation \(a>0\).} Replacing \(f\) by \(-f\) leaves every
root set modulo every prime unchanged. Hence it leaves \(r_p\),
\(\kappa_p\), \(PR_f\), \(\mathfrak S_f\) and \(W_f\) unchanged. We
assume \(a>0\) throughout.

\subsubsection{1.2 Fixed auxiliary
choices}\label{fixed-auxiliary-choices}

\begin{itemize}
\tightlist
\item
  \textbf{Special set and modulus.} Fix a finite set
  \(\mathcal S_f\supseteq\{2,3\}\cup\{p:p\mid a\Delta\}\), and let
  \(D_0\) be the fundamental discriminant of \(\Delta\). Fix \(Q_f\ge1\)
  supported on \(\mathcal S_f\) and divisible by
  \(\operatorname{rad}(\mathcal S_f)\) and by \(|D_0|\).
\item
  \textbf{Prime types.} A prime \(p\notin\mathcal S_f\) is
  \emph{regular}. It is \emph{regular split} if \((\Delta/p)=1\) and
  \emph{regular inert} if \((\Delta/p)=-1\). Every regular prime
  satisfies \(p\ge5\) and \(p\nmid a\Delta\).
\item
  \textbf{Active integers.} \(\mathscr S\) is the set of squarefree
  positive integers all of whose prime factors are regular split;
  \(1\in\mathscr S\). Every element of \(\mathscr S\) is coprime to
  \(Q_f\), \(a\) and \(\Delta\).
\end{itemize}

\subsubsection{1.3 Statements}\label{statements}

Theorem 1 is stated in §3.

\textbf{Theorem 2.} There is a real constant \(C^\star_f\), given by
(11.1), such that for every fixed \(\sigma\in(0,\frac1{100})\) and
\(\varepsilon_0>0\),
\[W_f(H)=-\frac{\log H}{2\mathfrak S_f}+C^\star_f+O_{f,\sigma,\varepsilon_0}\bigl((\log\log H)^{-2\varepsilon_0}\bigr)\qquad(H\in\mathbb Z,\ H\ge16).\]
In particular, for every \(A>0\) one has
\(W_f(H)=-\frac{\log H}{2\mathfrak S_f}+C^\star_f+O_{f,A}((\log\log H)^{-A})\)
for all integers \(H\ge16\): take \(\varepsilon_0=A/2\) and any fixed
\(\sigma\). The implied constant depends on \(A\); no uniformity in
\(A\) is claimed. This holds for both signs of \(\Delta\).

(For \(H\ge16\) one has \(\log\log H>1\). The proof gives the bound for
\(H\ge H_0(f,\sigma,\varepsilon_0)\); the finitely many integers
\(16\le H<H_0\) are absorbed into the implied constant, since the left
side is finite for each \(H\) and
\((\log\log H)^{-2\varepsilon_0}\ge(\log\log H_0)^{-2\varepsilon_0}>0\)
there.)

\textbf{Quantitative scope.} The present argument is purely asymptotic
and does not provide a numerically useful finite-range estimate. In
particular, condition c3, used to control the bilinear cells, can by
itself force \(L=\log(2H)\) to be extremely large: for the illustrative
fixed choices \(\sigma=0.005\) and \(\varepsilon_0=0.1\), its numerical
threshold is approximately \(L=7.4\times10^{30}\), equivalently
\(\log H\approx7.4\times10^{30}\). This is \textbf{not} an evaluated
global threshold \(H_0\): the latter must also satisfy conditions
c1--c28 and depends on constants not extracted here; the threshold may
be substantially larger for other choices of parameters. The large value
of this proof threshold is not a claim about the smallest \(H\) for
which the asymptotic formula itself could hold.

\subsection{2. Local algebra and the exact
decomposition}\label{local-algebra-and-the-exact-decomposition}

\subsubsection{2.1 Local factors}\label{local-factors}

\textbf{Lemma 2.1.}

\begin{itemize}
\tightlist
\item
  \textbf{(a)} Let \(p\nmid2a\Delta\). Then \(r_p=1+(\Delta/p)\) and
  \(\kappa_p(0)=r_p\). For \(d\not\equiv0\pmod p\):
  \(\kappa_p(d)\in\{0,1\}\), and
  \(\kappa_p(d)=1\iff a^2d^2\equiv\Delta\pmod p\).
\item
  \textbf{(b)} At a regular split prime put
  \(G_p=\frac{p(p-4)}{(p-2)^2}\), \(g_1(p)=\frac2{p-4}\),
  \(g_2(p)=\frac1{p-4}\). Then \(PR_{f,p}(d)/G_p\) equals:

  \begin{itemize}
  \tightlist
  \item
    \(1+g_1(p)\) if \(p\mid d\);
  \item
    \(1+g_2(p)\) if \(p\mid a^2d^2-\Delta\) and \(p\nmid d\);
  \item
    \(1\) otherwise.
  \end{itemize}

  At a regular inert prime \(PR_{f,p}(d)=1\); put \(G_p=1\) there.
  Moreover \(\gcd(d,a^2d^2-\Delta)\mid\Delta\).
\item
  \textbf{(c)} For every prime \(p\):
  \(\frac1p\sum_{d\bmod p}PR_{f,p}(d)=1\), and
  \(PR_{f,p}(0)(1-\frac1p)=\frac{p-1}{p-r_p}\).
\end{itemize}

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  \textbf{(a)} A common root \(t\) of \(f(t)\) and \(f(t+d)\) satisfies
  \(d(2at+ad+b)\equiv0\). If \(d\not\equiv0\), then \(2at\equiv-ad-b\).
  Substituting into \(4af(t)=(2at+b)^2-\Delta\) gives
  \(a^2d^2\equiv\Delta\), and the root is then unique. The converse is
  direct. The formula for \(r_p\) is the discriminant criterion.
\item
  \textbf{(b)} Substitute (a) into the definition, using \(r_p=2\) at
  split primes and \(r_p=0\) at inert primes.
\item
  \textbf{(c)} Counting ordered pairs of roots by their difference gives
  \(\sum_d\kappa_p(d)=r_p^2\). Then
  \(\frac1p\sum_dPR_{f,p}(d)=\frac{p(p-2r_p)+r_p^2}{(p-r_p)^2}=1\). The
  last identity is (b) at \(d=0\), or a direct computation.
  \ensuremath{\blacksquare}
\end{itemize}

\textbf{Convergence.} Since \(\prod_pG_p\) converges
(\(G_p=1-\frac4{(p-2)^2}\)), and for fixed \(d\ne0\) only finitely many
regular primes divide \(d(a^2d^2-\Delta)\), the product \(PR_f(d)\)
converges absolutely. Put
\[G_{\mathrm{reg}}=\prod_{p\ \mathrm{regular}}G_p,\qquad P_{\mathrm{spec}}(d)=\prod_{p\in\mathcal S_f}PR_{f,p}(d),\qquad P_f(0)=\prod_{p\in\mathcal S_f}\frac p{p-r_p}.\]

\(P_{\mathrm{spec}}\) is nonnegative, bounded and periodic modulo
\(Q_f\) (each factor depends on \(d\bmod p\)). Moreover
\(P_{\mathrm{spec}}(0)=P_f(0)\) and
\(\frac1{Q_f}\sum_{d\bmod Q_f}P_{\mathrm{spec}}(d)=1\), by Lemma 2.1(c)
and the CRT. Its unnormalised transform is
\[\widehat P(t)=\sum_{s\bmod Q_f}P_{\mathrm{spec}}(s)e_{Q_f}(-ts).\] It
is even, because \(P_{\mathrm{spec}}\) is even
(\(\kappa_p(-d)=\kappa_p(d)\)), and \(|\widehat P|\le Q_f\).

\textbf{Multiplicative functions.}

\begin{itemize}
\tightlist
\item
  Extend \(g_1,g_2\) multiplicatively to \(\mathscr S\) and by \(0\)
  elsewhere. Put \(a_f(m)=mg_1(m)\) and
  \(h(k)=kg_2(k)=\prod_{p\mid k}\frac p{p-4}\) for \(k\in\mathscr S\).
\item
  Put \(\lambda(p)=\frac4{p-4}\) at regular split \(p\), extended
  multiplicatively to \(\mathscr S\), so that \(h=1*\lambda\) on
  \(\mathscr S\).
\item
  \(\mathcal R(k)=\{\nu\bmod k:a^2\nu^2\equiv\Delta\}\) and
  \(\rho(k)=\#\mathcal R(k)=2^{\omega(k)}\) for \(k\in\mathscr S\). Put
  \(b_f(k)=h(k)\rho(k)\); then \(b_f=a_f\) on \(\mathscr S\).
\end{itemize}

\subsubsection{2.2 The diagonal
coefficients}\label{the-diagonal-coefficients}

\textbf{Lemma 2.2.}

\begin{itemize}
\tightlist
\item
  \textbf{(a)} \(a_f=(1*\chi_{D_0})*e_f\) with
  \(\sum_d|e_f(d)|d^{-3/4}<\infty\).
\item
  \textbf{(b)}
  \(A_f(x):=\sum_{m\le x}a_f(m)=C_{\mathcal A}x+O_f(x^{3/4})\).
\item
  \textbf{(c)}
  \(\sum_{m<H}\frac{a_f(m)}m=C_{\mathcal A}\log H+\gamma_{\mathcal A}+O_f(H^{-1/4})\),
  where
  \(\gamma_{\mathcal A}:=C_{\mathcal A}+\int_1^\infty (A_f(t)-C_{\mathcal A}t)t^{-2}\,dt\).
\item
  \textbf{(d)} \(G_{\mathrm{reg}}P_f(0)C_{\mathcal A}=1/\mathfrak S_f\).
\end{itemize}

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  \textbf{(a)} Compare Euler factors with \(X=p^{-s}\).

  \begin{itemize}
  \tightlist
  \item
    At regular split \(p\):
    \(\sum_\nu e_f(p^\nu)X^\nu=(1+a_f(p)X)(1-X)^2\), so \(e_f(p^\nu)\)
    vanishes for \(\nu\ge4\) and is \(O(1/p)\) for \(\nu=1\).
  \item
    At regular inert \(p\): the factor is \((1-X^2)\).
  \item
    At the finitely many special primes the factor is
    \((1-X)(1-\chi_{D_0}(p)X)\).
  \end{itemize}

  Hence \(\sum|e_f(d)|d^{-s}\) converges for \(\Re s>\frac12\).
\item
  \textbf{(b)} Write
  \(\sum_{n\le y}(1*\chi_{D_0})(n)=L(1,\chi_{D_0})y+O_f(y^{1/2})\)
  (hyperbola method) and convolve with \(e_f\):

  \begin{itemize}
  \tightlist
  \item
    the error is
    \(\ll x^{1/2}\sum_{d\le x}|e_f(d)|d^{-1/2}\ll x^{3/4}\);
  \item
    completing the main coefficient costs
    \(x\sum_{d>x}|e_f(d)|/d\ll x^{3/4}\).
  \end{itemize}
\item
  \textbf{(c)} Abel summation from (b) gives the stated integral
  definition, which converges absolutely since
  \(E(t):=A_f(t)-C_{\mathcal A}t=O_f(t^{3/4})\). The term \(m=H\) is
  \(O(H^{-1+o(1)})\). For comparison with the Dirichlet-series
  convention, for real \(s>1\) partial summation gives
  \(\mathcal A_f(s)=s\int_1^\infty A_f(t)t^{-s-1}dt=C_{\mathcal A}/(s-1)+C_{\mathcal A}+s\int_1^\infty E(t)t^{-s-1}dt\),
  with \(\mathcal A_f(s)=\sum_m a_f(m)m^{-s}\). Dominated convergence as
  \(s\downarrow1\) identifies the finite part with the integral
  definition. This last identification is a mathematical observation,
  not needed in the formal diagonal proof.
\item
  \textbf{(d)} \(C_{\mathcal A}=\prod_p(1-\frac1p)\mathcal A_{f,p}(1)\)
  in natural order; this is legitimate by the prime number theorem in
  progressions modulo \(|D_0|\). Prime by prime:

  \begin{itemize}
  \tightlist
  \item
    regular split:
    \((1-\frac1p)\frac{p-2}{p-4}G_p=\frac{p-1}{p-2}=\mathfrak S_{f,p}^{-1}\);
  \item
    regular inert: \((1-\frac1p)\cdot1\cdot1=\mathfrak S_{f,p}^{-1}\);
  \item
    special: \((1-\frac1p)\cdot\frac p{p-r_p}=\mathfrak S_{f,p}^{-1}\).
    \ensuremath{\blacksquare}
  \end{itemize}
\end{itemize}

\subsubsection{2.3 Divisor expansion and the triangular Fourier
identity}\label{divisor-expansion-and-the-triangular-fourier-identity}

\textbf{Lemma 2.3 (divisor expansion).} For every integer \(d\ne0\),
\[PR_f(d)=G_{\mathrm{reg}}P_{\mathrm{spec}}(d)\sum_{\substack{m\mid d\\ m\in\mathscr S}}g_1(m)\sum_{\substack{k\mid a^2d^2-\Delta\\ k\in\mathscr S,\ (m,k)=1}}g_2(k).\tag{2.16b}\]

\emph{Proof.} By Lemma 2.1(b), \(PR_{f,p}(d)/G_p=\sum g_1(m_p)g_2(k_p)\)
at every regular split prime. The sum runs over \(m_p\mid(p,d)\) and
\(k_p\mid(p,a^2d^2-\Delta)\) with \(m_pk_p\mid p\); the case
\(m_p=k_p=p\) cannot occur because \(p\nmid\Delta\). Multiply over the
finitely many regular split primes dividing \(d(a^2d^2-\Delta)\); every
other regular factor equals \(G_p\). \ensuremath{\blacksquare}

For coprime \(m,k\in\mathscr S\) put \(q=mkQ_f\) and
\[h_{m,k}(d)=P_{\mathrm{spec}}(d)\mathbf 1_{m\mid d}\mathbf 1_{k\mid a^2d^2-\Delta}.\]
This function is even and \(q\)-periodic, with
\(\widehat h_{m,k}(0)=Q_f\rho(k)\) and
\(h_{m,k}(0)=P_f(0)\mathbf 1_{k=1}\) (CRT, and \(k\nmid\Delta\) for
\(k>1\)).

\textbf{Lemma 2.4 (triangular Fourier identity; per-point expansion).}
Let \(q\ge1\) and let \(H\ge1\) be an integer.

\begin{itemize}
\tightlist
\item
  \textbf{(i) Per-point expansion (no symmetry hypothesis).} For every
  \(r\in\mathbb Z\) put
  \[\beta_q(r,H)=\frac q{2H}\bigl[\overline B_2\bigl(\frac rq\bigr)-\overline B_2\bigl(\frac{r+H}q\bigr)\bigr].\]
  Then
  \[\beta_q(r,H)=\frac q{4\pi^2H}\sum_{j\ne0}\frac{1-e(-jH/q)}{j^2}\,e_q(-jr),\tag{2.16c}\]
  the series converging absolutely. For every \(J\ge4\) the part of
  (2.16c) with \(|j|>J\) has modulus at most \(\frac q{\pi^2HJ}\).
  Moreover \(|\beta_q(r,H)|\le\min\bigl(\frac q{8H},\frac12\bigr)\).
\item
  \textbf{(ii) Aggregated identity (needs evenness).} Let \(h\) be even
  and \(q\)-periodic, with
  \(\widehat h(j)=\sum_{r\bmod q}h(r)e_q(-jr)\). Then
  \[\sum_{1\le d<H}\bigl(1-\frac dH\bigr)h(d)=\frac{\widehat h(0)H}{2q}-\frac{h(0)}2+\mathrm{Osc}_h(H),\qquad \mathrm{Osc}_h(H)=\frac q{4\pi^2H}\sum_{j\ne0}\frac{\widehat h(j)}{j^2}\bigl(1-e(-jH/q)\bigr),\tag{2.16a}\]
  with an absolutely convergent series.
\item
  \textbf{(iii) Per-point form of \(\mathrm{Osc}_h\).} For every
  \(q\)-periodic \(h\), even or not,
  \[\mathrm{Osc}_h(H)=\sum_{r\bmod q}h(r)\,\beta_q(r,H).\tag{2.16a$'$}\]
\item
  \textbf{(iv) Evenness cannot be dropped in (ii).} For \(q=3\), \(H=2\)
  and \(h=\mathbf 1_{r\equiv1\,(3)}\) (not even), the left side of
  (2.16a) is \(\frac12\), while the right side is
  \(\frac13-0+\beta_3(1,2)=\frac13-\frac16=\frac16\).
\end{itemize}

So the first equality in (2.16a) is used only for even functions (the
functions \(h_{m,k}\) below, including
\(h_{m,1}=P_{\mathrm{spec}}\mathbf 1_{m\mid\cdot}\), in Proposition 2.5;
§9 uses only the definition of \(\mathrm{Osc}_{m,1}\) and (2.16a\('\))),
while (2.16c) and (2.16a\('\)) are valid for arbitrary \(q\)-periodic
weights. This distinction matters in §5.2, where sums over non-symmetric
subsets of roots occur.

\emph{Proof.} \textbf{(i)} The Fourier series
\(\overline B_2(u)=\frac1{2\pi^2}\sum_{n\ne0}\frac{e(nu)}{n^2}\)
converges absolutely and uniformly in \(u\). Hence
\[\beta_q(r,H)=\frac q{2H}\cdot\frac1{2\pi^2}\sum_{n\ne0}\frac{e(nr/q)\bigl(1-e(nH/q)\bigr)}{n^2},\]
and the substitution \(n=-j\) gives (2.16c). For the tail bound with
real \(J\ge4\), put \(a_0=\lfloor J\rfloor+1\ge5\) (local notation).
Pair the positive and negative frequencies. The tail is \(q/(2\pi^2H)\)
times the difference of the cosine tails
\(T_{a_0}(u)=\sum_{n\ge a_0}\cos(nu)/n^2\) at \(u=2\pi r/q\) and
\(u=2\pi(r+H)/q\). The following cosine-tail estimate is used:
\(S_{a_0}:=\sum_{n\ge a_0}n^{-2}\le1/(a_0-1/2)\) and
\(S_{a_0}+T_{a_0}(u)\ge1/[a_0(a_0-1/2)]\) for every real \(u\). The
first inequality follows by telescoping from
\(n^{-2}<(n-\frac12)^{-1}-(n+\frac12)^{-1}\). For the second,
\(\frac{1+\cos\vartheta}{n^2}+\frac{1+\cos2\vartheta}{(2n)^2}=\frac1{2n^2}+\frac{(1+\cos\vartheta)^2}{2n^2}\)
for real \(\vartheta\). Take \(\vartheta=nu\) for \(a_0\le n<2a_0\): the
indices \(n\) and \(2n\) are pairwise distinct and every term of
\(S_{a_0}+T_{a_0}(u)=\sum_{n\ge a_0}(1+\cos nu)/n^2\) is nonnegative,
so, by \(n^{-2}>n^{-1}-(n+1)^{-1}\),
\(S_{a_0}+T_{a_0}(u)\ge\sum_{a_0\le n<2a_0}\frac1{2n^2}\ge\frac1{4a_0}\ge\frac1{a_0(a_0-1/2)}\),
since \(a_0\ge5\). Since \(T_{a_0}(u)\le S_{a_0}\), the oscillation is
at most \(2S_{a_0}-1/[a_0(a_0-1/2)]\le2/a_0\le2/J\). This proves the
claimed bound, without the invalid absolute-tail inequality
\(\sum_{|j|>J}j^{-2}\le2/J\) for general real \(J\). For the size bound:
\(\overline B_2\) takes values in \([-\frac1{12},\frac16]\) and is
\(1\)-Lipschitz, so
\(|\overline B_2(u)-\overline B_2(u')|\le\min(\frac14,|u-u'|)\); with
\(|u-u'|=H/q\) this gives
\(|\beta_q(r,H)|\le\frac q{2H}\min(\frac14,\frac Hq)=\min(\frac q{8H},\frac12)\).

\textbf{(ii)} Inversion gives
\(h(d)=q^{-1}\sum_{j\bmod q}\widehat h(j)e_q(jd)\). Let
\(T_H(z)=\sum_{d=1}^{H-1}(1-d/H)z^d\). Then \(T_H(1)=\frac{H-1}2\). For
\(z\ne1\), from \(\sum_{d=1}^{H-1}z^d=\frac{z-z^H}{1-z}\) and
\(\sum_{d=1}^{H-1}dz^d=\frac{z-Hz^H+(H-1)z^{H+1}}{(1-z)^2}\) one gets
\[T_H(z)=\frac z{1-z}+\frac{z(z^H-1)}{H(1-z)^2}.\] So the left side of
(2.16a) is \(q^{-1}\sum_{j\bmod q}\widehat h(j)T_H(e(j/q))\).

\begin{itemize}
\tightlist
\item
  \emph{The term \(j\equiv0\)} is
  \(\frac{\widehat h(0)}q\cdot\frac{H-1}2\).
\item
  \emph{The first part of \(T_H\) for \(j\not\equiv0\).} For \(|z|=1\),
  \(z\ne1\):
  \(\frac z{1-z}+\frac{\bar z}{1-\bar z}=\frac{z+\bar z-2}{|1-z|^2}=-1\).
  Since \(h\) is even, \(\widehat h\) is even, and pairing \(j\) with
  \(-j\) gives
  \(q^{-1}\sum_{j\not\equiv0}\widehat h(j)\frac{z}{1-z}=-\frac1{2q}\sum_{j\not\equiv0}\widehat h(j)=-\frac1{2q}\bigl(qh(0)-\widehat h(0)\bigr)\).
  Together with the term \(j\equiv0\) this gives
  \(\frac{\widehat h(0)H}{2q}-\frac{h(0)}2\). (Evenness is used here,
  and once more at the end of the second part, where \(j\) is replaced
  by \(-j\).)
\item
  \emph{The second part.} With \(z=e(j/q)\):
  \(\frac z{(1-z)^2}=\frac1{z^{-1}-2+z}=-\frac1{4\sin^2(\pi j/q)}\), and
  \(\pi^2\csc^2(\pi u)=\sum_{n\in\mathbb Z}(u-n)^{-2}\). Hence
  \[\frac1q\sum_{j\not\equiv0}\widehat h(j)\frac{z(z^H-1)}{H(1-z)^2}=\frac q{4\pi^2H}\sum_{j\bmod q,\ j\not\equiv0}\ \sum_{n\in\mathbb Z}\frac{\widehat h(j)\bigl(1-e(jH/q)\bigr)}{(j-nq)^2}=\frac q{4\pi^2H}\sum_{j\ne0}\frac{\widehat h(j)\bigl(1-e(jH/q)\bigr)}{j^2},\]
  because \(\widehat h(j)\) and \(e(jH/q)\) are \(q\)-periodic in \(j\)
  (here \(H\in\mathbb Z\) is used), and the terms with \(q\mid j\)
  vanish. Replacing \(j\) by \(-j\) and using that \(\widehat h\) is
  even turns \(1-e(jH/q)\) into \(1-e(-jH/q)\). This is
  \(\mathrm{Osc}_h(H)\). The series converges absolutely since
  \(|\widehat h(j)|\le\sum_r|h(r)|\).
\end{itemize}

\textbf{(iii)} Insert \(\widehat h(j)=\sum_{r\bmod q}h(r)e_q(-jr)\) into
the definition of \(\mathrm{Osc}_h\), interchange the finite sum over
\(r\) with the absolutely convergent sum over \(j\), and use (2.16c). No
symmetry of \(h\) is used.

\textbf{(iv)} Here \(\widehat h(0)=1\) and \(h(0)=0\). The left side is
\((1-\frac12)h(1)=\frac12\). By (iii),
\(\mathrm{Osc}_h(2)=\beta_3(1,2)=\frac34\bigl[\overline B_2(\frac13)-\overline B_2(1)\bigr]=\frac34\bigl(-\frac1{18}-\frac16\bigr)=-\frac16\).
\ensuremath{\blacksquare}

\textbf{Notation.} For coprime \(m,k\in\mathscr S\), write
\(T_{m,k}(H)\) for the left side of (2.16a) with \(h=h_{m,k}\), and
\(\mathrm{Osc}_{m,k}(H)=\mathrm{Osc}_{h_{m,k}}(H)\). By the CRT,
\(h_{m,k}\) is supported on the points
\[r_{m,\nu,s}=\mathrm{CRT}(0\bmod m,\ \nu\bmod k,\ s\bmod Q_f),\qquad \nu\in\mathcal R(k),\ s\bmod Q_f.\]
We have
\[e_q(-jr_{m,\nu,s})=e_k\bigl(-j\nu\overline{mQ_f}\bigr)\,e_{Q_f}\bigl(-js\overline{mk}\bigr),\]
\[\widehat h_{m,k}(j)=W_k\bigl(j\overline{mQ_f}\bigr)\widehat P\bigl(j\overline{mk}\bigr),\qquad W_k(t)=\sum_{\nu\in\mathcal R(k)}e_k(t\nu)\]
Derivation: for pairwise coprime \(m,k,Q_f\) one has
\(\frac{\overline{kQ_f}}m+\frac{\overline{mQ_f}}k+\frac{\overline{mk}}{Q_f}\equiv\frac1{mkQ_f}\pmod1\),
because \(mkQ_f\) times the left side is \(\equiv1\) modulo each of
\(m\), \(k\) and \(Q_f\). Hence
\(e_q(x)=e_m(x\overline{kQ_f})\,e_k(x\overline{mQ_f})\,e_{Q_f}(x\overline{mk})\)
for every integer \(x\). At \(x=-jr_{m,\nu,s}\) the first factor is
\(1\) because \(m\mid r_{m,\nu,s}\), and
\(r_{m,\nu,s}\equiv\nu\pmod k\), \(\equiv s\pmod{Q_f}\); this is the
first formula. Summing it over \(\nu\in\mathcal R(k)\) and
\(s\bmod Q_f\) with weight \(P_{\mathrm{spec}}(s)\) gives
\(\widehat h_{m,k}(j)=W_k(-j\overline{mQ_f})\widehat P(j\overline{mk})\),
and \(W_k(-t)=W_k(t)\) because \(\mathcal R(k)=-\mathcal R(k)\) (the
congruence \(a^2\nu^2\equiv\Delta\) is invariant under
\(\nu\mapsto-\nu\)). So, by (2.16a\('\)):
\[\mathrm{Osc}_{m,k}(H)=\sum_{\nu\in\mathcal R(k)}\sum_{s\bmod Q_f}P_{\mathrm{spec}}(s)\,\beta_q(r_{m,\nu,s},H).\tag{2.17a}\]

\textbf{Proposition 2.5 (exact decomposition).} For every integer
\(H\ge2\), \[W_f(H)=D_f(H)+E_{\mathrm{off}}(H)+R_0(H),\] where:
\[D_f(H)=-\frac{G_{\mathrm{reg}}P_f(0)}2\sum_{m<H}g_1(m),\qquad E_{\mathrm{off}}(H)=G_{\mathrm{reg}}\sum_{\substack{k\in\mathscr S\\k>1}}g_2(k)\sum_{\substack{m\in\mathscr S\\(m,k)=1}}g_1(m)\,\mathrm{Osc}_{m,k}(H),\]
\[R_0(H)=\frac12+G_{\mathrm{reg}}\sum_{m<H}g_1(m)\mathrm{Osc}_{m,1}(H)-\frac{G_{\mathrm{reg}}H}2\sum_{m\ge H}\frac{g_1(m)}m.\]
The double series defining \(E_{\mathrm{off}}\) converges absolutely.

\emph{Proof.} Let \(\mathcal A_H\) be the set of coprime pairs
\((m,k)\in\mathscr S^2\) with \(m<H\) and \(k\le a^2H^2+|\Delta|\). It
contains every pair with \(T_{m,k}\ne0\); it is finite.

\begin{itemize}
\tightlist
\item
  \textbf{Expansion.} By (2.16b), and since
  \(\sum_{d<H}(1-d/H)=\frac{H-1}2\),
  \[W_f(H)=G_{\mathrm{reg}}\sum_{\mathcal A_H}g_1g_2T_{m,k}-\frac{H-1}2.\]
\item
  \textbf{Fourier identity.} Insert (2.16a):
  \(T_{m,k}=\frac{\rho(k)H}{2mk}-\frac{P_f(0)}2\mathbf 1_{k=1}+\mathrm{Osc}_{m,k}\).
\item
  \textbf{Pairs outside \(\mathcal A_H\).} For such a pair with \(k>1\),
  \(T_{m,k}=0\). If \(m\ge H\) no \(d<H\) is divisible by \(m\). If
  \(k>a^2H^2+|\Delta|\), then \(0<|a^2d^2-\Delta|<k\), because
  \(\Delta\) is not a square. Hence
  \(\mathrm{Osc}_{m,k}=-\frac{\rho(k)H}{2mk}\), and adding these pairs
  to the \(k>1\) part changes nothing.
\item
  \textbf{Absolute convergence.} It holds because
  \(\sum_{(m,k)}g_1(m)g_2(k)\rho(k)/(mk)<\infty\); the local factor is
  \(1+\frac4{p(p-4)}=G_p^{-1}\).
\item
  \textbf{Zero modes.} The same product identity gives
  \(G_{\mathrm{reg}}\sum_{\text{all }(m,k)}g_1g_2\frac{\rho(k)}{mk}=1\).
  So the zero modes over \(\mathcal A_H\), together with the added
  \(k>1\) pairs, equal
  \[\frac H{2G_{\mathrm{reg}}}-\frac H2\sum_{m\ge H}\frac{g_1(m)}m.\]
\item
  \textbf{Collection.} Collecting terms gives the stated formula; the
  \(k=1\) endpoint terms give \(D_f\). \ensuremath{\blacksquare}
\end{itemize}

\textbf{Lemma 2.6.}
\(D_f(H)=-\frac{\log H}{2\mathfrak S_f}+C_{\mathrm{diag}}+O_f(H^{-1/4})\),
with
\(C_{\mathrm{diag}}=-\frac{G_{\mathrm{reg}}P_f(0)}2\gamma_{\mathcal A}\).

\emph{Proof.} Lemma 2.2(c),(d), since \(g_1(m)=a_f(m)/m\).
\ensuremath{\blacksquare}

Write
\(E_k(H)=G_{\mathrm{reg}}g_2(k)\sum_{(m,k)=1}g_1(m)\mathrm{Osc}_{m,k}(H)\)
for \(k\in\mathscr S\), \(k>1\), so that
\(E_{\mathrm{off}}=\sum_{k>1}E_k\), absolutely convergent.

\subsection{3. Fixed moduli: Theorem 1}\label{fixed-moduli-theorem-1}

Fix \(k\in\mathscr S\), \(k>1\). Put \(P=R_k=Q_fk\) and, for
\(r\bmod R_k\),
\[A_{k,j}(r)=W_k\bigl(j\overline{rQ_f}\bigr)\widehat P\bigl(j\overline{rk}\bigr),\]
set to \(0\) if \((r,R_k)>1\). Also put
\[\Phi_{k,r}(u)=2\sum_{j\ge1}\frac{A_{k,j}(r)}{j^2}\bigl[\cos\frac{2\pi ju}{P}-1\bigr].\]

\textbf{Lemma 3.1 (kernel).} Let \(H_{k,r}\) be the \(P\)-periodic
inverse transform of \(j\mapsto A_{k,j}(r)\). It is the nonnegative CRT
indicator of the root and special classes, with \(H_{k,r}(0)=0\) and
\(\sum_sH_{k,r}(s)=Q_f\rho(k)\). Moreover:

\begin{itemize}
\tightlist
\item
  \(\Phi_{k,r}(u)=\pi^2\sum_sH_{k,r}(s)\bigl[\overline B_2(\frac{s+u}P)+\overline B_2(\frac{s-u}P)-2\overline B_2(\frac sP)\bigr]\);
\item
  \(\Phi_{k,r}(u)=\frac{2\pi^2\rho(k)}{Q_fk^2}u^2\) for
  \(|u|\le\frac12\);
\item
  \(|\Phi_{k,r}|\ll_f\rho(k)\) and
  \(\mathrm{Lip}(\Phi_{k,r})\le2\pi^2\rho(k)/k\).
\end{itemize}

\emph{Proof.} The first identity is Fourier inversion with
\(\sum_{n\ne0}e(nx)/n^2=2\pi^2\overline B_2(x)\). For \(|u|\le\frac12\)
and \(s\not\equiv0\), no point \(s\pm u\) crosses an integer, so the
second difference of the quadratic is \(2u^2/P^2\). The bounds follow
from \(|\overline B_2|\le\frac16\) and \(|\overline B_2'|\le1\).
\ensuremath{\blacksquare}

For \(m\) coprime to \(kQ_f\), Lemma 2.4 with
\(\widehat h_{m,k}(j)=A_{k,j}(m)\) gives
\(\mathrm{Osc}_{m,k}(H)=-\frac{mkQ_f}{4\pi^2H}\Phi_{k,m}(H/m)\). Every
other \(m\) lies in a class \(r\) with \((r,R_k)>1\), where
\(A_{k,j}(r)=0\) and hence \(\Phi_{k,r}\equiv0\). This matches \(E_k\):
such an \(m\) has \(a_f(m)=0\) if \((m,Q_f)>1\), and is excluded by
\((m,k)=1\) otherwise. We get
\[E_k(H)=-\frac{G_{\mathrm{reg}}Q_fh(k)}{4\pi^2H}\sum_{r\bmod R_k}\ \sum_{m\equiv r\,(R_k)}a_f(m)\Phi_{k,r}(H/m).\tag{3.6}\]

\textbf{Lemma 3.2 (progressions, uniform in the modulus).} For every
\(R\ge1\) with \(|D_0|\mid R\), every reduced \(r\bmod R\) and every
\(x\ge1\),
\[\sum_{m\le x,\ m\equiv r\,(R)}a_f(m)=C_f(R,r)x+O_f((1+R^2)x^{3/4}).\]
Moreover, for \(R=R_k\),
\(C_f(R_k,r)=(c_0(k)+c_1(k)\chi_{D_0}(r))/\varphi(R_k)\) with
\(c_0,c_1=O_f(1)\).

\emph{Proof.} The hypothesis \(|D_0|\mid R\) holds in both applications,
\(R=R_k=Q_fk\) (§3) and \(R=Q_f\) (§9), because \(|D_0|\mid Q_f\)
(§1.2).

\textbf{Set-up.} Let \(\psi\) run over the characters mod \(R\), put
\(\chi=\chi_{D_0}\), and \(S_\psi(x)=\sum_{n\le x}a_f(n)\psi(n)\). Since
\(\psi\) is completely multiplicative,
\(a_f\psi=(\psi*\psi\chi)*(e_f\psi)\). The character \(\chi\) is
nonprincipal mod \(R\), because \(D_0\ne1\), so at most one of \(\psi\)
and \(\psi\chi\) is principal. For nonprincipal \(\psi'\) mod \(R\) we
use the trivial bound \(|\sum_{n\le t}\psi'(n)|\le R\); for the
principal \(\psi_0\),
\(\sum_{n\le t}\psi_0(n)=\frac{\varphi(R)}Rt+O(R)\).

\textbf{Hyperbola method.} Split \(\sum_{uv\le y}\psi(u)(\psi\chi)(v)\)
at \(\sqrt y\). There are three cases.

\begin{itemize}
\tightlist
\item
  \emph{Both nonprincipal:} the three hyperbola terms are
  \(O(R\sqrt y)\), \(O(R\sqrt y)\) and \(O(R^2)\).
\item
  \emph{\(\psi=\psi_0\):} the term
  \(\sum_{v\le\sqrt y}(\psi\chi)(v)\sum_{u\le y/v}\psi_0(u)\) gives
  \(\frac{\varphi(R)}RL(1,\psi_0\chi)y+O(R\sqrt y)\), using
  \(\sum_{v>\sqrt y}(\psi_0\chi)(v)/v=O(R/\sqrt y)\); the other two
  terms are \(O(R\sqrt y)\).
\item
  \emph{\(\psi\chi\) principal:} symmetric.
\end{itemize}

Hence \(\sum_{uv\le y}\psi(u)(\psi\chi)(v)=\beta_\psi y+O(R^2\sqrt y)\),
with \(\beta_\psi=0\) unless \(\psi\in\{\psi_0,\chi\psi_0\}\).

\textbf{Convolution with \(e_f\).} Convolving with \(e_f\psi\) gives
\(S_\psi(x)=\beta'_\psi x+O((1+R^2)x^{3/4})\), by the estimates of Lemma
2.2(b), where \(\beta'_\psi=\beta_\psi\sum_de_f(d)\psi(d)/d\).

\textbf{Orthogonality.} Averaging \(\bar\psi(r)S_\psi\) over \(\psi\)
gives the claim with
\(C_f(R,r)=(\beta'_{\psi_0}+\bar\chi(r)\beta'_{\chi\psi_0})/\varphi(R)\).

\textbf{Boundedness of the constants.} Write
\(L(1,\chi\psi_0)=L(1,\chi)\prod_{p\mid R,\,p\nmid D_0}(1-\chi(p)/p)\),
and use \(\frac{\varphi(R)}R\prod_{p\mid R}(1+\frac1p)\le1\) and
\(\sum|e_f(d)|/d<\infty\). Then \(c_0=\beta'_{\psi_0}\) and
\(c_1=\beta'_{\chi\psi_0}\) are \(O_f(1)\) uniformly in \(R\). Moreover
\(c_0=c_1\), because \(a_f\) is supported on integers composed of primes
with \(\chi(p)=1\). \ensuremath{\blacksquare}

\textbf{Theorem 1.} For every \(k\in\mathscr S\) with \(k>1\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(E_k(H)\to C_{\mathrm{off}}(k):=\frac{G_{\mathrm{reg}}g_2(k)}2\sum_{r\bmod R_k}C_f(R_k,r)\sum_{j\ge1}\frac{A_{k,j}(r)}j\);
\item
  More precisely,
  \(C_{\mathrm{off}}(k)=-\frac{\log p}{\mathfrak S_f(p-1)(p-2)}\) if
  \(k=p\) is a regular split prime, and \(C_{\mathrm{off}}(k)=0\) if
  \(k\in\mathscr S\) is composite. In particular
  \(|C_{\mathrm{off}}(k)|\ll_fg_2(k)\frac{\rho(k)}{\varphi(k)}\tau(k)(1+\log k)\)
  and \(\sum_k|C_{\mathrm{off}}(k)|<\infty\);
\item
  uniformly in \(k\) and \(H\ge2\),
  \(|E_k(H)-C_{\mathrm{off}}(k)|\ll_f(Q_fk)^6H^{-1/10}\).
\end{enumerate}

\emph{Proof.} Write \(R=R_k\), \(\Phi_r=\Phi_{k,r}\) and
\(C_r=C_f(R,r)\). Only reduced \(r\) contribute.

\textbf{Step 1: the integral identity.} We show
\[\int_0^\infty\Phi_r(1/u)\,du=\int_0^\infty\frac{\Phi_r(v)}{v^2}dv=-\frac{2\pi^2}{Q_fk}\sum_{j\ge1}\frac{A_{k,j}(r)}j,\]
with the series convergent. Let
\(S_J(v)=2\sum_{j\le J}A_{k,j}(r)\frac{\cos(2\pi jv/P)-1}{j^2v^2}\).

\begin{itemize}
\tightlist
\item
  \textbf{Pointwise convergence.} \(S_J(v)\to\Phi_r(v)/v^2\) pointwise.
\item
  \textbf{Bounded partial sums.} The sums \(\sum_{j\le J}A_{k,j}(r)\)
  are bounded in \(J\). Indeed \(A_{k,\cdot}(r)\) is \(P\)-periodic, and
  its mean over a period is \(H_{k,r}(0)=0\) (finite Fourier inversion).
\item
  \textbf{Domination on \((0,1]\).} For \(0<v\le1\), Abel summation
  against \(\phi_v(x)=(\cos(2\pi xv/P)-1)/x^2\) bounds \(|S_J(v)|v^2\)
  by \(\ll\sup|\phi_v|+\int_1^\infty|\phi_v'|\ll v^2\log(2/v)\). This
  uses \(|\phi_v'(x)|\ll v^2/x\) for \(x\le1/v\) and
  \(\ll v/x^2+x^{-3}\) beyond.
\item
  \textbf{Domination on \([1,\infty)\).} For \(v\ge1\),
  \(|S_J(v)|\le4\sum|A_j|j^{-2}v^{-2}\).
\end{itemize}

Hence dominated convergence applies with the majorant
\(\log(2/v)\mathbf 1_{v\le1}+v^{-2}\mathbf 1_{v>1}\). Termwise,
\(\int_0^\infty\frac{\cos(bv)-1}{v^2}dv=-\frac{\pi b}2\) with
\(b=2\pi j/P\); this also gives convergence of the series.

\textbf{Step 2: the rate.} Fix \(U\in[1,H]\). Split the inner sum of
(3.6) at \(m=U\).

\begin{itemize}
\tightlist
\item
  \textbf{Range \(m\le U\).} Over all \(r\) together this contributes at
  most \(\|\Phi\|_\infty A_f(U)\ll\rho(k)U\). So does the matching part
  \(\sum_r|C_r|\int_0^U|\Phi_r(H/t)|dt\) of the main term, since
  \(\sum_r|C_r|\ll1\).
\item
  \textbf{Range \(m>U\).} Write
  \(A_r(t)=\sum_{m\le t,\,m\equiv r}a_f(m)=C_rt+E_r(t)\), with
  \(|E_r(t)|\le c_f(1+R^2)t^{3/4}\) (Lemma 3.2). Stieltjes integration
  gives
  \[\sum_{m>U}a_f(m)\Phi_r(H/m)=C_r\int_U^\infty\Phi_r(H/t)dt-E_r(U)\Phi_r(H/U)+\int_U^\infty E_r(t)\,\Phi_r'(H/t)\frac H{t^2}dt.\]
  The boundary term at \(\infty\) vanishes, because
  \(\Phi_r(H/t)\ll H^2/t^2\) for \(t>2H\) by Lemma 3.1. The other two
  error terms are \(\ll\rho(k)(1+R^2)U^{3/4}\) and
  \(\ll(1+R^2)\frac{\rho(k)}kHU^{-1/4}\), by Lemma 3.1.
\end{itemize}

\textbf{Assembly.} Sum over the \(\le R\) classes and multiply by the
prefactor \(\frac{G_{\mathrm{reg}}Q_fh(k)}{4\pi^2H}\). Use Step 1 to
identify the main term with \(C_{\mathrm{off}}(k)\). The error is then
\[\ll_fh(k)\rho(k)\bigl(\frac UH+R(1+R^2)\bigl(\frac{U^{3/4}}H+\frac{U^{-1/4}}k\bigr)\bigr).\]
Now \[h(k)\rho(k)=\prod_{p\mid k}\frac{2p}{p-4}\le2k\le2R,\] because the
factor is \(10=2\cdot5\) at \(p=5\) and at most \(p\) for \(p\ge7\).
Hence
\[|E_k(H)-C_{\mathrm{off}}(k)|\ll_f R^4\bigl(\frac UH+\frac{U^{3/4}}H+U^{-1/4}\bigr).\]
Take \(U=H^{9/10}\); this gives (3), and (1) follows. (The argument
gives the exponent \(4\) in place of \(6\) in (3); the weaker form is
the one used below.)

\textbf{Exact constant and summability (2).} Put \(Q=Q_f\), \(R=Qk\),
and \(\chi=\chi_{D_0}\). Since \(a_f\) is supported on regular split
squarefree integers and its Euler factor at such a prime \(p\) is
\(1+a_f(p)p^{-s}\), the two equal constants of Lemma 3.2 satisfy, for
reduced \(r\bmod R\),
\[C_f(R,r)=\frac{c_0(k)}{\varphi(R)}(1+\chi(r)),\qquad c_0(k)=C_{\mathcal A}\prod_{p\mid k}\left(1+\frac{a_f(p)}p\right)^{-1}.\tag{3.7}\]
Here \(c_0(k)\) is the principal-character mean constant
\(\beta'_{\psi_0}\) from the proof of Lemma 3.2; the displayed Euler
product follows by removing the factors at the primes dividing \(k\)
from the Dirichlet series for \(a_f\). Define the bounded,
\(Q\)-periodic function
\[F_f(j)=\frac1{\varphi(Q)}\sum_{t\in(\mathbb Z/Q\mathbb Z)^\times}(1+\chi(t))\widehat P(j\overline t).\tag{3.8}\]
The Chinese remainder theorem, \(\chi(k)=1\), and the fact that every
\(\nu\in\mathcal R(k)\) is a unit modulo \(k\) give the exact identity
\[\sum_{r\in(\mathbb Z/R\mathbb Z)^\times}C_f(R,r)A_{k,j}(r)=\frac{c_0(k)\rho(k)}{\varphi(k)}c_k(j)F_f(j),\tag{3.9}\]
where \(c_k(j)\) denotes the Ramanujan sum. Indeed, summation over the
reduced residue classes modulo \(k\) yields \(\rho(k)c_k(j)\); the
remaining reduced classes modulo \(Q\) yield (3.8) after changing
\(t\equiv rk\pmod Q\).

For every divisor \(e\mid k\), one has \((e,Q)=1\) and \(\chi(e)=1\)
because all primes dividing \(k\) are regular split. Substituting
\(t=eu\) in (3.8) therefore shows \textbf{only the needed invariance}
\(F_f(ej)=F_f(j)\); no invariance under arbitrary units modulo \(Q\) is
asserted. Fourier inversion and the non-principality of \(\chi\) on
\(Q\) yield the mean
\[M_f:=\frac1Q\sum_{j\bmod Q}F_f(j)=P_{\mathrm{spec}}(0)=P_f(0).\tag{3.10}\]
Since \(F_f\) is periodic,
\(\sum_{n\le Y}F_f(n)/n=M_f\log Y+B_f+O_f(Y^{-1})\). The divisor formula
\(c_k(j)=\sum_{e\mid(k,j)}e\mu(k/e)\) now gives, for fixed \(k>1\),
\[\begin{aligned}
\sum_{j\le X}\frac{c_k(j)F_f(j)}j
 &=\sum_{e\mid k}\mu(k/e)\sum_{n\le X/e}\frac{F_f(en)}n\\
 &=-M_f\sum_{e\mid k}\mu(k/e)\log e+O_f\left(\frac{k\tau(k)}X\right)
 =-P_f(0)\Lambda(k)+O_f\left(\frac{k\tau(k)}X\right),
\end{aligned}\tag{3.11}\] where \(\sum_{e\mid k}\mu(k/e)=0\) cancels
both the logarithmic divergence and the periodic constant \(B_f\).
Taking \(X\to\infty\) in (3.11) and using the definition in Theorem 1(1)
proves
\[C_{\mathrm{off}}(k)=-\frac{G_{\mathrm{reg}}g_2(k)c_0(k)\rho(k)P_f(0)}{2\varphi(k)}\Lambda(k).\tag{3.12}\]
If \(k\) is composite and squarefree then \(\Lambda(k)=0\). If \(k=p\)
is a regular split prime, \(g_2(p)=1/(p-4)\), \(\rho(p)=2\),
\(a_f(p)=2p/(p-4)\) and \(c_0(p)=C_{\mathcal A}(p-4)/(p-2)\). Thus
(3.12) and Lemma 2.2(d),
\(G_{\mathrm{reg}}P_f(0)C_{\mathcal A}=\mathfrak S_f^{-1}\), give
\[C_{\mathrm{off}}(p)=-\frac{\log p}{\mathfrak S_f(p-1)(p-2)}.\tag{3.13}\]
Finally, (3.13) and the vanishing for composite \(k\) imply
\(\sum_{k\in\mathscr S,\ k>1}|C_{\mathrm{off}}(k)|<\infty\), since
\(\sum_{p\ge5}\log p/((p-1)(p-2))<\infty\). They also imply the (weaker)
bound stated in Theorem 1(2). \ensuremath{\blacksquare}

\textbf{Corollary 3.3.}
\(\sum_{\substack{k\in\mathscr S\\1<k\le4K_{\mathrm{cut}}}}|E_k(H)-C_{\mathrm{off}}(k)|\ll_fK_{\mathrm{cut}}^7H^{-1/10}=o(1)\),
where \(K_{\mathrm{cut}}=\exp(L^{11/12+\sigma})\) and \(L=\log2H\).
Under constraint c1 of §11.2 the right side is \(\le L^{-1}\). (Only
\(k<2^{n_0}\le K_{\mathrm{cut}}\) occur in the centering of §8, by
§5.1.)

\subsection{4. Positive correlation input
(Nair--Tenenbaum)}\label{positive-correlation-input-nairtenenbaum}

Define \(A^\sharp(n)=\sum_{m\mid n,\,m\in\mathscr S}a_f(m)\) and
\(C^\sharp(n)=\sum_{k\mid n,\,k\in\mathscr S}h(k)\). Both are
multiplicative and depend only on the regular split part of \(n\). Their
prime-power values are \(1+a_f(p)\le11\) and \(1+h(p)\le6\) (the maximum
occurs at \(p=5\)). For \(p\ge7\) they are at most \(17/3\) and \(10/3\)
respectively.

\textbf{Lemma 4.1 (fixed-divisor removal).} For \(p\in\mathcal S_f\) put
\(E_p=3+v_p(4a^2\Delta)\), and put
\(Q_0=\prod_{p\in\mathcal S_f}p^{E_p}\). For every \(\nu\bmod Q_0\), let
\(\widehat Q_{1,\nu}\) and \(\widehat Q_{2,\nu}\) be \(Q_1(X)=X\) and
\(Q_2(X)=a^2X^2-\Delta\) evaluated at \(Q_0X+\nu\) and divided by their
contents. Then:

\begin{itemize}
\tightlist
\item
  these two polynomials lie in \(\mathbb Z[X]\) and are coprime in
  \(\mathbb Q[X]\);
\item
  each content is supported on \(\mathcal S_f\);
\item
  the product \(\widehat Q_{1,\nu}\widehat Q_{2,\nu}\) has no fixed
  prime divisor.
\end{itemize}

\emph{Proof.} \textbf{Contents.} The content of \(Q_1(Q_0X+\nu)\)
divides \(Q_0\). Any prime dividing the content of \(Q_2(Q_0X+\nu)\)
divides its leading coefficient \(a^2Q_0^2\), hence lies in
\(\mathcal S_f\).

\textbf{Regular primes.} For regular \(p\) the reduced product is a
nonzero cubic over \(\mathbb F_p\) with \(p\ge5\), so it has fewer than
\(p\) roots.

\textbf{Special primes.} Fix \(p\in\mathcal S_f\) and write \(v=v_p\).
The coefficients of \(Q_2(Q_0X+\nu)\) are \(c_2=a^2Q_0^2\),
\(c_1=2a^2\nu Q_0\) and \(c_0=a^2\nu^2-\Delta\), with valuations
\(2v(a)+2E_p\), \(v(2)+2v(a)+v(\nu)+E_p\) and \(v(c_0)\).

\begin{itemize}
\tightlist
\item
  \emph{Case \(v(\nu)\ge E_p-v(2)\).} Then \(2v(a)+2v(\nu)>v(\Delta)\),
  so \(v(c_0)=v(\Delta)\). This is strictly smaller than both other
  valuations, so the reduced \(\widehat Q_{2,\nu}\) is a unit constant
  mod \(p\).
\item
  \emph{Case \(v(\nu)<E_p-v(2)\).} Then \(v(c_1)<v(c_2)\). The reduction
  is either a unit constant or has degree exactly \(1\) with a unit
  linear coefficient.
\end{itemize}

\textbf{Reduction of \(\widehat Q_{1,\nu}\).} It is a unit constant if
\(v(\nu)<E_p\), and linear with unit slope if \(v(\nu)\ge E_p\). In the
latter case \(\widehat Q_{2,\nu}\) is a unit constant (first case
above).

Hence the reduced product has at most one zero mod \(p\), and \(1<p\).
Coprimality holds because \(\Delta\ne0\). \ensuremath{\blacksquare}

\textbf{Theorem (Nair--Tenenbaum {[}NT, Cor. 3, p.~126{]}).} Let
\(Q_1,\dots,Q_k\in\mathbb Z[X]\) be pairwise coprime, and suppose
\(Q=\prod Q_j\) has no fixed prime divisor. Put \(g=\deg Q\). Then for
every \(A,B\ge1\), \(0<\varepsilon<1/(8g^2)\), \(0<\delta\le1\) and
\(F_j\in\mathcal M(A,B,\frac13\varepsilon\delta)\),
\[\sum_{x<n\le x+y}\prod_jF_j(|Q_j(n)|)\ll y\prod_{p\le x}\bigl(1-\frac{\varrho(p)}p\bigr)\prod_j\sum_{n\le x}\frac{F_j(n)\varrho_{Q_j}(n)}n,\]
uniformly for \(x\ge c_0\|Q\|^\delta\) and
\(x^{4g^2\varepsilon}\le y\le x\). Here, for every nonzero polynomial
\(T(X)=\sum_i t_iX^i\in\mathbb Z[X]\) and integer \(n\ge1\), let
\(\varrho_T(n)=\#\{u\bmod n:T(u)\equiv0\pmod n\}\) and
\(\|T\|=\max_i|t_i|\); write \(\varrho=\varrho_Q\).

\begin{itemize}
\tightlist
\item
  \(\mathcal M(A,B,\epsilon)\) is the class of nonnegative \(F\) with
  \(F(mn)\le\min(A^{\Omega(m)},Bm^{\epsilon})F(n)\) whenever
  \((m,n)=1\);
\item
  write \(r\) for the number of irreducible factors of \(Q\), let
  \(D^*\) be the discriminant of the squarefree kernel \(Q^*\), and set
  \(\overline D=\prod_{p^\nu\Vert D^*,\,\varrho(p)\ne0}p^\nu\) as in
  {[}NT{]}; the implied constant depends at most on
  \(A,B,\varepsilon,\delta,k,r,g,\overline D\), whereas \(c_0\) depends
  at most on \(A,B,\varepsilon,\delta,k,r,g\).
\end{itemize}

For a residue class \(\nu\bmod Q_0\), write
\(\widehat Q_\nu=\widehat Q_{1,\nu}\widehat Q_{2,\nu}\) for the product
of the two content-removed polynomials of Lemma 4.1.

\textbf{Proposition 4.2.}
\(\sum_{d<H}A^\sharp(d)C^\sharp(|a^2d^2-\Delta|)\ll_fH(\log2H)^{37/3}\).

\emph{Proof.} \textbf{Choice of parameters.} On each class
\(d=Q_0n+\nu\), the weights equal \(A^\sharp(\widehat Q_{1,\nu}(n))\)
and \(C^\sharp(|\widehat Q_{2,\nu}(n)|)\), because removing special
contents does not change them. Apply the theorem with:

\begin{itemize}
\tightlist
\item
  \(k=2\), \(g=3\), \(\varepsilon=\frac1{144}\) (so
  \(4g^2\varepsilon=\frac14\)), \(\delta=1\);
\item
  \(F_1=A^\sharp\) and \(F_2=C^\sharp\), which lie in
  \(\mathcal M(11,B,\frac1{432})\) because they are multiplicative,
  \(F(m)\le11^{\omega(m)}\le11^{\Omega(m)}\) and
  \(11^{\omega(m)}\ll m^{1/432}\);
\item
  \(y=x\), on the \(n\)-intervals \((x',2x']\) of dyadic \(d\)-ranges.
\end{itemize}

\textbf{Applicability.} The threshold \(x'\ge c_0\|\widehat Q_\nu\|\) is
fixed. There are only finitely many residue classes \(\nu\bmod Q_0\);
the discriminant data \(\overline D(\widehat Q_\nu)\) and polynomial
heights \(\|\widehat Q_\nu\|\) therefore range over a finite set. We
take the maximum of the implied constants and thresholds over these
classes, which is uniform in \(H\). The finitely many dyadic intervals
below these fixed thresholds contribute \(O_f(1)\). The boundary
integers (at most one per relevant interval) contribute
\(\ll_{f,\epsilon}H^\epsilon\log(2H)\) in total for every fixed
\(\epsilon>0\), using the divisor-type growth of the weights; this is
absorbed by the stated \(H(\log 2H)^{37/3}\) bound.

\textbf{Bounding the right side.} Bound \(\prod(1-\varrho(p)/p)\le1\).
Each sum \(\sum_{n\le x}F_j(n)\varrho_{\widehat Q_j}(n)/n\) is at most
the Euler product
\(\prod_{p\le x}\bigl(1+\sum_{\nu\ge1}F_j(p^\nu)\varrho_{\widehat Q_j}(p^\nu)p^{-\nu}\bigr)\).
These products are \(\ll_f(\log x)^{17/3}\) and \(\ll_f(\log x)^{20/3}\)
respectively: for \(p\ge7\) the local factors are at most
\(1+\frac{17/3}{p-1}\) and \(1+\frac{2\cdot10/3}{p-1}\), and the factors
at \(p\le5\) are bounded in terms of \(f\) (Mertens' theorem then gives
the powers of \(\log x\)). The local bounds use:

\begin{itemize}
\tightlist
\item
  \(\varrho_{\widehat Q_1}(p^\ell)\le1\);
\item
  \(\varrho_{\widehat Q_2}(p^\ell)\le2\) at regular \(p\), by Hensel,
  since \(p\nmid a\Delta Q_0\);
\item
  at special \(p\) there is at most one simple root, by Lemma 4.1.
\end{itemize}

Summing the dyadic ranges and the classes \(\nu\) completes the proof.
\ensuremath{\blacksquare}

\subsection{5. Moving moduli: blocks and general
tools}\label{moving-moduli-blocks-and-general-tools}

\subsubsection{5.1 Parameters and blocks}\label{parameters-and-blocks}

\textbf{Fixed parameters.} Fix \(\sigma\in(0,\frac1{100})\) and
\(\varepsilon_0>0\). Put:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Value
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(L\) & \(\log2H\) \\
\(K_{\mathrm{cut}}\) & \(\exp(L^{11/12+\sigma})\) \\
\(\eta\) & \(L^{-7/12+2\sigma}\) \\
\(\gamma_H=\delta_M\) & \((\log L)^{-1-\varepsilon_0}\) \\
\(\tau_0\) & \(C'\eta+C''\frac{\log L}L\), with \(C'=3\) and \(C''=200\)
(used in §7.1 and Prop 8.1; what is used is \(C'>2\) and \(C''>128\),
and any such fixed values would do after the corresponding changes in
conditions c4, c10, c17 of §11.2) \\
\(\ell_{\max}\) & \(\lfloor1/\delta_M\rfloor\) \\
\(J\) & \(L^{24}\) \\
\(D_{\mathrm{conv}}\) & \(L^{40}\) \\
\(Z\) & \(L^{32}\) \\
\(H_s\) & \(\lfloor L^{62}\rfloor\) \\
\(C_1,C_2,C_3,C_-\) & \(124,\ 124,\ 12,\ 400\) \\
\(\ell_0\) & \(\frac{\log L}L\) \\
\end{longtable}

\textbf{Smooth partition.} Fix \(V\in C_c^\infty([\frac12,2])\) with
\(0\le V\le1\) and \(\sum_{n\in\mathbb Z}V(x/2^n)=1\) for \(x>0\).
Choose \(n_0\) with
\(K_{\mathrm{cut}}/2\le2^{n_0}\le K_{\mathrm{cut}}\), and put
\(\psi(k)=\sum_{n\ge n_0}V(k/2^n)\in[0,1]\). Then \(1-\psi\) is
supported on \(k<2^{n_0}\le K_{\mathrm{cut}}\), and \(\psi\) is
supported on \(k>2^{n_0-1}\ge K_{\mathrm{cut}}/4\). Moreover
\(\psi(k)V(k/K)\ne0\) forces \(2^{n_0-1}<k<2K\),
i.e.~\(K\ge2^{n_0-1}\ge K_{\mathrm{cut}}/4\); so the blocks below, which
have \(K\ge K_{\mathrm{cut}}/4\), lose nothing.

\textbf{Blocks.} A \emph{block} is a pair \((M,K)\) of powers of \(2\)
with \(M\ge\frac12\) and \(K\ge K_{\mathrm{cut}}/4\). Its value is
\[E_{M,K}(H)=G_{\mathrm{reg}}\sum_{\substack{(m,k)\in\mathscr S^2,\ k>1\\(m,k)=1}}V\bigl(\frac mM\bigr)g_1(m)\,\psi(k)V\bigl(\frac kK\bigr)g_2(k)\,\mathrm{Osc}_{m,k}(H).\]
Put \(\Lambda=MK/H\), \(\theta=\log M/\log K\) and \(X=\sqrt K\).

\textbf{Lemma 5.1 (rearrangement).} For every \(H\),
\[E_{\mathrm{off}}(H)=\sum_k(1-\psi(k))E_k(H)+\sum_{\text{blocks}}E_{M,K}(H).\]

\emph{Proof.} The double series \(\sum_{m,k}|g_1g_2\mathrm{Osc}_{m,k}|\)
converges (Proposition 2.5), and \(\sum_MV(m/M)=1\) for \(m\ge1\).
\ensuremath{\blacksquare}

\subsubsection{5.2 The Bernoulli tools}\label{the-bernoulli-tools}

\textbf{Lemma 5.2 (per-root bound).} On a block,
\(\sum_sP_{\mathrm{spec}}(s)|\beta_q(r_{m,\nu,s},H)|\le C_f\min(\Lambda,1)\)
for every \(m,\nu\), where \(q=mkQ_f\le4Q_fMK\).

\emph{Proof.} By Lemma 2.4(i),
\(|\beta_q(r,H)|\le\min(\frac q{8H},\frac12)\le\min(\frac{Q_f\Lambda}2,\frac12)\),
since \(q=mkQ_f<4Q_fMK\) on the block; and
\(\sum_sP_{\mathrm{spec}}(s)=Q_f\). \ensuremath{\blacksquare}

\textbf{Representation data.} Let \(\{Q_h\}\) be fixed representatives
of the proper (for \(\Delta>0\): narrow) classes of primitive forms of
discriminant \(\Delta\); for \(\Delta<0\) take positive definite ones. A
\emph{representation datum} is \(\mathfrak r=(h,o,x,y)\) with \((x,y)\)
primitive and \(k=Q_h(x,y)\in\mathscr S\), \(k>1\), where:

\begin{itemize}
\tightlist
\item
  for \(\Delta<0\), \((x,y)\) ranges over all primitive pairs, with
  weight \(\mu(\mathfrak r)=1/w_h\) and
  \(w_h=|\mathrm{Aut}^+(Q_h)|\in\{2,4,6\}\);
\item
  for \(\Delta>0\), \((x,y)\) lies in the semi-open sector
  \(\mathcal S_h\) of §10, with weight \(\mu(\mathfrak r)=1\);
\item
  \(o\) is the orientation: \(x\)-long if \(|x|\ge|y|\), \(y\)-long if
  \(|y|>|x|\).
\end{itemize}

The \emph{long coordinate} is \(x\) for \(x\)-long data and \(y\) for
\(y\)-long data.

By Lemma 6.1, every root \(\nu\in\mathcal R(k)\) is the root
\(\nu(\mathfrak r)\) of data of total weight exactly \(1\). For a pair
\((m,\mathfrak r)\) with \((m,k)=1\) put
\[c(m,\mathfrak r)=G_{\mathrm{reg}}V\bigl(\frac mM\bigr)g_1(m)\psi(k)V\bigl(\frac kK\bigr)g_2(k)\mu(\mathfrak r)\ \ge0,\]
\[c(m,\mathfrak r)\,q=G_{\mathrm{reg}}Q_f\mu(\mathfrak r)V\bigl(\frac mM\bigr)a_f(m)\psi(k)V\bigl(\frac kK\bigr)h(k).\]
For a set \(\mathfrak B\) of pairs define
\[E^{\mathrm{full}}[\mathfrak B]=\sum_{(m,\mathfrak r)\in\mathfrak B}c(m,\mathfrak r)\sum_sP_{\mathrm{spec}}(s)\beta_q(r_{m,\nu(\mathfrak r),s},H),\]
\[E^{\le J}[\mathfrak B]=\sum_{(m,\mathfrak r)\in\mathfrak B}c(m,\mathfrak r)\frac q{4\pi^2H}\sum_{0<|j|\le J}\frac{1-e(-jH/q)}{j^2}e_k\bigl(-j\nu(\mathfrak r)\overline{mQ_f}\bigr)\widehat P\bigl(j\overline{mk}\bigr).\]
By (2.17a), \(E_{M,K}=E^{\mathrm{full}}[\text{all pairs}]\), and both
functionals are additive. \textbf{The same set and the same nonnegative
weights appear in both.}

For a subset \(\mathfrak B\), the roots \(\nu(\mathfrak r)\) attached to
a fixed \((m,k)\) need not form a symmetric set, so no aggregated
identity of type (2.16a) is claimed for
\(E^{\mathrm{full}}[\mathfrak B]\). Only the per-point expansion is
used, pair by pair. By (2.16c) and the CRT formula
\(\sum_sP_{\mathrm{spec}}(s)e_q(-jr_{m,\nu,s})=e_k(-j\nu\overline{mQ_f})\widehat P(j\overline{mk})\)
of §2.3, for every pair
\[\sum_sP_{\mathrm{spec}}(s)\beta_q(r_{m,\nu,s},H)=\frac q{4\pi^2H}\sum_{j\ne0}\frac{1-e(-jH/q)}{j^2}\,e_k\bigl(-j\nu\overline{mQ_f}\bigr)\widehat P\bigl(j\overline{mk}\bigr),\tag{5.0}\]
absolutely convergent; \(E^{\le J}[\mathfrak B]\) is the sum over
\(\mathfrak B\) of \(c(m,\mathfrak r)\) times the terms \(0<|j|\le J\)
of (5.0).

\textbf{Lemma 5.3 (Transfer Lemma T).} Fix a block. Let
\(\operatorname{supp}c\) be the set of pairs \((m,\mathfrak r)\) with
\(c(m,\mathfrak r)\ne0\); on it \(M/2<m<2M\), \(m\in\mathscr S\),
\(K/2<k<2K\), \(k=Q_h(x,y)\in\mathscr S\), \(k>1\) and \((m,k)=1\). For
a set \(\mathfrak B\) of pairs, an integer \(m\ge1\) and an integer
\(x\ne0\) put
\[\mathcal M_{\mathfrak B}(m,x)=\sum_{\substack{\mathfrak r:\ (m,\mathfrak r)\in\mathfrak B\cap\operatorname{supp}c\\ \text{long coordinate of }\mathfrak r\ =\ x}}h(Q_h(\mathfrak r))\mu^2(Q_h(\mathfrak r)),\]
where the sum runs over all classes \(h\) and both orientations \(o\)
(the long coordinate of a \(y\)-long datum is its \(y\)). Then:

\begin{itemize}
\tightlist
\item
  \textbf{(a)}
  \(|E^{\mathrm{full}}[\mathfrak B]|\le C_f\min(\Lambda,1)\frac1{MK}\sum_{(m,x)}a_f(m)\mathcal M_{\mathfrak B}(m,x)\);
\item
  \textbf{(b)}
  \(|E^{\mathrm{full}}[\mathfrak B]-E^{\le J}[\mathfrak B]|\le C_f\frac{\Lambda}J\frac1{MK}\sum_{(m,x)}a_f(m)\mathcal M_{\mathfrak B}(m,x)\).
\end{itemize}

\emph{Proof.} Pairs outside \(\operatorname{supp}c\) contribute nothing
to either functional, so \(\mathfrak B\) may be replaced by
\(\mathfrak B\cap\operatorname{supp}c\). On \(\operatorname{supp}c\),
\[0\le c(m,\mathfrak r)\le G_{\mathrm{reg}}\,g_1(m)g_2(k)\mu(\mathfrak r)\le G_{\mathrm{reg}}\frac{2a_f(m)}M\cdot\frac{2h(k)}K,\]
using \(0\le V,\psi\le1\), \(\mu(\mathfrak r)\le1\),
\(g_1(m)=a_f(m)/m\), \(g_2(k)=h(k)/k\), \(m>M/2\) and \(k>K/2\); and
\(h(k)=h(Q_h)\mu^2(Q_h)\) because \(k\in\mathscr S\) is squarefree. Each
pair \((m,\mathfrak r)\) has one long coordinate, so grouping the pairs
by \((m,x)\) counts each pair exactly once. (Dropping
\(\mu(\mathfrak r)\in\{1,\frac1{w_h}\}\) only enlarges the bound.)

\begin{itemize}
\tightlist
\item
  \textbf{(a)} By Lemma 5.2 the inner sum of \(E^{\mathrm{full}}\) is at
  most \(C_f\min(\Lambda,1)\) for every pair. Multiply by the bound for
  \(c\) and sum.
\item
  \textbf{(b)} First group the tail of (5.0) by the root and special
  class \(s\), using (2.16c). For each pair its modulus is at most
  \(c(m,\mathfrak r)\sum_s P_{\mathrm{spec}}(s)q/(\pi^2HJ)=c(m,\mathfrak r)Q_fq/(\pi^2HJ)\)
  by Lemma 2.4(i), nonnegativity and the mass identity. By §5.2,
  \(c(m,\mathfrak r)q\le G_{\mathrm{reg}}Q_fa_f(m)h(Q_h)\mu^2(Q_h)\),
  and \(1/H=\Lambda/(MK)\). Summing gives (b). \ensuremath{\blacksquare}
\end{itemize}

\emph{Scope.} Lemma 5.3 is applied \textbf{only} with the original
weights \(c(m,\mathfrak r)\ge0\). Lemma 5.11 bounds \(|e_f|\)-majorised
coefficients through Lemma 5.2 directly. Lemma 5.3 is never applied to a
signed level term.

\subsubsection{5.3 Small and large products; Fourier
tail}\label{small-and-large-products-fourier-tail}

\textbf{Lemma 5.4.} The blocks with \(\Lambda<L^{-20}\) contribute
\(O_f(L^{-19})\) in total.

\emph{Proof.} By Lemma 5.2,
\(|E_{M,K}|\le C_f\Lambda\sum_{m\asymp M}g_1(m)\cdot\sum_{k\asymp K}g_2(k)\rho(k)\ll_f\Lambda\).
Here \(\sum_{m\asymp M}g_1\ll1\) by Lemma 2.2(b), and
\(\sum_{k\asymp K}g_2\rho=\sum b_f(k)/k\ll1\) since \(b_f=a_f\). At a
product level \(t\) below the central band there are \(P(t)\le3L\)
blocks: \(P(t)=\max(0,t-\kappa_{\min}+2)\) is nondecreasing in \(t\) and
is \(\le3L\) at the central levels (Lemma 8.0(b); it needs \(L\ge86\),
condition c24). The values \(\Lambda=2^t/H<L^{-20}\) form a geometric
series, so the total is \(\le C_f\cdot3L\cdot2L^{-20}\).
\ensuremath{\blacksquare}

\textbf{Lemma 5.5.} The blocks with \(\Lambda>L^{20}\) contribute
\(O_f(L^{-20/3})\) in total. In the present block decomposition, where
every block has \(K\ge K_{\mathrm{cut}}/4\), this class contains every
block with \(M>H\) and every block with \(K>a^2H^2+|\Delta|\).

\emph{Proof.} Use
\(|\mathrm{Osc}_{m,k}|\le T_{m,k}+\frac{\rho(k)H}{2mk}\), and bound the
two parts separately.

\begin{itemize}
\tightlist
\item
  \emph{Divisibility part.} By (2.16b),
  \[\sum_{\mathrm{block}}g_1g_2T_{m,k}\le\|P_{\mathrm{spec}}\|_\infty\sum_{d<H}\frac{2A^\sharp(d)}M\cdot\frac{2C^\sharp(|a^2d^2-\Delta|)}K\ll\frac{HL^{37/3}}{MK}\]
  by Proposition 4.2.
\item
  \emph{Zero modes.} They give \(\ll H/(MK)\).
\end{itemize}

Hence \(|E_{M,K}|\ll_fL^{37/3}/\Lambda\). At level
\(\Lambda\asymp2^sL^{20}\) there are \(O(L+s)\) positions, and
\(L^{37/3}\sum_s(L+s)2^{-s}L^{-20}\ll L^{-20/3}\).

\emph{Containment of the large blocks.} If \(M>H\), then
\(\Lambda=MK/H>K\ge K_{\mathrm{cut}}/4>L^{20}\). If \(K>a^2H^2\), then
\(\Lambda\ge\frac K{2H}>\frac{a^2H}2>L^{20}\), as \(M\ge\frac12\). The
two last inequalities are condition c20 of §11.2.
\ensuremath{\blacksquare}

\textbf{Lemma 5.6 (Fourier tail).} For a central block
(\(L^{-20}\le\Lambda\le L^{20}\)), the truncation of the \(j\)-sum at
\(J\) costs \(\ll_f\Lambda/J\). Summed over all central blocks this is
\(O_f(L^{-3})\).

\emph{Proof.} \(|\widehat h_{m,k}(j)|\le Q_f\rho(k)\), and
\(g_1g_2q\rho=Q_fa_f(m)b_f(k)\). So the tail is
\(\ll\frac1{HJ}\sum_{m\asymp M}a_f\sum_{k\asymp K}b_f\ll\Lambda/J\).
Moreover \(\sum_{\mathrm{blocks}}\Lambda\le C L\cdot L^{20}\).
\ensuremath{\blacksquare}

\subsubsection{5.4 Tools of the M-route}\label{tools-of-the-m-route}

In M-route blocks (§8, items 3, 7, 8), fix \(k\) and \(j\), and put
\(g=(j,k)\), \(q=k/g\), \(j_0=j/g\). Then:

\begin{itemize}
\tightlist
\item
  By the CRT,
  \(W_k(j\overline{mQ_f})=\rho(g)\sum_{\nu\in\mathcal R(q)}e_q(j_0\nu\overline{mQ_f})\)
  when \((m,k)=1\).
\item
  For \(k\in\mathscr S\) (in particular squarefree),
  \(\sum_{j\ne0}\rho((j,k))j^{-2}=2\zeta(2)\prod_{p\mid k}(1+p^{-2})\):
  expand \(\rho((j,k))=\sum_{e\mid(j,k)}1\) and sum over multiples of
  \(e\).
\item
  The reciprocal numerators \(a=j_0\nu\overline{dQ_f}\) are units mod
  \(q\).
\item
  Write \(a_f(m)=\sum_{duv=m}e_f(d)\chi_{D_0}(v)\).
\item
  The factor \(\widehat P(j\overline{duvk})\) is constant once
  \(u\bmod Q_f\) and \(v\bmod Q_f\) are fixed (\(O_f(1)\) classes).
\item
  For the conditions \((duv,qQ_f)=1\), \textbf{the entire summand}
  involving an inverse is defined to vanish when the inverse does not
  exist; the notation never assigns the value \(0\) to a non-existent
  modular inverse (which could produce a spurious nonzero kernel term).
  The condition \((duv,g)=1\) is imposed either by Möbius inversion on
  the long variable (\(\le\tau(g)\le L^{24}\) pieces, in Type I) or
  inside the coefficients (bilinear).
\end{itemize}

These are exact rewritings of \(E_{M,K}\), valid for all \(m\) when one
sets \(\mathrm{Osc}_{m,k}:=\) the Fourier formula with zero extension;
for \(m\notin\mathscr S\) coprime to \(kQ_f\) this is the transform of
\(h_{m,k}\).

\textbf{Lemma 5.7 (Mellin separation).} In a central block with
\(|j|\le J\), the joint smooth factor \(F(uv)\) satisfies
\(|(z\partial_z)^rF(z)|\ll_r(1+|j|H/(MK))^r\le(2L^{44})^r\). This factor
collects the \(m\)-cut-off, the Bernoulli factor \(1-e(-jH/(dkQ_fuv))\),
and a fixed cut-off in \(uv/(UV)\). Consequently, for every
\(A_{\mathrm{Mel}}\) there is \(B_{\mathrm{Mel}}\) with
\[F(uv)V_1V_2=\int_{|t|\le L^{B_{\mathrm{Mel}}}}c(t)u^{it}v^{it}V_1V_2\,dt+O(L^{-A_{\mathrm{Mel}}}),\]
where \(\int|c|\ll L^{88}\) and \(\int(1+|t|)|c|\ll L^{132}\).

\emph{Proof.} \textbf{The factor.} On a cell with \(u\in[U/2,2U]\) and
\(v\in[V/2,2V]\), we have \(z=uv\in[UV/4,4UV]\). The \(m\)-dependence of
the block, in the form of §5.2, is
\(V(m/M)a_f(m)\bigl(1-e(-jH/(mkQ_f))\bigr)\). So
\[F(z)=V(dz/M)\bigl(1-e(-c/z)\bigr)W\bigl(\frac z{UV}\bigr),\qquad c=\frac{jH}{dkQ_f},\]
where \(W\in C_c^\infty([\frac18,8])\) is fixed and equals \(1\) on
\([\frac14,4]\).

\textbf{Derivative bounds.} Put \(G(w)=F(UVw)\). This is supported in
\([\frac18,8]\). Since \(dUV\asymp M\), each application of
\(w\partial_w\) costs a factor
\(\ll1+|c|/(UV)\ll1+|j|H/(MK)\le2L^{44}\); for the factor
\(e(-c/(UVw))\) use \((w\partial_w)e(-c'/w)=2\pi i(c'/w)e(-c'/w)\).

\textbf{Mellin transform.} Let
\(\widetilde G(t)=\int_0^\infty G(w)w^{it}\frac{dw}w\). Then
\(|\widetilde G(t)|\le\int|G|\frac{dw}w\ll1\). Integrating by parts
\(r\) times gives
\(|\widetilde G(t)|\le|t|^{-r}\int|(w\partial_w)^rG|\frac{dw}w\ll_r(2L^{44})^r|t|^{-r}\).

\textbf{Inversion.} Mellin inversion gives
\(G(w)=\frac1{2\pi}\int\widetilde G(t)w^{-it}dt\). Substituting
\(t\mapsto-t\) and \(w=uv/(UV)\) gives
\[F(uv)=\int c(t)u^{it}v^{it}dt,\qquad c(t)=\frac{(UV)^{-it}\widetilde G(-t)}{2\pi}.\]

\textbf{Norms and truncation.}

\begin{itemize}
\tightlist
\item
  Split at \(|t|=T_1:=2L^{44}\). For \(|t|\le T_1\) use
  \(|\widetilde G(t)|\ll1\); for \(|t|>T_1\) use the case \(r=2\) (resp.
  \(r=3\)). This gives \(\int|c|\ll T_1+T_1^2/T_1\ll L^{44}\) and
  \(\int(1+|t|)|c|\ll T_1^2+T_1^3/T_1\ll L^{88}\). The statement records
  the weaker bounds \(L^{88}\) and \(L^{132}\), which are therefore also
  valid; all later loss counts use the weaker bounds.
\item
  The tail satisfies \(\int_{|t|>T}|c|\ll_rL^{44r}T^{1-r}\). Given
  \(A_{\mathrm{Mel}}\), take \(r=2\) and \(T=L^{B_{\mathrm{Mel}}}\) with
  \(B_{\mathrm{Mel}}=88+A_{\mathrm{Mel}}\). The truncation error is then
  \(\ll L^{-A_{\mathrm{Mel}}}\) pointwise, uniformly in \(u,v\).
\end{itemize}

Multiplying by \(V_1V_2\le1\) and summing over the cell, the error
relative to the cell mass is \(\ll L^{-A_{\mathrm{Mel}}}\).

\textbf{Choice of \(A_{\mathrm{Mel}}\).} We fix \(A_{\mathrm{Mel}}=60\),
so \(B_{\mathrm{Mel}}=148\). The Mellin step is applied only in the
M-route blocks (items 3, 7, 8 of Proposition 8.1). There the truncation
error is \(\ll L^{-60}\) for each term \((k,j,d,u,v)\) of the decomposed
\(m\)-sum, and it is multiplied by the remaining weights of that sum,
which are those listed in the proof of Lemma 7.2 except the Mellin norm:
\(|W_k|\,|\widehat P|\le Q_f\rho(k)\),
\(\sum_{d\le D_{\mathrm{conv}}}|e_f(d)|\le L^{30}\sum_d|e_f(d)|d^{-3/4}\),
\(O(L^2)\) dyadic pairs \((U,V)\), each carrying at most \(4UV\le32M\)
points \((u,v)\), \(O_f(1)\) residue classes, and the weights \(h(k)/H\)
and \(j^{-2}\). With \(\sum_{k\asymp K}h(k)\rho(k)\le C_fK\) and
\(\sum_jj^{-2}\le4\), the truncation error of a block is at most
\(C_f\Lambda L^{32-60}\); summed over the central blocks
(\(\sum\Lambda\le6L^{21}\), Lemma 8.0(c)) it is at most
\(C_fL^{53-60}=C_fL^{-7}\). \ensuremath{\blacksquare}

\textbf{Lemma 5.8 (Kloosterman bound).} For squarefree odd \(q\) and
\((a,q)=1\): \(|S(a,b;q)|\le\tau(q)\sqrt q\).

\emph{Proof.} Twisted multiplicativity reduces this to \(q=p\). Apply
Moreno--Moreno {[}MM, Thm 2{]} (Appendix A) to \(R(y)=(by^2+a)/y\):

\begin{itemize}
\tightlist
\item
  if \(p\nmid b\): \(\deg F=2>\deg G=1\), \(s=1\), \(s^*=2\),
  \(\delta=0\), so the bound is \((2+2-2)\sqrt p=2\sqrt p\);
\item
  if \(p\mid b\): \(R=a/y\), \(s^*=1\), \(\delta=1\), so the bound is
  \(1\).
\end{itemize}

Condition (B) holds because \(R\) has a simple pole.
\ensuremath{\blacksquare}

\textbf{Lemma 5.9 (Type-I completion).} Let \(q\ge3\) be odd and
squarefree, coprime to the fixed period \(F=4|D_0|Q_f\). Let a separated
variable \(n\) of length \(Y\ge q^{1/2+\eta}\) carry a coefficient
\(1\), \(\chi_{D_0}(n)\), \(n^{it}\) or \(\chi_{D_0}(n)n^{it}\),
possibly times a fixed-modulus class indicator, an additive twist
periodic modulo \(F\) and a smooth cut-off, with a unit numerator mod
\(q\). Then
\[\frac1Y\bigl|\sum_nc(n)e_q(a\bar n)\bigr|\ll_f(1+|t|)\tau(q)(q^{-1/2}+q^{1/2}/Y)\log q\ll_f(1+|t|)\tau(q)q^{-\eta}L.\]
Imposing \((n,g)=1\) by Möbius inversion costs a factor
\(\le\tau(g)\le L^{24}\).

\emph{Proof.} \textbf{Reductions.} Write the coefficient as
\(v(n)w(n)\), where \(v\) is \(F\)-periodic and \(|v|\le1\) (including
the character, residue condition and periodic additive twist), and \(w\)
contains \(n^{it}\) and the smooth weight. Abel summation costs
\(O(1+|t|)\) in endpoint norm plus total variation. Split the periodic
part into residue classes modulo \(F\); on each class \(n=Fs+r\) the map
modulo \(q\) is a bijection. Complete the reciprocal sum in \(s\) modulo
\(q\).

\textbf{Complete sums.} Changing variables \(z=Fs+r\pmod q\) gives a
Kloosterman sum modulo \(q\), up to a unit-modulus factor. Lemma 5.8
bounds the nonzero frequencies. At zero frequency the Ramanujan sum
\(c_q(a)=\mu(q)\) has modulus \(1\) (squarefree \(q\), unit \(a\)). The
zero-frequency contribution is \(O_f(Y/q+1)\), and the complete-sum
estimate and completion yield
\(O_f((1+|t|)\tau(q)(Y/\sqrt q+\sqrt q)\log q)\), including the fixed
number of classes. Dividing by \(Y\) gives the first inequality. The
second uses \(q^{-1/2}\le q^{-\eta}\), \(Y\ge q^{1/2+\eta}\) and
\(\log q\le2L\) (conditions c5 and c24).

\textbf{Incomplete sums.} Use
\(\sum_{\sigma\ne0}\min(Y,\|\sigma/q\|^{-1})\ll q\log q\). The fixed
period is absorbed into the implied constant. In the applications
\(q=k/(j,k)\) is a divisor of an active \(k\) and \(q\ge3\) by the
large-\(H\) cutoff and \(|j|\le J\). When imposing \((n,g)=1\), the
divisors of \(g\) are coprime to \(q\) and \(F\); the same completion
applies on each progression, with its length and unit numerator
adjusted, and summing the bounds costs at most \(\tau(g)\).
\ensuremath{\blacksquare}

\textbf{Lemma 5.10 (averaged Type I).} For \(K\ge K_{\mathrm{cut}}/4\)
and \(|j|\le J\):
\[\sum_{k\asymp K}h(k)\rho(k)\tau(q)q^{-\eta}\ll K^{1-\eta}L^{43}.\]
Hence the Type-I part of a block is \(\ll\Lambda K^{-\eta}L^{O(1)}\),
with \(\eta\log K\ge L^{1/3+3\sigma}-O(\eta)\). Explicitly, the losses
are: the Mellin weight \(\int(1+|t|)|c|\ll L^{132}\), Möbius \(L^{24}\),
\(\log q'\le2L+\log(|D_0|Q_f)\), \(O(L)\) cells,
\(\sum_{d\le L^{40}}|e_f(d)|\ll L^{30}\), and the \(k\)-sum. The proof
below gives the \(k\)-sum as \((2L^{24})^\eta L^{19}=(1+o(1))L^{19}\),
so the exponent is \(207+o(1)\). With the cruder display \(L^{43}\) it
is at most \(231\). Summed over all central blocks
(\(\sum\Lambda\le6L^{21}\), Lemma 8.0(c)), the Type-I parts total
\(\ll\exp(-L^{1/3+3\sigma}+252\log L)\) in either reading, which is
\(O_f(L^{-3})\) under constraint c2 of §11.2 (margin \(255\log L\)).

\emph{Proof.} We have \(h\rho\tau\le d_{20}\) on \(\mathscr S\) and
\(q\ge K/(2L^{24})\). Also \(\sum_{n\le x}d_{20}(n)\ll x(\log x)^{19}\),
and \(\log K\le2L\) when \(\Lambda\le L^{20}\).
\ensuremath{\blacksquare}

\textbf{Lemma 5.11 (\(e_f\) tail).} In M-route blocks, replace \(a_f\)
by
\(a_f^{\le}(m)=\sum_{duv=m,\,d\le D_{\mathrm{conv}}}e_f(d)\chi_{D_0}(v)\).
The difference \(a_f-a_f^{\le}=a_f^{>}\) contributes
\(\le C_f\min(\Lambda,1)L^{-9}\) per block, and \(O_f(L^{-8}\log L)\) in
total.

\emph{Proof.} The identity \(E_{M,K}=E[a_f^{\le}]+E[a_f^{>}]\) holds
term by term in \(m\). Lemma 5.2 applies to every \(m\) with
\((m,kQ_f)=1\); other \(m\) give \(0\). Hence
\[|E[a_f^>]|\le C_f\min(\Lambda,1)\frac1M\sum_{m\asymp M}|a_f^>(m)|\cdot\sum_{k\asymp K}g_2\rho.\]
Also
\(\sum_{m\asymp M}|a_f^>(m)|\le\sum_{d>D}|e_f(d)|\sum_{n\le2M/d}\tau(n)\ll ML\sum_{d>D}|e_f(d)|/d\ll ML\cdot D^{-1/4}=ML^{-9}\).
Finally \(\sum_{\mathrm{blocks}}\min(\Lambda,1)\ll L\log L\).
\ensuremath{\blacksquare}

\textbf{Order of operations in M-route blocks.} For a coefficient
sequence \(c(m)\), write \(E[c]\) for the block with \(a_f(m)\) replaced
by \(c(m)\), i.e.~with weight \(c(m)/m\) in place of \(g_1(m)\). In
\(E[c]\), \(m\) runs over \textbf{all} \(m\ge1\), and
\(\mathrm{Osc}_{m,k}\) is the Fourier formula with zero extension of
§5.4; it vanishes unless \((m,kQ_f)=1\). Thus \(E[a_f]=E_{M,K}\), and
\(E[c]\) is linear in \(c\). Write \(E^{\le J}[c]\) for its
\(j\)-truncation and \(\mathrm{Tail}[c]=E[c]-E^{\le J}[c]\). The proof
of Lemma 5.6 gives
\[|\mathrm{Tail}[c]|\le\frac{C_f}{HJ}\bigl(\sum_{m\asymp M}|c(m)|\bigr)\sum_{k\asymp K}b_f(k)\le C_f\frac{\Lambda}J\cdot\frac1M\sum_{m\asymp M}|c(m)|,\]
for \textbf{any} \(c\). The order is then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Truncate the nonnegative \(a_f\)} (Lemma 5.6):
  \(E_{M,K}=E^{\le J}[a_f]+O(\Lambda/J)\).
\item
  \textbf{Split}
  \(E^{\le J}[a_f]=E^{\le J}[a_f^{\le}]+E^{\le J}[a_f^{>}]\).
\item
  \textbf{Bound the second piece:}
  \(|E^{\le J}[a_f^{>}]|\le|E[a_f^{>}]|+|\mathrm{Tail}[a_f^{>}]|\le C_f\min(\Lambda,1)L^{-9}+C_f\Lambda L^{-9}/J\),
  by the bound just proved and the display above with
  \(\sum|a_f^{>}|\ll ML^{-9}\).
\item
  \textbf{Apply the Mellin step} (Lemma 5.7) and the Type-I and bilinear
  estimates only to \(E^{\le J}[a_f^{\le}]\), where \(|j|\le J\) and
  \(d\le D_{\mathrm{conv}}\).
\end{enumerate}

The extra costs are \(O(\Lambda/J+\Lambda L^{-9}/J)\) per block,
i.e.~\(O(L^{-3})\) in total.

\subsection{6. The row route}\label{the-row-route}

\subsubsection{6.1 Gauss correspondence and
orientations}\label{gauss-correspondence-and-orientations}

\textbf{Lemma 6.1 (roots and representations).} Let \(k\in\mathscr S\)
with \(k>1\).

\begin{itemize}
\tightlist
\item
  \textbf{(a)} Every \(\nu\in\mathcal R(k)\) has a unique lift
  \(t\bmod2k\) with \(t\equiv a\nu\pmod k\) and \(t\equiv\Delta\pmod2\).
  It satisfies \(t^2\equiv\Delta\pmod{4k}\), and
  \(F_{k,t}=[k,t,(t^2-\Delta)/4k]\) is primitive.
\item
  \textbf{(b)} For each proper class representative \(Q_h\), the
  matrices
  \(\gamma=\begin{pmatrix}x&z\\y&w\end{pmatrix}\in SL_2(\mathbb Z)\)
  with \(Q_h\circ\gamma=F_{k,t}\) correspond bijectively, via the first
  column, to one \(\mathrm{Aut}^+(Q_h)\)-orbit of primitive
  representations \(Q_h(x,y)=k\), when \(Q_h\) is properly equivalent to
  \(F_{k,t}\); this happens for exactly one \(h\), and for every other
  \(h\) there is no such \(\gamma\).
\item
  \textbf{(c)} No nontrivial \(\alpha\in\mathrm{Aut}^+(Q_h)\) fixes a
  vector \(v\) with \(Q_h(v)\ne0\).
\item
  \textbf{(d)} With \(\mathcal L_x(y)=B_hx+2C_hy\) and
  \(\mathcal L_y(x)=2A_hx+B_hy\), the identities \(tx=\mathcal L_x+2zk\)
  and \(ty=-\mathcal L_y+2wk\) hold.
\end{itemize}

Consequently, for \(\Delta<0\) each root corresponds to exactly \(w_h\)
primitive representations, all by one class. For \(\Delta>0\) each root
corresponds to exactly one representation in \(\bigcup_h\mathcal S_h\)
(Lemma 10.1).

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  \textbf{(a)} Since \((k,2a\Delta)=1\), exactly one of the two lifts of
  \(a\nu\) to \(\mathbb Z/2k\) has the parity of \(\Delta\). A common
  prime of the three coefficients of \(F_{k,t}\) would divide both \(k\)
  and \(\Delta\).
\item
  \textbf{(b)} Changing the second column of \(\gamma\) replaces \(t\)
  by \(t+2nk\). Two representations giving the same \(t\bmod2k\) can be
  completed to give the same form, so they differ by an element of
  \(\mathrm{Aut}^+(Q_h)\).
\item
  \textbf{(c)} \(\alpha v=v\) forces eigenvalue \(1\) on \(v\) and on
  the polar complement \(v^\perp\), so \(\alpha=I\).
\item
  \textbf{(d)} Direct expansion using \(xw-yz=1\).
\end{itemize}

Hence each orbit has \(|\mathrm{Aut}^+|\) elements. For \(\Delta<0\),
\(k>0\) is represented only by positive definite classes, and forms of
discriminant \(\Delta\) that are not primitive cannot represent \(k\)
primitively, since \((k,\Delta)=1\). \ensuremath{\blacksquare}

Rows are indexed by \((h,o,x)\), with \(x\) the long coordinate. We
write everything for \(x\)-long rows. The \(y\)-long rows are the
\(x\)-long rows of the form \(Q_h^{\top}=[C_h,B_h,A_h]\) in the
variables \((y,x)\): the roles \((x,A_h)\leftrightarrow(y,C_h)\) are
exchanged, and the slow and arithmetic phases are evaluated at \(-j\)
while the Bernoulli factor is not: see Lemma 6.2(Y), Lemma 6.4(Y) and
the remark after Proposition 6.9.

\textbf{Geometric constants.} Put \(C_Q=\max_h(|A_h|+|B_h|+|C_h|)\), so
that \(|Q_h(v)|\le C_Q|v|^2\) for all \(v\in\mathbb R^2\) and all \(h\)
(\(|v|\) the euclidean norm). For \(\Delta<0\) let
\(0<\lambda_h\le\lambda'_h\) be the eigenvalues of the Gram matrix
\(\bigl(\begin{smallmatrix}A_h&B_h/2\\B_h/2&C_h\end{smallmatrix}\bigr)\),
so that \(\lambda_h|v|^2\le Q_h(v)\le\lambda'_h|v|^2\). For \(\Delta>0\)
let \(c_h\le c'_h\) be the constants of Lemma 10.1(b), so that
\(c_h|v|^2\le Q_h(v)\le c'_h|v|^2\) on \(\mathcal S_h\). Writing
\(\lambda_h,\lambda'_h\) also for \(c_h,c'_h\) when \(\Delta>0\), put
\[C_{\mathrm{box}}=\max_h\bigl(\frac2{\lambda_h}\bigr)^{1/2},\qquad c_0=\min_h\bigl(4\lambda'_h\bigr)^{-1/2},\qquad C_0=C_{\mathrm{box}},\qquad C_r=2C_{\mathrm{box}}+2.\]
These constants depend only on \(f\) and on the fixed class
representatives and sectors. \textbf{They are not the numerical
constants \(C'=3\) and \(C''=200\) of \(\tau_0\) (§5.1).} For
\(\Delta>0\) the constant \(C_{\mathrm{box}}\) can be large: by Lemma
10.1(b), \(\lambda_h^{-1/2}\) grows like \(\varepsilon_h^{1/2}\) when
the fundamental unit \(\varepsilon_h\) is large (for the choice
\(u_0=-\log\varepsilon_h\) of the sector).

\textbf{Row geometry.} On a block, every representation datum with
\(K/2\le Q_h(x,y)\le2K\) satisfies
\(|x|,|y|\le|v|\le(2K/\lambda_h)^{1/2}\le C_{\mathrm{box}}X\), where
\(v=(x,y)\). On an \(x\)-long datum,
\(|x|\ge|v|/\sqrt2\ge(K/(4\lambda'_h))^{1/2}\ge c_0X\); on a \(y\)-long
datum the same holds for \(|y|\). So the long coordinate always
satisfies \(c_0X\le|x|\le C_0X\). For a fixed long coordinate the
admissible values of the other coordinate form a union \(I_x\) of at
most \(2\) intervals, of total length \(\le C_rX\): the conditions
\(K/2\le Q_h\le2K\) define the preimage of an interval under a quadratic
polynomial in the free coordinate (leading coefficient \(C_h\ne0\),
resp. \(A_h\ne0\), since \(\Delta\) is not a square), which is a union
of at most \(2\) intervals; the orientation condition and, for
\(\Delta>0\), the convex sector (Lemma 10.2) each cut out an interval.
Finally \(|y|\le C_{\mathrm{box}}X\).

\subsubsection{6.2 Phases}\label{phases}

Fix an \(x\)-long row and \(m\in\mathscr S\). Put:

\begin{itemize}
\tightlist
\item
  \(R=Q_fam\) and \(N=R|x|\), with
  \(\varepsilon=\operatorname{sgn}(x)\);
\item
  \(Q=Q(y)=Q_h(x,y)\) and \(\mathcal L=\mathcal L_x(y)\);
\item
  \(g_x=\operatorname{rad}\gcd(x,C_h)\), and \(P_x(y)=Q/g_x\), which
  lies in \(\mathbb Z[y]\) because \(g_x\mid x\) and \(g_x\mid C_h\).
\end{itemize}

\textbf{Lemma 6.2 (Gauss--reciprocity phases).} Let
\(\mathfrak r=(h,o,x,y)\) be a representation datum with \((k,m)=1\) and
\(k=Q\), and let \(t\) be its root lift, so that
\(t\bar R\equiv\nu\overline{mQ_f}\pmod k\). All formulas are stated at
frequency \(+j\).

\begin{itemize}
\tightlist
\item
  \textbf{(R1)} (\(x\)-long, \(g_x=1\).) \((k,N)=1\), and
  \[e_k\bigl(j\nu\overline{mQ_f}\bigr)=e\bigl(\frac{j\varepsilon\mathcal L}{Nk}\bigr)\,e_N\bigl(-j\varepsilon\mathcal L\bar k\bigr).\]
\item
  \textbf{(R1')} (\(x\)-long, \(g_x>1\).) \(k'=k/g_x\) satisfies
  \((k',Ng_x)=1\), and
  \[e_k\bigl(j\nu\overline{mQ_f}\bigr)=\Xi_x(y)\,e\bigl(\frac{j\varepsilon\mathcal L}{Nk}\bigr)\,e_N\bigl(-j\varepsilon\frac{\mathcal L}{g_x}\overline{k'}\bigr),\qquad \Xi_x(y)=e_{g_x}\bigl(-jB_h\overline{Rk'}\bigr).\]
  Here \(\Xi_x\) depends only on \(y\bmod g_x\).
\item
  \textbf{(Y)} (\(y\)-long.) Put \(N'=R|y|\),
  \(\varepsilon'=\operatorname{sgn}(y)\),
  \(\mathcal L_y=\mathcal L_y(x)=2A_hx+B_hy\) and
  \(g_Y=\operatorname{rad}\gcd(y,A_h)\).

  \begin{itemize}
  \tightlist
  \item
    If \(g_Y=1\), then \((k,N')=1\) and
    \[e_k\bigl(j\nu\overline{mQ_f}\bigr)=e\bigl(-\frac{j\varepsilon'\mathcal L_y}{N'k}\bigr)\,e_{N'}\bigl(j\varepsilon'\mathcal L_y\bar k\bigr).\]
  \item
    If \(g_Y>1\), then \(k'=k/g_Y\) satisfies \((k',N'g_Y)=1\) and
    \[e_k\bigl(j\nu\overline{mQ_f}\bigr)=\Xi^Y(x)\,e\bigl(-\frac{j\varepsilon'\mathcal L_y}{N'k}\bigr)\,e_{N'}\bigl(j\varepsilon'\frac{\mathcal L_y}{g_Y}\overline{k'}\bigr),\qquad\Xi^Y(x)=e_{g_Y}\bigl(jB_h\overline{Rk'}\bigr).\]
  \end{itemize}

  Equivalently, (Y) is (R1)/(R1') for the transposed form
  \(Q_h^\top=[C_h,B_h,A_h]\) in the variables \((y,x)\),
  \textbf{evaluated at frequency \(-j\)}.
\end{itemize}

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  \textbf{(R1)} If \(p\mid(k,x)\), then \(p\mid C_hy^2\) and
  \(p\nmid y\), so \(p\mid g_x\). Hence \((k,N)=1\), as \((k,Q_fam)=1\).
  By Lemma 6.1(d), \(tx\equiv\mathcal L\pmod k\), so
  \(t\equiv\mathcal L\bar x\); and \(t\equiv a\nu\) gives
  \(\nu\overline{mQ_f}\equiv t\,\overline{aQ_fm}=t\bar R\pmod k\). Since
  \(x=\varepsilon|x|\) with \(\varepsilon=\pm1=\varepsilon^{-1}\), we
  get
  \(t\bar R\equiv\mathcal L\overline{Rx}\equiv\varepsilon\mathcal L\overline{R|x|}=\varepsilon\mathcal L\bar N\pmod k\).
  For coprime positive integers \(N,k\), with \(\bar N\) the inverse of
  \(N\) mod \(k\) and \(\bar k\) that of \(k\) mod \(N\), one has
  \(N\bar N+k\bar k\equiv1\pmod{Nk}\) (check modulo \(k\) and modulo
  \(N\)), i.e.~additive reciprocity
  \(\frac{\bar N}k+\frac{\bar k}N\equiv\frac1{Nk}\pmod1\). Multiplying
  by the integer \(j\varepsilon\mathcal L\) gives
  \(e_k(j\varepsilon\mathcal L\bar N)=e\bigl(\frac{j\varepsilon\mathcal L}{Nk}\bigr)\,e_N(-j\varepsilon\mathcal L\bar k)\),
  which is (R1). Only \(k>0\) and \(N>0\) are used; \(k=Q_h(x,y)>0\) for
  both signs of \(\Delta\) (positive definite forms when \(\Delta<0\);
  \(Q_h>0\) on \(\mathcal S_h\) when \(\Delta>0\)). This is the whole
  role of \(\varepsilon=\operatorname{sgn}(x)\), for either sign of
  \(\Delta\); the same computation with \(y\), \(N'\), \(\varepsilon'\)
  gives (Y).
\item
  \textbf{(R1')} Every \(p\mid g_x\) divides \(x\) and \(C_h\), hence
  \(Q\). So \(g_x\mid k\), and \((k',g_x)=1\) because \(k\in\mathscr S\)
  is squarefree; as above, \((k',N)=1\). Write
  \(e_k(u)=e_{g_x}(u\overline{k'})\,e_{k'}(u\overline{g_x})\) (CRT).

  \begin{itemize}
  \tightlist
  \item
    At \(p\mid g_x\): \(ty\equiv-\mathcal L_y\equiv-B_hy\) and
    \(p\nmid y\), so \(t\equiv-B_h\). This gives \(\Xi_x\).
  \item
    Modulo \(k'\): \(t\equiv\mathcal L\bar x\), and
    \(g_x\mid\mathcal L\) since \(g_x\) divides \(x\) and \(C_h\).
    Reciprocity modulo \((k',N)\) gives the other two factors.
  \end{itemize}
\item
  \textbf{(Y)} If \(p\mid(k,y)\), then \(p\mid A_hx^2\) and
  \(p\nmid x\), so \(p\mid g_Y\). Lemma 6.1(d) gives
  \(ty=-\mathcal L_y+2wk\), so \(t\equiv-\mathcal L_y\bar y\) modulo
  \(k/g_Y\), and
  \(jt\bar R\equiv-j\varepsilon'\mathcal L_y\overline{N'}\) there. At
  \(p\mid g_Y\), \(tx\equiv\mathcal L_x\equiv B_hx\) gives
  \(t\equiv+B_h\). Reciprocity then finishes as before;
  \(g_Y\mid\mathcal L_y\) since \(g_Y\) divides \(y\) and \(A_h\).

  \begin{itemize}
  \tightlist
  \item
    \emph{The equivalence.} Put
    \(Q_h^\top(Y,X)=Q_h(X,Y)=C_hY^2+B_hXY+A_hX^2\) and
    \(\gamma'=\begin{pmatrix}y&-w\\x&-z\end{pmatrix}\). Then
    \(\det\gamma'=xw-yz=+1\), so \(\gamma'\in SL_2(\mathbb Z)\) is a
    \textbf{proper} change of variables, and
    \[(Q_h^\top\circ\gamma')(X',Y')=Q_h(xX'-zY',\,yX'-wY')=(Q_h\circ\gamma)(X',-Y')=kX'^2-tX'Y'+\ast\,Y'^2 .\]
    So \(Q_h^\top\circ\gamma'=[k,-t,\ast]\), with first column
    \((y,x)\), and the root lift of the transposed datum is \(-t\). (The
    improper map is the interchange \((x,y)\mapsto(y,x)\) relating
    \(Q_h\) and \(Q_h^\top\); it is the source of the sign change of the
    middle coefficient.) \ensuremath{\blacksquare}
  \end{itemize}
\end{itemize}

\textbf{Remark on orientations.} Changing the sign of the arithmetic
frequency in a \(y\)-long row does not justify independently re-indexing
\(j\mapsto-j\) in its complete Fourier sum, because that would also flip
the Bernoulli factor \(1-e(jH/q)\), which must remain unchanged. The
precise row form is Lemma 6.4(Y). Every estimate below depends on \(j\)
only through \(|j|\) and \((N,j)\), and on the slow amplitude only
through \(|\Phi|+V_I(\Phi)\).

\subsubsection{6.3 Saturation, admissible splittings, good/bad/saturated
rows}\label{saturation-admissible-splittings-goodbadsaturated-rows}

Put \(B_{\mathrm{bad}}=6Q_fa|\Delta|\prod_h|A_hC_h|\). For \(N\) as
above, define
\[P_{\mathrm{sat}}(N)=\prod_{p^\nu\Vert N,\ \nu\ge2\ \text{or}\ p\mid B_{\mathrm{bad}}}p^\nu .\]

\textbf{Definition (admissible \(q_1\)).} A divisor \(q_1\mid N\) is
\emph{admissible} for the block \((M,K)\) if:

\begin{itemize}
\tightlist
\item
  \(P_{\mathrm{sat}}\mid q_1\);
\item
  \(q_1/P_{\mathrm{sat}}\) is squarefree and coprime to \(N/q_1\);
\item
  \(c_1MX^{-1}L^{124}\le q_1\le c_2XL^{-124}\), where \(c_1=2Q_faC_0\)
  and \(c_2=Q_fac_0/4\).
\end{itemize}

Put \(q_2=N/q_1\).

\textbf{Lemma 6.3.} For admissible \(q_1\):

\begin{itemize}
\tightlist
\item
  \(q_2\) is squarefree, \((q_1,q_2)=1\) and
  \((q_2,B_{\mathrm{bad}})=1\);
\item
  \(g_x\mid P_{\mathrm{sat}}\mid q_1\);
\item
  \(2ML^{124}\le q_2\le X^2L^{-124}\).
\end{itemize}

Moreover
\(P_{\mathrm{sat}}\le Q_fa\operatorname{rad}(B_{\mathrm{bad}})^2\operatorname{Pow}(|x|)\gcd(m,|x|)^2\),
where \(\operatorname{Pow}\) is the powerful part.

\emph{Proof.} The first assertions follow from the definitions;
\(g_x\mid\operatorname{rad}(C_h)\mid B_{\mathrm{bad}}\) and
\(g_x\mid N\). The size bounds use \(M/2\le m\le2M\) and
\(c_0X\le|x|\le C_0X\). The bound on \(P_{\mathrm{sat}}\) is checked
prime by prime:

\begin{itemize}
\tightlist
\item
  \(p\mid B_{\mathrm{bad}}\) contributes at most
  \((Q_fa)_p\,p\,p^{v_p(x)}\);
\item
  \(p\nmid B_{\mathrm{bad}}\) with \(v_p(N)\ge2\) forces \(v_p(x)\ge2\),
  or \(p\mid(m,x)\). \ensuremath{\blacksquare}
\end{itemize}

\textbf{Partition.} For a central block, call a row datum \((m,h,o,x)\):

\begin{itemize}
\tightlist
\item
  \textbf{saturated} if
  \(P_{\mathrm{sat}}(N)>C^{\mathrm{sat}}_fL^{12}\), with
  \(C^{\mathrm{sat}}_f=Q_fa\operatorname{rad}(B_{\mathrm{bad}})^2\) (a
  fixed number; it is written \(C^{\mathrm{sat}}_f\) to distinguish it
  from the generic constants \(C_f\) of §0);
\item
  \textbf{good} if it is not saturated and some admissible \(q_1\)
  exists; fix one such \(q_1=q_1(m,h,o,x)\);
\item
  \textbf{bad} otherwise.
\end{itemize}

Let \(\mathfrak G\), \(\mathfrak B_{\mathrm{sat}}\),
\(\mathfrak B_{\mathrm{bad}}\) be the corresponding sets of pairs
\((m,\mathfrak r)\). Membership depends only on \((m,h,o,x)\) and the
block, never on \(y\) or \(j\). Then
\[E_{M,K}=E^{\le J}[\mathfrak G]+\bigl(E^{\mathrm{full}}[\mathfrak G]-E^{\le J}[\mathfrak G]\bigr)+E^{\mathrm{full}}[\mathfrak B_{\mathrm{sat}}]+E^{\mathrm{full}}[\mathfrak B_{\mathrm{bad}}].\tag{6.0}\]

\textbf{Lemma 6.4 (row form).} For a central block,
\[E^{\le J}[\mathfrak G]=\frac{G_{\mathrm{reg}}Q_f}{4\pi^2H}\sum_{0<|j|\le J}\frac1{j^2}\sum_mV\bigl(\frac mM\bigr)a_f(m)\sum_{r'\in U(Q_f)}\widehat P\bigl(j\overline{mr'}\bigr)\sum_h\mu_h\sum_o\sum_{x:\ (m,h,o,x)\ \mathrm{good}}S^{(h,o,r')}_{m,x,j}(I_x),\tag{R}\]
where \(\mu_h=1/w_h\) (\(\Delta<0\)) or \(1\) (\(\Delta>0\)). The row
sum is
\[S_{m,x,j}(I)=\sum_{y\in I}\mathbf 1_{(x,y)=1}\,w(Q)\,\Phi_j(y)\,\Theta_j(y),\qquad w(Q)=h(Q)\mu^2(Q)\mathbf 1_{(Q,Q_fm)=1}\mathbf 1_{Q\equiv r'\,(Q_f)},\]
with:

\begin{itemize}
\tightlist
\item
  the slow amplitude
  \(\Phi_j(y)=\psi(Q)V(Q/K)\bigl(1-e(jH/(mQ_fQ))\bigr)e\bigl(j\varepsilon\mathcal L/(NQ)\bigr)\);
\item
  the arithmetic phase \(\Theta_j\):

  \begin{itemize}
  \tightlist
  \item
    \(\Theta_j=e_N(-j\varepsilon\mathcal L\bar Q)\) if \(g_x=1\) and
    \((Q,N)=1\);
  \item
    \(\Theta_j=\Xi_x(y)e_N(-j\varepsilon(\mathcal L/g_x)\overline{Q/g_x})\)
    if \(g_x>1\) and \((Q/g_x,Ng_x)=1\), where \(\Xi_x\) is as in Lemma
    6.2 with \(Q\) in place of \(k\);
  \item
    \(\Theta_j=0\) otherwise (\textbf{zero extension}, R1/R1').
  \end{itemize}
\item
  \textbf{(Y) \(y\)-long rows.} Here the long coordinate is \(y\) and
  the row variable is \(x\in I_y\). The row sum is
  \[S^{Y}_{m,y,j}(I)=\sum_{x\in I}\mathbf 1_{(x,y)=1}\,w(Q)\,\Phi^Y_j(x)\,\Theta^{\top}_{-j}(x),\]
  \[\Phi^Y_j(x)=\psi(Q)V(Q/K)\bigl(1-e(jH/(mQ_fQ))\bigr)e\bigl(-j\varepsilon'\mathcal L_y/(N'Q)\bigr),\]
  where \(\Theta^\top\) is the arithmetic phase above for the transposed
  form \(Q_h^\top\) in the variables \((y,x)\), with \(N'\),
  \(\varepsilon'\), \(\mathcal L_y\), \(g_Y\) in place of \(N\),
  \(\varepsilon\), \(\mathcal L\), \(g_x\). The Bernoulli factor is the
  same as on \(x\)-long rows; only the slow and arithmetic phases change
  sign. In (R), \(S^{(h,o,r')}_{m,x,j}\) stands for \(S^Y_{m,y,j}\) when
  \(o\) is \(y\)-long.
\end{itemize}

\emph{Proof.} Expand the definition of \(E^{\le J}[\mathfrak G]\).

\begin{itemize}
\tightlist
\item
  \textbf{Weights.} \(c(m,\mathfrak r)q\) is given in §5.2. On primitive
  pairs, \(k=Q\in\mathscr S\) with \((k,m)=1\) and \(k\equiv r'\) is
  equivalent to \(w(Q)\neq0\), by Lemma 6.6(i) below, and then
  \(w(Q)=h(Q)\).
\item
  \textbf{Strata.}
  \(\widehat P(j\overline{mk})=\widehat P(j\overline{mr'})\) on the
  stratum \(r'=k\bmod Q_f\).
\item
  \textbf{Phase.} In \(E^{\le J}\) the root phase is
  \(e_k(-j\nu\overline{mQ_f})\) and the Bernoulli factor is
  \(1-e(-jH/q)\). Lemma 6.2 at frequency \(-j\) writes the root phase as
  \(e(-j\varepsilon\mathcal L/(Nk))\,\Theta_{-j}\) on \(x\)-long rows,
  and as \(e(j\varepsilon'\mathcal L_y/(N'k))\,\Theta^\top_{j}\) on
  \(y\)-long rows. Re-index \(j\mapsto-j\) in the whole sum; this
  preserves \(|j|\) and \((N,j)\), it turns \(1-e(-jH/q)\) into
  \(1-e(jH/q)\) on every row, and it leaves
  \(\widehat P(j\overline{mr'})\) unchanged because \(\widehat P\) is
  even. The result is \(\Phi_j\Theta_j\) on \(x\)-long rows and
  \(\Phi^Y_j\Theta^\top_{-j}\) on \(y\)-long rows.
\item
  \textbf{Zero extension.} On the support it is never triggered (Lemma
  6.2). \ensuremath{\blacksquare}
\end{itemize}

\subsubsection{6.4 Supports and the signed level
identity}\label{supports-and-the-signed-level-identity}

\textbf{Definition.} Fix a row \((h,o,x)\), \(m\in\mathscr S\) and a
stratum \(r'\). Put

\begin{itemize}
\tightlist
\item
  \(\Omega_{\mathrm{sf}}=\{y\in I_x:(x,y)=1,\ w(Q)\ne0\}\);
\item
  \(\Omega_0=\{y\in I_x:(x,y)=1,\ (Q,Q_fm)=1,\ Q\equiv r'\ (Q_f),\ \text{and R1 or R1' holds}\}\),
  where R1 means \((Q,N)=1\) if \(g_x=1\) and R1' means
  \((Q/g_x,Ng_x)=1\) if \(g_x>1\). Squarefreeness is \textbf{not}
  imposed;
\item
  \(\Omega_0^\flat(x)=\{y\in I_x:(x,y)=1,\ (Q,Q_f)=1,\ v_p(Q)=1\ \forall p\mid g_x\}\).
\end{itemize}

\(\Omega_0^\flat(x)\) does not depend on \(m\), \(r'\), \(j\), \(q_1\)
or \(q_2\).

\textbf{Lemma 6.5 (relations between the supports).}

\begin{itemize}
\tightlist
\item
  \textbf{(a)} \(\Omega_{\mathrm{sf}}=\Omega_0\cap\{\mu^2(Q)=1\}\).
\item
  \textbf{(b)} If \((g_x,Q_fm)>1\) then
  \(\Omega_0=\Omega_{\mathrm{sf}}=\emptyset\). Otherwise
  \(\Omega_0=\{y\in I_x:\ Q\equiv r'\ (Q_f),\ (P_x(y),N)=1\}\).
\item
  \textbf{(c)} \(\Omega_0\subseteq\Omega_0^\flat(x)\).
\item
  \textbf{(d)} On \(\Omega_0\), the phase \(\Theta_j\) is not
  zero-extended.
\end{itemize}

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  \textbf{(a), inclusion \(\subseteq\).} If \(y\in\Omega_{\mathrm{sf}}\)
  and \(p\mid(Q,x)\), then \(p\mid C_h\), so \(p\mid g_x\).
  Squarefreeness then gives R1 (if \(g_x=1\)) or R1'.
\item
  \textbf{(a), inclusion \(\supseteq\).} Immediate.
\item
  \textbf{(b)} If \((g_x,Q_fm)>1\), then \(g_x\mid Q\) forces
  \((Q,Q_fm)>1\). Otherwise,
  \(\operatorname{rad}(Ng_x)=\operatorname{rad}N\), so R1/R1' is
  \((P_x,N)=1\). This implies \((Q,Q_fm)=1\). It also implies
  primitivity: if \(p\mid(x,y)\) then \(p^2\mid Q\), \(p\mid N\), and
  \(p\nmid g_x\) would give \(p\mid P_x\), while \(p\mid g_x\) would
  give \(v_p(Q)=1\); both are impossible.
\item
  \textbf{(c)} R1' gives \(v_p(Q)=1\) at \(p\mid g_x\).
\item
  \textbf{(d)} By definition. \ensuremath{\blacksquare}
\end{itemize}

\textbf{Lemma 6.6 (local structure; no squarefreeness used).} Let
\(y\in\Omega_0^\flat(x)\).

\begin{itemize}
\tightlist
\item
  \textbf{(i)} Every prime \(p\mid Q\) is regular split, and
  \(K/2\le Q\le2K\) on \(I_x\).
\item
  \textbf{(ii)} If \(p\mid(Q,x)\), then \(p\mid g_x\) and \(v_p(Q)=1\).
\item
  \textbf{(iii)} If \(e\in\mathscr S\) and \(e^2\mid Q\), then
  \((e,x)=(e,g_x)=1\). If moreover \(y\in\Omega_0\), then \((e,N)=1\).
\item
  \textbf{(iv)} For every prime \(p\ge3\) with \(p\nmid x\Delta\) and
  every \(\nu\ge1\): \(\#\{Y\bmod p^\nu:p^\nu\mid Q_h(x,Y)\}\le2\), and
  \(\le1\) if \(p\mid C_h\). The same holds for
  \(\#\{t\bmod p^\nu:p^\nu\mid C_ht^2+B_ht+A_h\}\).
\end{itemize}

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  \textbf{(i)} \((Q,Q_f)=1\) gives \(p\notin\mathcal S_f\). A primitive
  zero of \(Q_h\) modulo an odd \(p\nmid\Delta\) exists iff
  \((\Delta/p)=1\).
\item
  \textbf{(ii)} \(p\mid x\) and \(p\mid Q\) give \(p\mid C_hy^2\), and
  \(p\nmid y\).
\item
  \textbf{(iii)} By (ii), \(p\mid e\) cannot divide \(x\); it cannot
  divide \(g_x\) since \(v_p(Q)\ge2\). On \(\Omega_0\):

  \begin{itemize}
  \tightlist
  \item
    regular rows give \((Q,N)=1\);
  \item
    on I1 rows, \(p\nmid g_x\) gives \(p\mid P_x\), and \((P_x,N)=1\).
  \end{itemize}
\item
  \textbf{(iv)}

  \begin{itemize}
  \tightlist
  \item
    If \(p\nmid C_h\): a quadratic with discriminant
    \(\Delta x^2\not\equiv0\) has at most two simple roots.
  \item
    If \(p\mid C_h\): then \(p\nmid B_h\) and the reduction is linear
    with unit slope.
  \end{itemize}

  Hensel lifting is unique for simple roots. \ensuremath{\blacksquare}
\end{itemize}

\emph{Witnesses showing these hypotheses are needed.} Take \(x^2+y^2\),
\(x=91\), \(e=13\). Without \((e,x)=1\) there are \(13\) roots mod
\(169\); all these classes have \(13\mid(x,y)\) and so are empty in
\(\Omega_0\).

\textbf{Level functions.} For every integer \(Q\ge1\) put
\[\tilde h(Q)=\sum_{d\in\mathscr S,\,d\mid Q}\lambda(d),\qquad h_\le(Q)=\sum_{d\in\mathscr S,\,d\mid Q,\,d\le Z}\lambda(d),\qquad h_>=\tilde h-h_\le\ge0,\]
\[\mu^2_\le(Q)=\sum_{e\in\mathscr S,\,e\le Z,\,e^2\mid Q}\mu(e),\qquad\mu^2_>(Q)=\sum_{e\in\mathscr S,\,e>Z,\,e^2\mid Q}\mu(e).\]
Note that
\(\tilde h(Q)=\prod_{p\mid Q,\,p\text{ reg. split}}\frac p{p-4}\).

\textbf{Lemma 6.7 (pointwise signed identity).} If every prime factor of
\(Q\) is regular split, then:

\begin{itemize}
\tightlist
\item
  \(\mu^2(Q)=\mu^2_\le(Q)+\mu^2_>(Q)\);
\item
  \(\tilde h(Q)=h(Q)\) if \(Q\) is squarefree;
\item
  \[\mu^2(Q)\tilde h(Q)=\sum_{d,e\in\mathscr S,\ d,e\le Z}\lambda(d)\mu(e)\mathbf 1_{d\mid Q}\mathbf 1_{e^2\mid Q}+\mu^2(Q)h_>(Q)+\mu^2_>(Q)h_\le(Q).\tag{S.3}\]
\end{itemize}

\emph{Proof.} We have \(\mu^2(Q)=\sum_{e^2\mid Q}\mu(e)\), and every
\(e\) with \(\mu(e)\ne0\) and \(e^2\mid Q\) lies in \(\mathscr S\). The
right side of (S.3) is
\(h_\le\mu^2_\le+\mu^2(\tilde h-h_\le)+(\mu^2-\mu^2_\le)h_\le\).
\ensuremath{\blacksquare}

\textbf{Proposition 6.8 (exact signed row identity).} For every finite
\(I\subseteq I_x\) and every complex weight \(\phi\),
\[\sum_{y\in I}\mathbf 1_{(x,y)=1}w(Q)\phi(y)=\sum_{\substack{d,e\in\mathscr S\\d,e\le Z}}\lambda(d)\mu(e)\!\!\sum_{\substack{y\in I\cap\Omega_0\\ d\mid Q,\,e^2\mid Q}}\!\!\phi(y)+\sum_{y\in I\cap\Omega_0}\mu^2(Q)h_>(Q)\phi(y)+\sum_{y\in I\cap\Omega_0}\mu^2_>(Q)h_\le(Q)\phi(y).\]
All three pieces are summed over the \textbf{same} set \(\Omega_0\).

\emph{Proof.} The left side equals
\(\sum_{I\cap\Omega_{\mathrm{sf}}}h\phi\). By Lemma 6.5(a),
\(\mathbf 1_{\Omega_{\mathrm{sf}}}=\mathbf 1_{\Omega_0}\mu^2(Q)\), and
\(h=\tilde h\) where \(\mu^2=1\). Then apply (S.3) pointwise on
\(\Omega_0\), which is legitimate by Lemma 6.6(i), and interchange the
finite sums. \ensuremath{\blacksquare}

Summing the main term over the squarefree set only, while summing the
tails over \(\Omega_0\), is \textbf{not} an identity: this changes the
exact algebraic identity.

\subsubsection{6.5 The row estimate}\label{the-row-estimate}

\textbf{Proposition 6.9 (row estimate).} There is \(H_0(f,\sigma)\) such
that the following holds for all data satisfying (H1)--(H8). Here the
constants occurring in Steps 1--6 and conditions c12 and c13 depend only
on \(f\) and the fixed class/sector data, and not on \(\sigma\) or
\(\varepsilon_0\):

\begin{itemize}
\tightlist
\item
  \textbf{(H1)} \(H\ge H_0\).
\item
  \textbf{(H2)} \((M,K)\) is a central block with \(M\ge\frac12\) and
  \(K\ge K_{\mathrm{cut}}/4\). Put \(X=\sqrt K\) and
  \(Y_{\mathrm{lev}}=XL^{-33}\). Then
  \(X\ge\frac12e^{\frac12L^{11/12+\sigma}}\) and \(\log2X^2\le2L\).
\item
  \textbf{(H3)} A class \(h\), an orientation, and a stratum \(r'\) are
  fixed.
\item
  \textbf{(H4)} \(m\in\mathscr S\) with \(V(m/M)\ne0\).
\item
  \textbf{(H5)} \(c_0X\le|x|\le C_0X\).
\item
  \textbf{(H6)} \(q_1\) is admissible (§6.3).
\item
  \textbf{(H7)} \(0<|j|\le J\).
\item
  \textbf{(H8)} \(I=[y_1,y_2]\cap\mathbb Z\) lies in one maximal
  interval of \(I_x\).
\end{itemize}

For such data and \textbf{for every complex function \(\Phi\) on \(I\)},
\[\bigl|\sum_{y\in I}\mathbf 1_{(x,y)=1}\,w(Q)\,\Phi(y)\,\Theta_j(y)\bigr|\le\bigl(|\Phi(y_2)|+V_I(\Phi)\bigr)\bigl[C_fXL^{-30}\tau(N)^2(N,j)^{1/4}+c_*(\log L)^4\,\mathcal T^{\mathrm{large}}(x)\bigr],\tag{6.9}\]
where
\[\mathcal T^{\mathrm{large}}(x)=\#\{(y,e):\ y\in I_x\cap\Omega_0^\flat(x),\ e\in\mathscr S,\ e>Y_{\mathrm{lev}},\ e^2\mid Q_h(x,y)\}.\]
Here \(V_I(\Phi)=\sum_{y_1\le u<y_2}|\Phi(u+1)-\Phi(u)|\). The quantity
\(\mathcal T^{\mathrm{large}}(x)\) depends only on \((h,o,x,K,H)\). The
constant \(C_f\) is uniform in all data, including \(\Phi\). In
particular, with \(\Phi=\Phi_j\) the left side of (6.9) is
\(|S_{m,x,j}(I)|\).

\textbf{Remark (\(y\)-long rows).} By Lemma 6.4(Y), the \(y\)-long row
sum is
\[S^Y_{m,y,j}(I)=\sum_{x\in I}\mathbf 1_{(x,y)=1}w(Q)\Phi^Y_j(x)\Theta^\top_{-j}(x).\]
Two different things happen to the frequency, and they must be kept
apart.

\begin{itemize}
\tightlist
\item
  The \textbf{arithmetic phase} \(\Theta^\top_{-j}\) is the phase
  \(\Theta\) of this section for the transposed form
  \(Q_h^\top=[C_h,B_h,A_h]\) in the variables \((y,x)\) (long coordinate
  \(y\), row variable \(x\)), with \(N'=R|y|\),
  \(\varepsilon'=\operatorname{sgn}(y)\), \(\mathcal L_y\) and \(g_Y\)
  in place of \(N\), \(\varepsilon\), \(\mathcal L\) and \(g_x\),
  \textbf{evaluated at frequency \(-j\)} (Lemma 6.2(Y)).
\item
  The \textbf{amplitude}
  \(\Phi^Y_j(x)=\psi(Q)V(Q/K)\bigl(1-e(jH/(mQ_fQ))\bigr)e\bigl(-j\varepsilon'\mathcal L_y/(N'Q)\bigr)\)
  keeps the Bernoulli factor at frequency \(+j\). It is \textbf{not} the
  amplitude \(\Phi^\top_{-j}\) of the transposed row, whose Bernoulli
  factor would be \(1-e(-jH/(mQ_fQ))\).
\end{itemize}

Since (6.9) holds for an arbitrary amplitude, it applies to the
transposed datum at frequency \(-j\) with \(\Phi=\Phi^Y_j\):
\[|S^Y_{m,y,j}(I)|\le\bigl(|\Phi^Y_j(x_2)|+V_I(\Phi^Y_j)\bigr)\bigl[C_fXL^{-30}\tau(N')^2(N',j)^{1/4}+c_*(\log L)^4\,\mathcal T^{{\mathrm{large}},\top}(y)\bigr],\]
with \(\mathcal T^{{\mathrm{large}},\top}(y)\) defined as
\(\mathcal T^{\mathrm{large}}\) for the transposed form. This is
legitimate because:

\begin{itemize}
\tightlist
\item
  hypotheses (H1)--(H8) hold for the transposed datum: (H5) holds for
  the long coordinate \(y\) (§6.1); (H6) refers to \(N'\),
  \(P_{\mathrm{sat}}(N')\) and \(B_{\mathrm{bad}}\), which is symmetric
  in \(A_h\) and \(C_h\); no hypothesis involves the sign of \(j\);
\item
  the proof uses the amplitude only through Step 0 (Lemma 6.8A), which
  holds for every \(\Phi\);
\item
  the proof uses \(\Theta\) only through Proposition 6.8 (with
  \(\phi=\Theta\)) and through the phase \(F\) of Step 4, and the sign
  of \(F\) is irrelevant to Lemmas 6.12--6.16: the coefficient of the
  rational function in Lemma 6.15 only needs to be a unit, and
  \((q_2,-jh)=(q_2,jh)\);
\item
  the right side depends on \(j\) only through \(|j|\) and \((N',j)\).
\end{itemize}

\emph{Proof.} If \((g_x,Q_fm)>1\), the sum in (6.9) is \(0\): its terms
vanish off \(\Omega_{\mathrm{sf}}\), which is empty by Lemma 6.5(b).
Assume otherwise.

\textbf{Step 0 (amplitude).} We use:

\textbf{Lemma 6.8A (Abel summation).} Let \(I=[y_1,y_2]\cap\mathbb Z\)
and let \(a,\Phi:I\to\mathbb C\) be arbitrary. Put
\(A(u)=\sum_{y_1\le y\le u}a(y)\). Then
\[\sum_{y\in I}a(y)\Phi(y)=\Phi(y_2)A(y_2)-\sum_{y_1\le u<y_2}\bigl(\Phi(u+1)-\Phi(u)\bigr)A(u),\]
and hence
\(\bigl|\sum_{y\in I}a(y)\Phi(y)\bigr|\le\bigl(|\Phi(y_2)|+V_I(\Phi)\bigr)\max_{u\in I}|A(u)|\).

\emph{Proof.} Write \(a(y)=A(y)-A(y-1)\), with \(A(y_1-1)=0\), and sum
by parts. \ensuremath{\blacksquare}

Put \(a(y)=\mathbf 1_{(x,y)=1}w(Q)\Theta_j(y)\). By Lemma 6.8A it
suffices to bound \(|\sum_{y\in I'}a(y)|\) uniformly over the initial
segments \(I'=[y_1,u]\cap\mathbb Z\), \(u\in I\). This is the only place
where the amplitude enters the proof. Fix such an \(I'\). Proposition
6.8 with \(\phi=\Theta_j\) gives
\(\sum_{I'}a=\mathfrak M+\mathfrak T_1+\mathfrak T_2\), where
\(\mathfrak M\) is the level sum and \(\mathfrak T_1,\mathfrak T_2\) are
the two tails. Note \(|\Theta_j|\le1\), and on \(\Omega_0\) the phase
\(\Theta_j\) is not zero-extended (Lemma 6.5(d)).

\textbf{Step 1 (first tail).} We claim that for every interval
\(I^\circ\) and every \(d\in\mathscr S\),
\[\#\{y\in I^\circ\cap\Omega_0:d\mid Q\}\le g_x2^{\omega(d)}(|I^\circ|/d+1).\]
Indeed, let \(d'=d/(d,g_x)\) and \(p\mid d'\). Then \(p\mid P_x(y)\), so
\(p\nmid N\) and \(p\nmid x\), and there are at most \(2\) roots mod
\(p\) (Lemma 6.6(iv)). Use the CRT, and \(d'\ge d/g_x\).

Since \(\lambda\ge0\),
\(h_>(Q)=\sum_{d\mid Q,\,d\in\mathscr S,\,d>Z}\lambda(d)\),
\(d\mid Q\le2K\) forces \(d\le2K\), \(|I'|\le C_rX\) and
\(g_x\le\operatorname{rad}(C_h)\le C_f\),
\[|\mathfrak T_1|\le\sum_{\substack{d\in\mathscr S\\Z<d\le2K}}\lambda(d)\,\#\{y\in I'\cap\Omega_0:d\mid Q\}\le C_f\bigl(X\sum_{\substack{d\in\mathscr S\\d>Z}}\frac{\lambda(d)2^{\omega(d)}}d+\sum_{\substack{d\in\mathscr S\\d\le2K}}\lambda(d)2^{\omega(d)}\bigr).\]
\emph{The first sum (Rankin's trick).} Put \(u=1/\log Z\). Since
\((d/Z)^{1-u}\ge1\) for \(d>Z\), and
\(\lambda(p)2^{\omega(p)}=\frac8{p-4}\),
\[\sum_{d>Z}\frac{\lambda(d)2^{\omega(d)}}d\le Z^{-1+u}\sum_{d\in\mathscr S}\frac{\lambda(d)2^{\omega(d)}}{d^{u}}=\frac eZ\prod_{p\ \text{reg. split}}\bigl(1+\frac{8p^{-u}}{p-4}\bigr).\]
For \(p\le Z\) use \(p^{-u}\le1\):
\(\prod_{5\le p\le Z}(1+\frac8{p-4})\le\exp\bigl(\sum_{5\le p\le Z}\frac8{p-4}\bigr)\le C(\log Z)^8\),
by Mertens' theorem. For \(p>Z\) (so \(p\ge8\)) use
\(\frac{8p^{-u}}{p-4}\le16p^{-1-u}\). By partial summation and
Chebyshev's bound \(\pi(t)\le2t/\log t\) \((t\ge2)\),
\[\sum_{p>Z}p^{-1-u}\le(1+u)\int_Z^\infty\frac{\pi(t)}{t^{2+u}}\,dt\le2(1+u)\int_Z^\infty\frac{dt}{t^{1+u}\log t}=2(1+u)\int_1^\infty\frac{e^{-v}}v\,dv=2(1+u)E_1(1)\le1,\]
by the substitution \(v=u\log t\) (\(u\log Z=1\);
\(E_1(1)=0.2193\ldots\); \(u\le1\)). So the product over \(p>Z\) is at
most \(e^{16}\), and
\(\sum_{d>Z}\lambda(d)2^{\omega(d)}/d\le C(\log Z)^8/Z\). \emph{The
second sum} is at most
\(\prod_{5\le p\le2K}(1+\frac8{p-4})\le C(\log2K)^8\le C(2L)^8\), by
Mertens' theorem and \(\log2K\le2L\) (H2). With \(Z=L^{32}\) this gives
\(|\mathfrak T_1|\le C_f\bigl(X(32\log L)^8L^{-32}+(2L)^8\bigr)\le C_fXL^{-31}\),
by conditions c12 and c6 of §11.2.

\textbf{Step 2 (size of \(h_\le\)).} On \(\Omega_0\):
\(0\le h_\le\le\tilde h(Q)\le\prod_{5\le p\le\pi_r}(1-4/p)^{-1}\le c_*(\log L)^4\).
Here \(r=\omega(Q)\le\log_5(2K)\le2L\), and \(\pi_r\) is the \(r\)-th
prime \(\ge5\).

\textbf{Step 3 (second tail).} Since
\(|\mu^2_>(Q)|\le\#\{e\in\mathscr S:e>Z,e^2\mid Q\}\),
\[|\mathfrak T_2|\le c_*(\log L)^4(\mathcal T^{\mathrm{med}}+\mathcal T^{\mathrm{large}}(x)),\]
where \(\mathcal T^{\mathrm{med}}\) counts pairs \((y,e)\) with
\(y\in I_x\cap\Omega_0\) and \(Z<e\le Y_{\mathrm{lev}}\). For the large
range we use \(\Omega_0\subseteq\Omega_0^\flat\).

For fixed \(e\) the admissible \(y\bmod e^2\) number at most
\(2^{\omega(e)}=\tau(e)\): at each \(p\mid e\) we have \(p\nmid x\)
(Lemma 6.6(iii)), \(p\ge5\) and \(p\nmid\Delta\), so \(Q_h(x,\cdot)\)
has at most \(2\) roots modulo \(p^2\) (Lemma 6.6(iv)), and the CRT
applies. As \(I_x\) is a union of at most \(C_f\) intervals of total
length \(\le C_rX\),
\[\mathcal T^{\mathrm{med}}\le C_f\sum_{Z<e\le Y_{\mathrm{lev}}}\tau(e)\bigl(\frac X{e^2}+1\bigr)\le C_f\bigl(\frac{2X(\log Z+2)}Z+Y_{\mathrm{lev}}(\log Y_{\mathrm{lev}}+1)\bigr)\le C_fXL^{-32}\log L,\]
by \(\sum_{e>Z}\tau(e)e^{-2}\le2(\log Z+2)/Z\) and
\(\sum_{e\le Y}\tau(e)\le Y(\log Y+1)\) (both proved in Lemma 6.18
below), \(\log Y_{\mathrm{lev}}\le\log X\le L\), \(Z=L^{32}\) and
\(Y_{\mathrm{lev}}=XL^{-33}\). (The cut-off
\(Y_{\mathrm{lev}}=XL^{-33}\) is chosen so that the ``+1'' terms, which
total \(\le C_fY_{\mathrm{lev}}(\log Y_{\mathrm{lev}}+1)\), are
\(\le C_fXL^{-32}\).) Hence
\[|\mathfrak T_2|\le c_*(\log L)^4\cdot C_fXL^{-32}\log L+c_*(\log L)^4\mathcal T^{\mathrm{large}}(x)\le C_fXL^{-31}+c_*(\log L)^4\mathcal T^{\mathrm{large}}(x),\]
using \((\log L)^5\le L\) (condition c25 of §11.2).

\textbf{Step 4 (levels, classes and zero extension at the step primes).}
Throughout Steps 4--6 the standing assumption \((g_x,Q_fm)=1\) of this
proof is in force; otherwise \(S=0\) by Lemma 6.5(b). Lemmas 6.10--6.11
and the mask identity (6.1) below are stated under it. Fix \((d,e)\)
with \(d,e\le Z\). Put
\[d'=d/(d,g_x),\qquad a^\sharp=\operatorname{lcm}(Q_f,g_x,d',e^2),\qquad a_0=\operatorname{lcm}(d,e^2).\]
Let \(\mathscr C\) be the set of classes \(c\bmod a^\sharp\) on which
\(Q\equiv r'\), \(d'\mid Q\) and \(e^2\mid Q\). Let
\[\mathscr C^*=\{c\in\mathscr C:\ P_x(c)\not\equiv0\pmod p\ \text{for every prime }p\mid(a^\sharp,N)\},\qquad q_1^\natural=\prod_{p\mid q_1,\,p\nmid a^\sharp}p .\]
On I1 rows \(g_x\mid Q\) identically, so \(d\mid Q\iff d'\mid Q\).

\textbf{Lemma 6.10 (admissible classes).} Assume \((g_x,Q_fm)=1\). If
\(\mathscr C^*=\emptyset\), there is nothing to count. If
\(\mathscr C^*\ne\emptyset\), then \((d'e,N)=1\) and \((e,g_x)=1\), and
\(\#\mathscr C^*\le Q_fg_x2^{\omega(d')+\omega(e)}\). In all cases
\(\#\mathscr C^*\le Q_fg_x2^{\omega(d')+\omega(e)}\).

\emph{Proof.} Suppose \(\mathscr C^*\ne\emptyset\) and fix
\(c\in\mathscr C^*\). Let \(p\mid d'e\) with \(p\mid N\). Then
\(p\mid(a^\sharp,N)\), so \(P_x(c)\not\equiv0\pmod p\) by the definition
of \(\mathscr C^*\); and \(p\mid Q(c)\), because \(d'\mid Q(c)\) and
\(e^2\mid Q(c)\). Either \(p\nmid g_x\), and then
\(P_x(c)\equiv\bar g_xQ(c)\equiv0\pmod p\); or \(p\mid g_x\), and then
\(p\nmid d'\) (since \(d'=d/(d,g_x)\) with \(d\) squarefree), so
\(p\mid e\), and \(p^2\mid Q(c)\) with \(v_p(g_x)=1\) gives
\(p\mid P_x(c)\). Both are contradictions. Hence \((d'e,N)=1\); in
particular \((e,g_x)=1\), because \(g_x\mid x\mid N\).

\emph{The count} (still with \(\mathscr C^*\ne\emptyset\)). The factors
\(Q_f\), \(g_x\) and \(\operatorname{lcm}(d',e^2)\) of
\(a^\sharp=\operatorname{lcm}(Q_f,g_x,d',e^2)\) are pairwise coprime:
\((Q_f,g_x)=1\) is the standing assumption; \((Q_f,d'e)=1\) because
\(d,e\in\mathscr S\); \((g_x,d')=1\) because \(d\) is squarefree; and
\((g_x,e)=1\) was just shown. So
\(a^\sharp=Q_f\cdot g_x\cdot\operatorname{lcm}(d',e^2)\), and by the CRT
a class modulo \(a^\sharp\) is a triple of classes modulo the three
factors. The condition \(Q\equiv r'\pmod{Q_f}\) allows at most \(Q_f\)
classes modulo \(Q_f\); there is no condition modulo \(g_x\); and the
conditions \(d'\mid Q\), \(e^2\mid Q\) allow, at each \(p\mid d'e\), at
most \(2\) classes modulo \(p^{\nu_p}\),
\(\nu_p=v_p(\operatorname{lcm}(d',e^2))\), by Lemma 6.6(iv), which
applies because \(p\ge5\), \(p\nmid\Delta\) and \(p\nmid x\) (from
\((d'e,N)=1\)). Hence
\(\#\mathscr C^*\le\#\mathscr C\le Q_fg_x2^{\omega(d'e)}\le Q_fg_x2^{\omega(d')+\omega(e)}\).
\ensuremath{\blacksquare}

\textbf{Lemma 6.11 (step coprimality).} If \(\mathscr C^*\ne\emptyset\),
then \((a^\sharp,q_2)=1\).

\emph{Proof.} \((q_2,B_{\mathrm{bad}})=1\) and
\(Q_fg_x\mid B_{\mathrm{bad}}\). Moreover \((d'e,N)=1\) and
\(q_2\mid N\). \ensuremath{\blacksquare}

\textbf{Mask decomposition.} Assume \((g_x,Q_fm)=1\). Then for every
\(y\in I'\):
\[\mathbf 1_{\Omega_0}(y)\mathbf 1_{d\mid Q}\mathbf 1_{e^2\mid Q}=\sum_{c\in\mathscr C^*}\mathbf 1_{y\equiv c\,(a^\sharp)}\,\mathbf 1_{(P_x(y),q_1^\natural)=1}\,\mathbf 1_{(P_x(y),q_2)=1}.\tag{6.1}\]
\emph{Proof of (6.1).} By Lemma 6.5(b),
\(\mathbf 1_{\Omega_0}(y)=\mathbf 1_{Q\equiv r'\,(Q_f)}\mathbf 1_{(P_x(y),N)=1}\)
for \(y\in I_x\); and \(d\mid Q\iff d'\mid Q\), because
\((d,g_x)\mid g_x\mid Q\) identically. The conditions
\(Q\equiv r'\ (Q_f)\), \(d'\mid Q\), \(e^2\mid Q\) depend only on
\(y\bmod a^\sharp\); they define \(\mathscr C\). For a prime
\(p\mid a^\sharp\), \(P_x(y)\bmod p\) depends only on \(y\bmod p\), as
\(P_x\in\mathbb Z[y]\).

\begin{itemize}
\tightlist
\item
  \emph{If \(\mathscr C^*=\emptyset\):} if the left side were \(1\), the
  class \(c=y\bmod a^\sharp\) would lie in \(\mathscr C\), and
  \((P_x(y),N)=1\) would give \(P_x(c)\not\equiv0\) modulo every
  \(p\mid(a^\sharp,N)\); so \(c\in\mathscr C^*\), which is impossible.
  Both sides vanish.
\item
  \emph{If \(\mathscr C^*\ne\emptyset\):} every prime \(p\mid N\)
  divides exactly one of \(q_1,q_2\) (Lemma 6.3), and
  \((a^\sharp,q_2)=1\) by Lemma 6.11. So the primes of \(N\) are
  partitioned into those dividing \((a^\sharp,N)\), those dividing
  \(q_1^\natural=\prod_{p\mid q_1,\,p\nmid a^\sharp}p\), and those
  dividing \(q_2\). Accordingly \(\mathbf 1_{(P_x(y),N)=1}\) is the
  product of
  \(\mathbf 1_{P_x(y)\not\equiv0\ (p)\ \forall p\mid(a^\sharp,N)}\),
  which depends only on \(y\bmod a^\sharp\), and of
  \(\mathbf 1_{(P_x(y),q_1^\natural)=1}\mathbf 1_{(P_x(y),q_2)=1}\).
  Summing over the classes \(c\bmod a^\sharp\) gives (6.1).
  \ensuremath{\blacksquare}
\end{itemize}

Lemma 6.11 is used only when \(\mathscr C^*\ne\emptyset\). When
\(\mathscr C^*=\emptyset\) its conclusion may fail (for instance if a
prime of \(d'\) divides both \(x\) and \(q_2\)), but then (6.1) holds
with both sides \(0\). \emph{Counterexample to omitting the standing
assumption.} Without \((g_x,Q_fm)=1\), (6.1) can fail. Take \(f=t^2+1\)
(\(Q_f=12\)), the form \([1,4,5]\), \(x=-25\) (so \(g_x=5\)), \(m=5\),
\(r'=5\), \(d=e=1\), \(q_1=N=1500\) and \(y=-14\). Then the left side
vanishes, since \((Q,Q_fm)=(3005,60)=5\). The right side equals \(1\):
\(a^\sharp=60\), the class \(c=46\) satisfies
\(Q(c)=6605\equiv5\pmod{12}\) and \(P_x(c)=1321\) is a unit modulo
\(2,3,5\), and \(q_1^\natural=q_2=1\). Such rows have \(S=0\) and are
excluded at the start of the proof.

\textbf{The level sum.} On I1 rows \(\Xi_x\) is constant on classes mod
\(a^\sharp\), since \(g_x\mid a^\sharp\); on regular rows set
\(\Xi\equiv1\). Hence
\[\mathfrak M=\sum_{d,e}\lambda(d)\mu(e)\sum_{c\in\mathscr C^*}\Xi(c)\sum_{t=t_1}^{t_2}z_t^{(c)},\qquad z_t=\mathbf 1_{(P_x(y_t),q_1^\natural)=1}\mathbf 1_{(P_x(y_t),q_2)=1}e_N(F(y_t)),\]
where:

\begin{itemize}
\tightlist
\item
  \(y_t=c+a^\sharp t\), and the progression in \(I'\) has length
  \(T\le|I'|/a^\sharp+1\le C_rX/a_0+1\), because \(|I'|\le C_rX\) and
  \(a_0=\operatorname{lcm}(d,e^2)\) divides \(a^\sharp\) (as
  \(d=d'\cdot(d,g_x)\) divides \(\operatorname{lcm}(d',g_x)\));
\item
  \(F(y)=-j\varepsilon(\mathcal L/g_x)\overline{P_x(y)}\pmod N\), with
  \(g_x=1\) on regular rows.
\end{itemize}

\textbf{Lemma 6.12 (Möbius primes are non-degenerate).} For
\(c\in\mathscr C^*\) and every prime \(p\mid q_1^\natural\),
\(t\mapsto P_x(c+a^\sharp t)\bmod p\) is a nonzero polynomial of degree
\(\le2\). Hence
\(\#\{t\bmod r:r\mid P_x(c+a^\sharp t)\}\le2^{\omega(r)}\) for
squarefree \(r\mid q_1^\natural\), and
\(\sum_{r\mid q_1^\natural}2^{\omega(r)}\le3^{\omega(q_1)}\).

\emph{Proof.} \(p\nmid a^\sharp\), so \(p\nmid g_x\). Write
\(g_xP_x(c+a^\sharp t)=C_h(a^\sharp)^2t^2+(2C_hc+B_hx)a^\sharp t+Q_h(x,c)\).
If all three coefficients vanish mod \(p\):

\begin{itemize}
\tightlist
\item
  then \(p\mid C_h\);
\item
  then \(p\mid B_hx\);
\item
  then \(p\mid A_hx^2\).
\end{itemize}

If \(p\mid x\), then \(p\mid g_x\), which is excluded. So
\(p\mid(A_h,B_h,C_h)\), contradicting primitivity.
\ensuremath{\blacksquare}

The hypothesis \(p\nmid a^\sharp\) is necessary. Witness: for
\(x^2+y^2\), \(m=5\), \(x=91\), \(d=5\), we have \(5\mid P_x\) on whole
classes.

\textbf{Lemma 6.13 (spaced van der Corput).} Let \((z_t)\) be supported
on \(T\) consecutive integers with \(|z_t|\le1\). Let
\(\mathcal H,q_1\ge1\) and
\(\mathcal C_h=\sum_tz_{t+hq_1}\overline{z_t}\). Then
\[\bigl|\sum z_t\bigr|^2\le\frac{T+(\mathcal H-1)q_1}{\mathcal H}\bigl(T+2\sum_{1\le h<\mathcal H}|\mathcal C_h|\bigr).\]

\emph{Proof.} For each \(0\le s<\mathcal H\),
\(\sum_tz_t=\sum_{t'}z_{t'+sq_1}\). Summing over \(s\),
\(\mathcal H\sum_tz_t=\sum_{t'}\sum_{s<\mathcal H}z_{t'+sq_1}\), where
\(t'\) runs over a set of at most \(T+(\mathcal H-1)q_1\) integers. By
Cauchy--Schwarz,
\[\mathcal H^2\bigl|\sum_tz_t\bigr|^2\le\bigl(T+(\mathcal H-1)q_1\bigr)\sum_{t'}\bigl|\sum_{s<\mathcal H}z_{t'+sq_1}\bigr|^2=\bigl(T+(\mathcal H-1)q_1\bigr)\sum_{s,s'<\mathcal H}\mathcal C_{s-s'},\]
with \(\mathcal C_{-h}=\overline{\mathcal C_h}\). The last sum is
\(\mathcal H\mathcal C_0+\sum_{0<|h|<\mathcal H}(\mathcal H-|h|)\mathcal C_h\le\mathcal H\bigl(T+2\sum_{1\le h<\mathcal H}|\mathcal C_h|\bigr)\),
since \(\mathcal C_0=\sum|z_t|^2\le T\). Divide by \(\mathcal H^2\).
\ensuremath{\blacksquare}

\textbf{Regimes.}

\begin{itemize}
\tightlist
\item
  \textbf{Regime 1} (\(T\ge H_sq_1\)): take \(\mathcal H=H_s\).
\item
  \textbf{Regime 2} (\(q_1\le T<H_sq_1\)): take
  \(\mathcal H=\lfloor T/q_1\rfloor\ge T/(2q_1)\).
\item
  \textbf{Regime 3} (\(T<q_1\)): use \(|\sum z|\le T\le\sqrt{Tq_1}\).
\end{itemize}

In regimes 1--2, \(T+(\mathcal H-1)q_1\le2T\).

\textbf{Lemma 6.14 (correlation phase).} Let \(D=a^\sharp hq_1\), and
suppose \(t\) and \(t+hq_1\) both lie in the progression. Then
\[z_{t+hq_1}\overline{z_t}=\mathbf 1_{(P_x(y),q_1^\natural)=1}\mathbf 1_{(Q(y)Q(y+D),q_2)=1}\,e_{q_2}\bigl(-j\varepsilon a^\sharp hN_D(y)\overline{Q(y)Q(y+D)}\bigr),\]
where \(N_D=-2C_hQ-\Delta x^2-C_hD\mathcal L\).

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  \textbf{Masks.} \(P_x(y+D)\equiv P_x(y)\pmod{q_1}\) since
  \(P_x\in\mathbb Z[y]\) and \(q_1\mid D\); so the
  \(q_1^\natural\)-masks of \(y\) and \(y+D\) coincide. Since
  \((g_x,q_2)=1\), \((P_x(y),q_2)=1\iff(Q(y),q_2)=1\).
\item
  \textbf{The identity.} Write \(Q(y)=C_hy^2+B_hxy+A_hx^2\) and
  \(\mathcal L(y)=B_hx+2C_hy=Q'(y)\). Then
  \(Q(y+D)=Q(y)+D\mathcal L(y)+C_hD^2\),
  \(\mathcal L(y+D)=\mathcal L(y)+2C_hD\), and
  \(\mathcal L^2=4C_hQ+\Delta x^2\) (expand \((B_hx+2C_hy)^2\)). Hence
  \[\mathcal L(y+D)Q(y)-\mathcal L(y)Q(y+D)=2C_hDQ-D\mathcal L^2-C_hD^2\mathcal L=D\bigl(-2C_hQ-\Delta x^2-C_hD\mathcal L\bigr)=DN_D(y).\]
  Moreover \(g_x^2\mid N_D(y)\): \(g_x\) divides \(C_h\), \(x\), \(Q\)
  and \(\mathcal L\) (as \(g_x\mid x\) and \(g_x\mid C_h\)), so it
  divides each of \(2C_h\) and \(Q\), \(x\) twice, and \(C_h\) and
  \(\mathcal L\).
\item
  \textbf{Phase.} On the masks \((P_x(y),N)=(P_x(y+D),N)=1\), and
  \[\begin{aligned}
  F(y+D)-F(y)&\equiv-j\varepsilon\,\overline{P_x(y)P_x(y+D)}\,\frac{\mathcal L(y+D)P_x(y)-\mathcal L(y)P_x(y+D)}{g_x}\\
  &=-j\varepsilon\,\overline{P_x(y)P_x(y+D)}\,\frac{DN_D(y)}{g_x^2}\pmod N .
  \end{aligned}\] With \(D=a^\sharp hq_1\) this is \(q_1\cdot Y\) with
  \(Y=-j\varepsilon a^\sharp h\,(N_D/g_x^2)\,\overline{P_x(y)P_x(y+D)}\).
\item
  \textbf{Reduction.} \(e_N(q_1Y)=e_{q_2}(Y)\), and modulo \(q_2\)
  (where \(g_x\) is invertible)
  \((N_D/g_x^2)\,\overline{P_x(y)P_x(y+D)}\equiv N_D\,\overline{Q(y)Q(y+D)}\).
  \ensuremath{\blacksquare}
\end{itemize}

\textbf{Step 5 (Möbius inversion and completion).} By Lemmas 6.12 and
6.14,
\[\mathcal C_h=\sum_{r\mid q_1^\natural}\mu(r)\sum_{t\in J_h,\ r\mid P_x(y_t)}\varphi_h(t),\]
where \(\varphi_h\) is \(q_2\)-periodic in \(y\). On each of the at most
\(2^{\omega(r)}\) classes \(t=t_0+rs\), the map \(s\bmod q_2\mapsto y\)
is a bijection onto \(\mathbb Z/q_2\), because \((a^\sharp r,q_2)=1\).

Completion of a \(q\)-periodic \(\phi\) over an interval \(\mathcal J\)
of integers gives
\[\bigl|\sum_{s\in\mathcal J}\phi(s)\bigr|\le\bigl(|\mathcal J|/q+1+\log q\bigr)\max_\sigma|\widehat\phi(\sigma)|,\qquad\widehat\phi(\sigma)=\sum_{u\bmod q}\phi(u)e_q(-\sigma u).\]
Indeed
\(\sum_{s\in\mathcal J}\phi(s)=q^{-1}\sum_{\sigma\bmod q}\widehat\phi(\sigma)\sum_{s\in\mathcal J}e_q(\sigma s)\);
the term \(\sigma=0\) is at most \(|\mathcal J|\max|\widehat\phi|/q\),
and for \(\sigma\not\equiv0\),
\(|\sum_{s\in\mathcal J}e_q(\sigma s)|\le1/(2\|\sigma/q\|)\), with
\(\sum_{0<\sigma<q}1/(2\|\sigma/q\|)\le q\sum_{1\le\sigma\le q/2}\sigma^{-1}\le q(1+\log q)\).
On a class \(t=t_0+rs\) the point \(y=c+a^\sharp(t_0+rs)\) runs through
a bijection \(s\bmod q_2\mapsto y\bmod q_2\), so the transform of
\(s\mapsto\varphi_h(y(s))\) equals, up to a unimodular factor, the
twisted complete sum \(\mathcal C_h(\sigma')\) below with
\(\sigma'\equiv-\sigma\overline{a^\sharp r}\pmod{q_2}\). Each class
contributes \(|\mathcal J|\le T/r+1\) terms,
\(\sum_{r\mid q_1^\natural}2^{\omega(r)}=3^{\omega(q_1^\natural)}\le3^{\omega(q_1)}\),
and for \(q_2\ge2\), \((T+1)/q_2+1+\log q_2\le T/q_2+2\log(2q_2)\). For
\(q_2=1\) the direct bound on the progression is
\((T+1)\max|\mathcal C_h(\sigma')|\le(T+2\log2)\max|\mathcal C_h(\sigma')|\),
so the same final bound follows without that intermediate inequality.
Hence
\[|\mathcal C_h|\le3^{\omega(q_1)}\bigl(\frac T{q_2}+2\log(2q_2)\bigr)\max_{\sigma'}|\mathcal C_h(\sigma')|,\qquad\mathcal C_h(\sigma')=\sum_{y\bmod q_2}\mathbf 1_{(QQ_D,q_2)=1}e_{q_2}(G_h(y)+\sigma'y).\]

\textbf{Lemma 6.15 (complete sums).}
\(|\mathcal C_h(\sigma')|\le8^{\omega(q_2)}q_2^{1/2}(q_2,jh)^{1/2}\) for
every \(\sigma'\).

\emph{Proof.} Here
\(G_h(y)=-j\varepsilon a^\sharp hN_D(y)\overline{Q(y)Q(y+D)}\) with
\(D=a^\sharp hq_1\). Since \(q_2\) is squarefree, the CRT
(\(e_{q_2}(Z)=\prod_{p\mid q_2}e_p(Z\,\overline{q_2/p})\)) factors
\(\mathcal C_h(\sigma')\) into the local sums
\[S_p=\sum_{\substack{y\bmod p\\ Q(y)Q(y+D)\not\equiv0}}e_p\bigl(u_pR(y)+\sigma'_py\bigr),\qquad R=\frac{N_D}{QQ_D},\quad Q_D(y)=Q(y+D),\quad u_p=\overline{q_2/p}\,(-j\varepsilon a^\sharp h),\]
with \(\sigma'_p=\overline{q_2/p}\,\sigma'\). For each \(p\mid q_2\):
\(p\ge5\), \(p\nmid B_{\mathrm{bad}}\) (Lemma 6.3) and
\(p\nmid a^\sharp q_1\) (Lemma 6.11 and \((q_1,q_2)=1\)), so
\(p\nmid6aQ_f\Delta A_hC_h\). If \(p\nmid jh\), then \(u_p\not\equiv0\)
and \(D\not\equiv0\pmod p\). Write \(\mathcal L=B_hx+2C_hy\); as
\(2C_h\) is a unit mod \(p\), \(y\mapsto\mathcal L\) is an affine
bijection of \(\mathbb F_p\) and of \(\overline{\mathbb F}_p\). From
\(\mathcal L^2=4C_hQ+\Delta x^2\) and the formulas in the proof of Lemma
6.14:
\[Q=\frac{\mathcal L^2-\Delta x^2}{4C_h},\qquad Q_D=\frac{(\mathcal L+2C_hD)^2-\Delta x^2}{4C_h},\qquad N_D=-\frac{\mathcal L^2+2C_hD\mathcal L+\Delta x^2}2 .\]
Moreno--Moreno {[}MM, Thm 2{]} is applied to \(R\) (resp. to
\(R+\sigma'_py/u_p\)) over \(\mathbb F_p\), in its literal form: the sum
runs over \(y\in\mathbb F_p\) with \(G(y)\ne0\), where \(R=F/G\); \(s\)
is the number of distinct roots of \(G\) in \(\overline{\mathbb F}_p\);
the bound is \((\max(\deg F,\deg G)+s^*-2)\sqrt p+\delta\), with
\(s^*=s\), \(\delta=1\) if \(\deg F\le\deg G\) and \(s^*=s+1\),
\(\delta=0\) otherwise; condition (B) is \(R\ne\phi^p-\phi\) for all
\(\phi\in\overline{\mathbb F}_p(y)\). Condition (B) holds for every
\(R\) below: \(R\) has a simple pole at a finite point, whereas
\(\phi^p-\phi\) has at each finite pole of \(\phi\) a pole of order
divisible by \(p\), and is a polynomial if \(\phi\) has no finite pole;
adding the polynomial \(\sigma'_py/u_p\) does not change this. If
\(p\mid q_2\) and \(p\nmid x\), then \(p\mid m\), because
\(q_2\mid N=Q_fam|x|\) and \(p\nmid Q_fa\). As \(m\in\mathscr S\), such
a prime is regular split: \(\Delta\) is a nonzero square modulo \(p\).
Thus one may choose \(\delta_x\in\mathbb F_p^\times\) with
\(\delta_x^2=\Delta x^2\), so the roots used in (a)--(b) lie in
\(\mathbb F_p\) itself. In case (c), the poles are \(0\) and \(-D\)
directly. The root count in {[}MM, Thm 2{]} is over
\(\overline{\mathbb F}_p\), while the character sum is over
\(\mathbb F_p\); in the cases below the relevant reduced-denominator
poles lie in both.

The cases are:

\begin{itemize}
\tightlist
\item
  \textbf{(a) Generic: \(p\nmid jhx\) and
  \(C_h^2D^2\not\equiv\Delta x^2\).} In the variable \(\mathcal L\), the
  roots of \(Q\) are \(\mathcal L=\pm\delta_x\) with
  \(\delta_x^2=\Delta x^2\ne0\), and those of \(Q_D\) are
  \(\mathcal L=-2C_hD\pm\delta_x\); each pair is distinct. Directly from
  these roots,
  \[\mathrm{Res}(Q,Q_D)=C_h^2D^2\bigl(C_h^2D^2-\Delta x^2\bigr),\qquad \mathrm{Res}(Q,N_D)=\mathrm{Res}(Q_D,N_D)=-C_h^2x^2\Delta\bigl(C_h^2D^2-\Delta x^2\bigr):\]
  for instance \(Q(r+D)=D(\mathcal L(r)+C_hD)\) at a root \(r\) of
  \(Q\), so
  \(\mathrm{Res}(Q,Q_D)=C_h^2\prod_rQ(r+D)=C_h^2D^2(C_h^2D^2-\delta_x^2)\);
  and \(N_D(r)=-\Delta x^2-C_hD\mathcal L(r)\),
  \(N_D(r-D)=C_hD\mathcal L(r)-\Delta x^2\), whose products over the two
  roots are \(\Delta x^2(\Delta x^2-C_h^2D^2)\). All three resultants
  are nonzero mod \(p\). So \(Q\) and \(Q_D\) have no common root,
  \(N_D\) vanishes at none of the four roots, and \(R=F/G\) with
  \(F=N_D\), \(G=QQ_D\) is in lowest terms with \(s=4\) simple poles,
  which are exactly the excluded points. Here \(\deg F=2\le\deg G=4\),
  so \(s^*=4\), \(\delta=1\) and \(|S_p|\le6\sqrt p+1\) when
  \(\sigma'_p=0\). With \(\sigma'_p\ne0\),
  \(F=N_D+(\sigma'_p/u_p)yQQ_D\) has degree \(5>4\), so \(s^*=5\),
  \(\delta=0\) and \(|S_p|\le8\sqrt p\).
\item
  \textbf{(b) Collision: \(p\nmid jhx\) and
  \(C_h^2D^2\equiv\Delta x^2\).} Then \(\Delta x^2=(C_hD)^2\) is a
  square, and in the variable \(\mathcal L\):
  \[Q=\frac{(\mathcal L-C_hD)(\mathcal L+C_hD)}{4C_h},\qquad Q_D=\frac{(\mathcal L+C_hD)(\mathcal L+3C_hD)}{4C_h},\qquad N_D=-\frac{(\mathcal L+C_hD)^2}2 .\]
  So \(Q\) and \(Q_D\) have exactly one common root \(y_0\), given by
  \(\mathcal L(y_0)=-C_hD\in\mathbb F_p\), and after cancellation
  \[R=-\frac{8C_h^2}{(\mathcal L-C_hD)(\mathcal L+3C_hD)}.\] (This
  derivation uses only \(\Delta x^2=C_h^2D^2\), so it covers both
  collision signs \(C_hD=\pm\delta_x\).) The reduced \(R\) has the two
  distinct simple poles \(\mathcal L=C_hD\), \(\mathcal L=-3C_hD\)
  (distinct since \(4C_hD\not\equiv0\)). The excluded set of \(S_p\) is
  \(\{\mathcal L=C_hD,-C_hD,-3C_hD\}\), the reduced one is
  \(\{C_hD,-3C_hD\}\); they differ exactly by \(y_0\), which costs at
  most \(1\). With \(\deg F=0\), \(\deg G=2\), \(s=2\):
  \(|S_p|\le2\sqrt p+1+1\); with a twist, \(\deg F=3\), \(s^*=3\),
  \(\delta=0\): \(|S_p|\le4\sqrt p+1\).
\item
  \textbf{(c) \(p\mid x\), \(p\nmid jh\).} Then \(p\nmid C_h\), since
  otherwise \(p\mid g_x\mid q_1\), contradicting \((q_1,q_2)=1\). With
  \(x\equiv0\): \(Q\equiv C_hy^2\), \(Q_D\equiv C_h(y+D)^2\),
  \(N_D\equiv-2C_h^2y(y+D)\), so \(R\equiv-2/(y(y+D))\), with the poles
  \(0,-D\), which are exactly the excluded points. The bounds are
  \(2\sqrt p+1\), or \(4\sqrt p\) with a twist.
\item
  \textbf{(d) \(p\mid jh\).} Trivial bound
  \(|S_p|\le p=\sqrt p\cdot\sqrt p\), and
  \(\sqrt p\le(q_2,jh)_p^{1/2}\).
\end{itemize}

All bounds in (a)--(c) are \(\le8\sqrt p\) (as \(p\ge5\)). Multiplying
over \(p\mid q_2\) gives
\(|\mathcal C_h(\sigma')|\le8^{\omega(q_2)}q_2^{1/2}(q_2,jh)^{1/2}\).
\ensuremath{\blacksquare}

\textbf{Lemma 6.16 (one progression).} For \(c\in\mathscr C^*\), with
\(T\) the progression length,
\[\bigl|\sum_tz_t\bigr|\le B(T):=2TL^{-31}+2\sqrt{Tq_1}+2\tau(N)^2(N,j)^{1/4}\bigl(Tq_2^{-1/4}+2\sqrt{T\,L}\,q_2^{1/4}\bigr).\]

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  \textbf{Diagonal.} It contributes \(\le4T^2L^{-62}\) in regime 1 and
  \(\le4Tq_1\) in regime 2.
\item
  \textbf{Off-diagonal.} Use \((q_2,jh)\le(q_2,j)(q_2,h)\) and
  \(\sum_{h<\mathcal H}(q_2,h)^{1/2}\le\mathcal H\tau(q_2)\), together
  with \(8^{\omega}\tau=\tau^4\) for squarefree \(q_2\). Then
  \[\frac{2T}{\mathcal H}\cdot2\sum_h|\mathcal C_h|\le4\cdot3^{\omega(q_1)}\tau(q_2)^4(q_2,j)^{1/2}\bigl(T^2q_2^{-1/2}+2Tq_2^{1/2}\log2q_2\bigr).\]
\item
  \textbf{Square roots.} Take square roots, using
  \(3^{\omega(q_1)/2}\le\tau(q_1)\),
  \(\tau(q_1)\tau(q_2)^2\le\tau(N)^2\), \((q_2,j)\le(N,j)\) and
  \(\log(2q_2)\le2L\). For the last inequality, Lemma 6.3 gives
  \(q_2\le X^2L^{-124}\le K\), while the central-band relation
  \(MK/H\le L^{20}\) and \(M\ge\tfrac12\) give \(K\le2HL^{20}\); hence
  \(\log(2q_2)\le L+\log2+20\log L\le2L\) by condition c24
  (equivalently, the inequality \(\log(2X^2)\le2L\) in (H2), since
  \(q_2\le X^2\)). \ensuremath{\blacksquare}
\end{itemize}

\textbf{Lemma 6.17 (level sums).} Let
\(W(d,e)=\lambda(d)2^{\omega(d)+\omega(e)}\), summed over
\(d,e\in\mathscr S\) with \(d,e\le Z\). Then:

\begin{itemize}
\tightlist
\item
  \(S_0=\sum W\le CZ(\log Z)^9\);
\item
  \(S_1=\sum W/a_0\le C\);
\item
  \(S_2=\sum W/\sqrt{a_0}\le C(\log Z)^2\).
\end{itemize}

\emph{Proof.} For \(S_0\):
\(S_0\le\prod_{p\le Z}(1+\frac8{p-4})\cdot Z(\log Z+1)\). For \(S_1\)
and \(S_2\): the summand is multiplicative in the pair \((d,e)\). The
local terms are

\begin{itemize}
\tightlist
\item
  \(\beta=1\): \(\frac8{p(p-4)},\frac2{p^2},\frac{16}{p^2(p-4)}\);
\item
  \(\beta=\frac12\): \(\frac8{(p-4)\sqrt p},\frac2p,\frac{16}{p(p-4)}\).
  \ensuremath{\blacksquare}
\end{itemize}

\textbf{Step 6 (assembly).} Since \(|\mu(e)|\le1\), \(|\Xi|=1\) and
\(B(T)\) is nondecreasing in \(T\), Lemmas 6.10 and 6.16 give
\[|\mathfrak M(I')|\le\sum_{\substack{d,e\in\mathscr S\\d,e\le Z}}\lambda(d)\,\#\mathscr C^*\,B\bigl(C_TX/a_0+1\bigr)\le Q_fg_x\sum_{d,e}W(d,e)\,B\bigl(C_TX/a_0+1\bigr),\]
with \(C_T=C_r\) (Step 4; the original value \(C_T=C_rg_x\) is also
valid) and \(W\) as in Lemma 6.17. Use \(\sqrt{u+1}\le\sqrt u+1\),
\(q_1\le c_2XL^{-124}\), \(L^{124}\le q_2\le X^2L^{-124}\) (Lemma 6.3,
\(M\ge\frac12\)) and \(Z=L^{32}\). The four channels are:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Channel
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Sum over levels and classes
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Bound
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(2TL^{-31}\) & \(2L^{-31}(C_TXS_1+S_0)\) &
\(\le C_f(XL^{-31}+L(\log Z)^9)\) \\
\(2\sqrt{Tq_1}\) & \(2\sqrt{q_1}(\sqrt{C_TX}\,S_2+S_0)\) &
\(\le C_f(XL^{-62}(\log Z)^2+X^{1/2}L^{-30}(\log Z)^9)\) \\
\(2\tau^2(N,j)^{1/4}Tq_2^{-1/4}\) &
\(2\tau^2(N,j)^{1/4}L^{-31}(C_TXS_1+S_0)\) &
\(\le C_f\tau^2(N,j)^{1/4}(XL^{-31}+L(\log Z)^9)\) \\
\(4\tau^2(N,j)^{1/4}\sqrt{T\,L}\,q_2^{1/4}\) &
\(4\tau^2(N,j)^{1/4}\sqrt L\,X^{1/2}L^{-31}(\sqrt{C_TX}\,S_2+S_0)\) &
\(\le C_f\tau^2(N,j)^{1/4}(XL^{-30.5}(\log Z)^2+X^{1/2}L^{1.5}(\log Z)^9)\) \\
\end{longtable}

The fourth-channel term \(C_fXL^{-30.5}(\log Z)^2\) is \(O_f(XL^{-30})\)
by condition c13, since \(\log Z=32\log L\). The remaining
\(X^{1/2}\)-terms are \(O_f(XL^{-30})\): indeed, \(X\ge L^{200}\)
(condition c6) and \(L\ge200\) (condition c24) imply
\(X^{1/2}\ge L^{31.5}(32\log L)^9\), which absorbs these terms. The
\(S_0\) entries are exactly the ``+1'' contributions. Since
\(X\ge\frac12e^{\frac12L^{11/12+\sigma}}\),
\[|\mathfrak M(I')|\le C_fXL^{-30}\tau(N)^2(N,j)^{1/4}.\] With Steps 1
and 3 and Step 0, this proves the proposition. \ensuremath{\blacksquare}

\subsubsection{6.6 The averaged large-square
count}\label{the-averaged-large-square-count}

\textbf{Lemma 6.18 (averaged large-square count).} For every class,
orientation, \(K\ge16\) and \(1\le Y\le X\),
\[\begin{aligned}&\sum_{c_0X\le|x|\le C_0X}\#\{(y,e):\ y\in I_x\cap\Omega_0^\flat(x),\ e\in\mathscr S,\ e>Y,\ e^2\mid Q_h(x,y)\}\\ &\qquad\le C_f\bigl(\frac{X^2(1+\log Y)}Y+X(1+\log2X)^2\bigr).\end{aligned}\]
With \(Y=Y_{\mathrm{lev}}=XL^{-33}\) (so \(1\le Y_{\mathrm{lev}}\le X\)
by condition c6) and under (H2), the right side is \(\le C_fXL^{34}\).
Both signs of \(\Delta\) are allowed. The constant depends on \(f\) only
through \(C_{\mathrm{box}}\) and \(C_Q\) (§6.1).

\emph{Proof.} \textbf{Counting points.} A counted triple \((x,y,e)\) has
\(e^2\mid Q_h(x,y)\le2K\), so \(e\le\sqrt{2K}=\sqrt2X\). By Lemma
6.6(iii), \((e,x)=1\), so \(t\equiv y\bar x\pmod{e^2}\) is defined;
since \(Q_h(x,y)\equiv x^2(C_ht^2+B_ht+A_h)\pmod{e^2}\), \(t\) lies in
\(\mathcal T(e)=\{t\bmod e^2:e^2\mid C_ht^2+B_ht+A_h\}\), and
\(\#\mathcal T(e)\le2^{\omega(e)}\) by Lemma 6.6(iv) (every \(p\mid e\)
has \(p\ge5\), \(p\nmid\Delta\)) and the CRT. The map
\((x,y,e)\mapsto(e,t,(x,y))\) is injective, and \((x,y)\) is a point of
the lattice
\(\Lambda_{t,e}=\{(x',y')\in\mathbb Z^2:y'\equiv tx'\pmod{e^2}\}\)
(basis \((1,t),(0,e^2)\), determinant \(e^2\)) lying in the box
\([-R,R]^2\) with \(R=C_{\mathrm{box}}X\) (§6.1).

\textbf{The lattice.} Every \(v=(x',y')\in\Lambda_{t,e}\) has
\(e^2\mid Q_h(v)\), because
\(Q_h(x',y')\equiv Q_h(x',tx')=x'^2(A_h+B_ht+C_ht^2)\equiv0\pmod{e^2}\).
Moreover \(Q_h(v)\ne0\) for \(v\ne0\), since \(\Delta\) is not a square,
so \(Q_h\) is anisotropic over \(\mathbb Q\) (for either sign of
\(\Delta\)). Hence \(e^2\le|Q_h(v)|\le C_Q|v|^2\) for
\(v\in\Lambda_{t,e}\setminus\{0\}\), and the shortest nonzero vector has
length \(\lambda_1\ge e/\sqrt{C_Q}\).

\textbf{Planar count.} For every lattice \(\Lambda\subset\mathbb R^2\)
with determinant \(\det\Lambda\) and shortest nonzero length
\(\lambda_1\), and every \(R>0\),
\[\#\bigl(\Lambda\cap[-R,R]^2\bigr)\le\frac{8R^2}{\det\Lambda}+\frac{7R}{\lambda_1}+1 .\]
Indeed, a shortest vector \(v_1\) is primitive in \(\Lambda\); extend it
to a basis \((v_1,v_2)\). Then \(\Lambda\) lies on the lines
\(\ell_n=nv_2+\mathbb Rv_1\) (\(n\in\mathbb Z\)), consecutive lines are
at distance \(\det\Lambda/\lambda_1\), and the points of \(\Lambda\) on
\(\ell_n\) form a coset of \(\mathbb Zv_1\), with spacing \(\lambda_1\).
The box has diameter \(2\sqrt2R\), so it meets at most
\(2\sqrt2R\lambda_1/\det\Lambda+1\) lines, and each line meets it in a
segment of length \(\le2\sqrt2R\), which contains at most
\(2\sqrt2R/\lambda_1+1\) points of \(\Lambda\). Multiplying,
\[\#\le\frac{8R^2}{\det\Lambda}+2\sqrt2R\bigl(\frac{\lambda_1}{\det\Lambda}+\frac1{\lambda_1}\bigr)+1\le\frac{8R^2}{\det\Lambda}+\bigl(\frac{4\sqrt2}{\sqrt3}+2\sqrt2\bigr)\frac R{\lambda_1}+1,\]
by Hermite's bound \(\lambda_1^2\le\frac2{\sqrt3}\det\Lambda\); and
\(\frac{4\sqrt2}{\sqrt3}+2\sqrt2=6.09\ldots\le7\).

\textbf{Summation.} Hence the left side is at most
\[\sum_{Y<e\le\sqrt2X}2^{\omega(e)}\bigl(\frac{8C_{\mathrm{box}}^2X^2}{e^2}+\frac{7C_{\mathrm{box}}\sqrt{C_Q}\,X}e+1\bigr).\]
With \(D(t)=\sum_{e\le t}\tau(e)\) and \(t\ge1\) we use:

\begin{itemize}
\tightlist
\item
  \(D(t)\le t(\log t+1)\), since
  \(D(t)=\sum_{d\le t}\lfloor t/d\rfloor\le t\sum_{d\le t}d^{-1}\);
\item
  \(\sum_{e\le t}\tau(e)/e\le\bigl(\sum_{d\le t}d^{-1}\bigr)^2\le(\log t+1)^2\);
\item
  \(\sum_{e>t}\tau(e)e^{-2}=-D(t)t^{-2}+2\int_t^\infty D(s)s^{-3}ds\le2\int_t^\infty(\log s+1)s^{-2}ds=\frac{2(\log t+2)}t\).
\end{itemize}

With \(2^{\omega(e)}\le\tau(e)\), the three terms are at most
\(16C_{\mathrm{box}}^2X^2(\log Y+2)/Y\),
\(7C_{\mathrm{box}}\sqrt{C_Q}X(1+\log\sqrt2X)^2\) and
\(\sqrt2X(1+\log\sqrt2X)\), which gives the claim. With
\(Y=Y_{\mathrm{lev}}=XL^{-33}\) and \(\log X\le L\) (from (H2)):
\(X^2(1+\log Y)/Y\le XL^{33}(1+L)\le2XL^{34}\) and
\(X(1+\log2X)^2\le X(1+2L)^2\le XL^{34}\). \ensuremath{\blacksquare}

\subsubsection{6.7 The block inequality}\label{the-block-inequality}

\textbf{Proposition 6.19 (BI).} For a central block with \(H\ge H_0\),
\[|E^{\le J}[\mathfrak G]|\le C_fL^{-30}\bigl(\Lambda\langle\tau^2\rangle+(1+\log J)\langle\tau^3\rangle\bigr)+C_f(\log L)^4L^{34}X^{-1}(\Lambda+1+\log J),\]
where
\(\langle\tau^\beta\rangle=\frac1{MX}\sum_{m\asymp M}a_f(m)\sum_{|x|\asymp X}\tau(Q_fam|x|)^\beta\).
Moreover \(\langle\tau^2\rangle\le C_fL^8\) and
\(\langle\tau^3\rangle\le C_fL^{16}\).

\emph{Proof.} \textbf{Amplitude.} Each factor of \(\Phi_j\) has modulus
\(\le2\). Split \(I_x\) into the \(O(1)\) intervals on which \(Q(y)\) is
monotone (\(Q\) is quadratic in \(y\), and \(I_x\) has at most \(2\)
intervals). The variation of a product of bounded factors is at most the
sum, over the factors, of the variation of that factor times the sup of
the others. On each monotone piece:

\begin{itemize}
\tightlist
\item
  \(\psi(Q)V(Q/K)\) has variation \(O(1)\): on \(Q\in[K/2,2K]\), at most
  four of the factors \(V(Q/2^n)\) in the smooth dyadic partition can be
  nonzero, and their individual variations along a monotone piece are
  uniformly bounded;
\item
  the Bernoulli factor \(1-e(jH/(mQ_fQ))\) has variation
  \(\le2\pi|j|\frac H{mQ_f}\bigl|\frac1{Q(\text{start})}-\frac1{Q(\text{end})}\bigr|\le2\pi|j|\frac H{mQ_f}\cdot\frac2K\le\frac{8\pi|j|H}{Q_fMK}\),
  as \(Q\in[K/2,2K]\) and \(m>M/2\);
\item
  the reciprocity factor \(e(j\varepsilon\mathcal L/(NQ))\): from
  \(\mathcal L'=2C_h\), \(Q'=\mathcal L\) and
  \(\mathcal L^2=4C_hQ+\Delta x^2\),
  \(\partial_y(\mathcal L/Q)=(2C_hQ-\mathcal L^2)/Q^2=-(2C_hQ+\Delta x^2)/Q^2\),
  of modulus \(\ll_f K/K^2=1/K\) (as \(x^2\le C_0^2K\)). Over \(I_x\)
  (length \(\le C_rX\)) its variation is
  \(\ll_f|j|X/(NK)\ll_f|j|/(MK)\), since
  \(N=Q_fam|x|\ge Q_fa\frac M2c_0X\).
\end{itemize}

Hence
\(|\Phi_j(y_2)|+V_I(\Phi_j)\le C_f(1+|j|H/(MK))=C_f(1+|j|/\Lambda)\) for
every interval \(I\subseteq I_x\). The same bound holds for \(\Phi^Y_j\)
on \(y\)-long rows: the factors are the same with \(\mathcal L_y\),
\(N'\), and \(\partial_x(\mathcal L_y/Q)=-(2A_hQ+\Delta y^2)/Q^2\) (from
\(\mathcal L_y^2=4A_hQ+\Delta y^2\)).

\textbf{Row bounds.} Apply (6.9) with \(\Phi=\Phi_j\) on each interval
of \(I_x\) (\(x\)-long rows), and the \(y\)-long form given in the
remark after Proposition 6.9 (\(y\)-long rows):
\[|S_{m,x,j}(I_x)|\le C_f\bigl(1+\frac{|j|}\Lambda\bigr)\bigl[XL^{-30}\tau(N)^2(N,j)^{1/4}+(\log L)^4\mathcal T^{\mathrm{large}}(x)\bigr].\]

\textbf{Insertion into (R).} By (R), \(|\widehat P|\le Q_f\), the
\(\varphi(Q_f)\) strata, the finitely many classes, the two orientations
and \(0\le V\le1\), and since the summands are nonnegative (so the good
rows may be replaced by all rows),
\[|E^{\le J}[\mathfrak G]|\le\frac{C_f}H\sum_{0<|j|\le J}\frac{1+|j|/\Lambda}{j^2}\sum_{m\asymp M}a_f(m)\sum_{|x|\asymp X}\bigl[XL^{-30}\tau(N)^2(N,j)^{1/4}+(\log L)^4\mathcal T^{\mathrm{large}}(x)\bigr],\]
where \(x\) runs over the long coordinates of the rows of each class and
orientation.

\textbf{Main channel.}
\(\sum_{j\ne0}j^{-2}(N,j)^{1/4}\le\sum_{e\mid N}e^{1/4}\sum_{e\mid j}j^{-2}\le2\zeta(2)\sum_{e}e^{-7/4}\le C\),
and
\(\sum_{0<|j|\le J}|j|^{-1}(N,j)^{1/4}\le\sum_{e\mid N}e^{1/4}\cdot\frac{2(1+\log J)}e\le2(1+\log J)\tau(N)\).
So the main channel is at most
\[\frac{C_f}HXL^{-30}\sum_m\sum_xa_f(m)\bigl[\tau(N)^2+\frac{(1+\log J)\tau(N)^3}\Lambda\bigr]=C_f\frac{MX^2}HL^{-30}\bigl[\langle\tau^2\rangle+\frac{(1+\log J)\langle\tau^3\rangle}\Lambda\bigr],\]
and \(MX^2/H=MK/H=\Lambda\). This is the first term.

\textbf{Large-square channel.} \(\mathcal T^{\mathrm{large}}(x)\ge0\)
does not depend on \(m\), \(j\), \(r'\) or \(q_1\), and Lemma 6.18 gives
\(\sum_x\mathcal T^{\mathrm{large}}(x)\le C_fXL^{34}\) for each class
and orientation. With
\(\sum_{j\ne0}(1+|j|/\Lambda)j^{-2}\le C(1+(1+\log J)/\Lambda)\) and
\(\sum_{m\asymp M}a_f(m)\le C_fM\) (Lemma 2.2(b)), the channel is at
most
\(C_f(\log L)^4L^{34}\frac{MX}H\bigl(1+\frac{1+\log J}\Lambda\bigr)=C_f(\log L)^4L^{34}X^{-1}(\Lambda+1+\log J)\),
since \(MX/H=\Lambda/X\). This is the second term.

\textbf{Divisor moments.} \(\tau(N)\le\tau(Q_fa)\tau(m)\tau(|x|)\) and
\(\tau(Q_fa)\le C_f\), so \[\begin{aligned}
\langle\tau^\beta\rangle &\le C_f\bigl(\frac1M\sum_{m\le2M}a_f(m)\tau(m)^\beta\bigr)\\
&\qquad\cdot\bigl(\frac1X\sum_{|x|\le C_0X}\tau(|x|)^\beta\bigr).
\end{aligned}\] Since \(a_f\ge0\) is supported on squarefree integers
composed of regular split primes, Rankin's trick gives
\[\frac1M\sum_{m\le2M}a_f(m)\tau(m)^\beta\le2\sum_{m\le2M}\frac{a_f(m)\tau(m)^\beta}m\le2\prod_{\substack{p\le2M\\ p\ \text{reg. split}}}\bigl(1+\frac{2^{\beta+1}}{p-4}\bigr)\ll_f(1+\log M)^{2^\beta},\]
because \(2^\beta a_f(p)/p=2^{\beta+1}/(p-4)\) and
\(\sum_{p\le x,\ p\ \text{reg. split}}1/p=\frac12\log\log x+O_f(1)\)
(the split primes are the primes with \(\chi_{D_0}(p)=1\) outside
\(\mathcal S_f\); this is Mertens' theorem in the progressions modulo
\(|D_0|\), a classical input, Appendix A). The density \(\frac12\)
matters: it gives the exponent \(2^\beta\) instead of \(2^{\beta+1}\).
Also
\(\frac1X\sum_{|x|\le C_0X}\tau(|x|)^\beta\le C\prod_{p\le C_0X}\bigl(1+\sum_{\nu\ge1}(\nu+1)^\beta p^{-\nu}\bigr)\ll(1+\log X)^{2^\beta}\).
With \(1+\log M,\ 1+\log X\le1+2L\le3L\):
\(\langle\tau^2\rangle\le C_fL^{4+4}=C_fL^8\) and
\(\langle\tau^3\rangle\le C_fL^{8+8}=C_fL^{16}\).
\ensuremath{\blacksquare}

\textbf{Corollary 6.20 (BI-sum).} Summed over all central blocks that
use the row route (§8, items 4--6), the first term of (BI) is
\(O_f(L^{-1})\) and the second is
\(O_f(L^{56}(\log L)^5e^{-\frac12L^{11/12+\sigma}})=o(1)\).

\emph{Proof.} By Lemma 8.0 (which needs \(L\ge86\), condition c24):
there are \(\le60\log L\) central levels, \(\le3L\) blocks per level,
\(\le180L\log L\) central blocks, and
\(\sum_{\text{central blocks}}\Lambda\le6L^{21}\); and
\(X=\sqrt K\ge\frac12K_{\mathrm{cut}}^{1/2}\). With
\(\langle\tau^2\rangle\le C_fL^8\),
\(\langle\tau^3\rangle\le C_fL^{16}\) and \(1+\log J\le25\log L\), the
first term of (BI) sums to at most
\(C_fL^{-30}\bigl(L^8\cdot6L^{21}+25\log L\cdot L^{16}\cdot180L\log L\bigr)=O_f(L^{-1})\).
The second sums to at most
\(C_f(\log L)^4L^{34}\cdot2K_{\mathrm{cut}}^{-1/2}\bigl(6L^{21}+180L\log L\cdot26\log L\bigr)=O_f\bigl(L^{55}(\log L)^4e^{-\frac12L^{11/12+\sigma}}\bigr)\),
which is within the stated bound. \ensuremath{\blacksquare}

\subsubsection{6.8 Bad rows}\label{bad-rows}

\textbf{Lemma 6.21 (divisor window).}

\begin{itemize}
\tightlist
\item
  \textbf{(i)} If \(1\le A\le B\) and \(A^2\le n\le B^2\), then \(n\)
  has a divisor in \([A,B]\) iff it has one in \([z,n/z]\), where
  \(z=\min(A,n/B)\).
\item
  \textbf{(ii)} Let \(z>0\) be real (not necessarily \(\min(A,n/B)\)).
  If \(n\ge z^3\) and \(n\) has no divisor in \([z,n/z]\), then \(z>1\)
  and \(n=sp\) with \(s<z\) and \(p>n/z\) prime.
\item
  \textbf{(iii)} If \(0<z\le z'\le\sqrt n\), then
  \([z',n/z']\subseteq[z,n/z]\); so ``no divisor in \([z,n/z]\)''
  implies ``no divisor in \([z',n/z']\)''.
\end{itemize}

\emph{Proof.} \textbf{(i)} As \(z\le A\) and \(n/z=\max(n/A,B)\ge B\),
\([A,B]\subseteq[z,n/z]\). Conversely let \(d\mid n\),
\(d\in[z,n/z]\setminus[A,B]\). If \(z=A\), then \(d>B\), so
\(n/d<n/B\le B\) (as \(n\le B^2\)) and \(n/d\ge A\) (as \(d\le n/A\)).
If \(z=n/B<A\), then \(d<A\), so \(n/d>n/A\ge A\) (as \(n\ge A^2\)) and
\(n/d\le B\) (as \(d\ge n/B\)). In both cases \(n/d\in[A,B]\).

\textbf{(iii)} is immediate.

\textbf{(ii)} First note \(z>1\): if \(z\le1\) then \(1\in[z,n/z]\). Let
\(s\) be the largest divisor of \(n\) with \(s<z\) (it exists since
\(1<z\)). As \(s<z<z^3\le n\), we have \(n/s>1\).

\begin{itemize}
\tightlist
\item
  For every prime \(p\mid n/s\), the number \(sp\) is a divisor of \(n\)
  with \(sp>s\). By maximality of \(s\), \(sp\ge z\). As \(n\) has no
  divisor in \([z,n/z]\), \(sp>n/z\), i.e.~\(p>n/(zs)\).
\item
  Suppose \(n/s\) had two prime factors \(p,p'\) (counted with
  multiplicity), so that \(pp'\mid n/s\). Then
  \(n/s\ge pp'>n^2/(z^2s^2)\), i.e.~\(n<z^2s<z^3\). This contradicts
  \(n\ge z^3\).
\end{itemize}

Hence \(n/s=p\) is prime, and \(p=n/s>n/z\) because \(s<z\).
\ensuremath{\blacksquare}

\textbf{Lemma 6.22 (row mass R2).} For every class, orientation,
\(K\ge2\) and \(x\ne0\),
\[\mathcal M(x):=\sum_{y\in I_x}\mathbf 1_{(x,y)=1}h(Q)\mu^2(Q)\mathbf 1_{(Q,Q_f)=1}\le C_f\bigl(|I_x|+(\log2K)^8\bigr).\]

\emph{Proof.} Since \(h\) vanishes off \(\mathscr S\) and
\(h=1*\lambda\) on \(\mathscr S\), and \(Q\le2K\) on \(I_x\), we get
\[\mathcal M(x)\le\sum_{d\in\mathscr S,\ d\le2K}\lambda(d)\,\#\{y\in I_x:(x,y)=1,\ d\mid Q_h(x,y)\}.\]

\emph{Local root counts.} Let \(\rho_x(d)\) be the number of
\(y\bmod d\) with \(d\mid Q_h(x,y)\) and \(p\nmid y\) for every
\(p\mid(d,x)\). It is multiplicative on squarefree \(d\) (CRT). Let
\(p\in\mathscr S\); then \(p\ge5\) and \(p\nmid\Delta\).

\begin{itemize}
\tightlist
\item
  If \(p\nmid x\): \(\rho_x(p)\le2\) by Lemma 6.6(iv).
\item
  If \(p\mid x\): \(Q_h(x,y)\equiv C_hy^2\) and \(p\nmid y\). So
  \(\rho_x(p)=0\) if \(p\nmid C_h\), and \(\rho_x(p)=p-1\) if
  \(p\mid C_h\).
\end{itemize}

\emph{Counting.} \(I_x\) is a union of \(\le C_f\) intervals, so the
count in the display is \(\le\rho_x(d)(|I_x|/d+C_f)\). Split
\(d=d_1d_2\) with \(d_2\mid\operatorname{rad}(C_h)\) and
\((d_1,C_h)=1\), so that \(\rho_x(d_1)\le2^{\omega(d_1)}\) and
\(\rho_x(d_2)\le d_2\). Then, by Mertens:
\[\sum_{d\in\mathscr S}\frac{\lambda(d)\rho_x(d)}d\le\prod_{p\mid C_h}\bigl(1+\frac4{p-4}\bigr)\prod_{p\ge5}\bigl(1+\frac8{p(p-4)}\bigr)\le C_f,\]
\[\sum_{d\in\mathscr S,\ d\le2K}\lambda(d)\rho_x(d)\le\prod_{p\mid C_h}\bigl(1+\frac{4p}{p-4}\bigr)\prod_{5\le p\le2K}\bigl(1+\frac8{p-4}\bigr)\le C_f(\log2K)^8.\]
The finitely many \(h\) (one per class) keep \(C_f\) uniform.
\ensuremath{\blacksquare}

\textbf{Lemma 6.23 (bad set and normalised bad masses).} Fix a central
block. The admissibility window of §6.3 is expressed through the block
parameters \(M,X,L\), not through the actual \(m\) and \(x\), so it is
constant on the block. Put
\[A_w=c_1MX^{-1}L^{124},\qquad B_w=c_2XL^{-124},\qquad B'_w=\frac{B_w}{C^{\mathrm{sat}}_fL^{12}}=\frac{c_2}{C^{\mathrm{sat}}_f}XL^{-136},\]
with \(C^{\mathrm{sat}}_f=Q_fa\operatorname{rad}(B_{\mathrm{bad}})^2\)
the saturation constant of §6.3; \([A_w,B'_w]\) is the reduced window.
Let \(B_m\) be the set of integers \(m\ge1\), and \(B_X\) the set of
integers \(x\ne0\), having no divisor in the reduced window (for \(x\):
no divisor of \(|x|\)). Write \(\theta=\frac12+\gamma'\),
\(\ell_0=\log L/L\), and put
\[\Psi_m=\frac1M\sum_{\substack{M/2<m<2M\\ m\in B_m}}a_f(m),\qquad \Psi_X=\frac1X\,\#\{x\in B_X:\ c_0X\le|x|\le C_0X\}.\]
(These are normalised bad masses: \(\Psi_m\le C_f\) by Lemma 2.2(b), and
\(\Psi_X\le2C_0+2\).) Then, for \(H\ge H_0\):

\begin{itemize}
\tightlist
\item
  \textbf{(a)}
  \(\mathfrak B_{\mathrm{bad}}\subseteq\{(m,\mathfrak r):m\in B_m,\ x(\mathfrak r)\in B_X\}\),
  where \(x(\mathfrak r)\) is the long coordinate of \(\mathfrak r\).
\item
  \textbf{(b1) (\(m\)-mass)} If \(-C_-\ell_0<\gamma'\le\gamma_H\), then
  \(\Psi_m\ll_f\max(\gamma',0)+\ell_0\).
\item
  \textbf{(b2) (\(x\)-mass)} If \(-C_-\ell_0<\gamma'\le\frac16+\tau_0\),
  then \(\Psi_X\ll_f\ell_0\).
\item
  \textbf{(c)} If \(\theta\le\frac12-C_-\ell_0\), every non-saturated
  row is good.
\item
  \textbf{(d)} For every central block,
  \[|E^{\mathrm{full}}[\mathfrak B_{\mathrm{bad}}]|\le C_f\min(\Lambda,1)\Psi_m\Psi_X,\]
  \[|E^{\mathrm{full}}[\mathfrak B_{\mathrm{sat}}]|\le C_f\min(\Lambda,1)L^{-2},\]
  \[|E^{\mathrm{full}}[\mathfrak G]-E^{\le J}[\mathfrak G]|\le C_f\Lambda/J.\]
\end{itemize}

\emph{Ranges.} The ranges in (b1) and (b2) are exactly those in which
these bounds are used: (b1) in Proposition 6.24 (item 6, where by (c)
the bad part vanishes unless \(-C_-\ell_0<\gamma'\le\gamma_H\)); (b2) in
Proposition 6.24 and in §7.2 (item 5: the windows \(W_\ell\),
\(3\le\ell\le\ell_{\max}\), lie in \(\frac12<\theta\le\frac23+\tau_0\)
by §7.1). §7.3 (item 4) uses neither (b1) nor (b2): it has its own
count.

\emph{Proof.} \textbf{(a)} Let
\((m,\mathfrak r)\in\mathfrak B_{\mathrm{bad}}\): the row datum
\((m,h,o,x)\) is neither saturated nor good. Suppose \(m\) or \(|x|\)
had a divisor \(\delta\) in the reduced window. Put
\(q_1=\operatorname{lcm}(P_{\mathrm{sat}},\delta)\). Then
\(\delta\mid N\) (as \(m\mid N\) and \(x\mid N\)), so \(q_1\mid N\);
\(A_w\le\delta\le q_1\le P_{\mathrm{sat}}\delta\le C^{\mathrm{sat}}_fL^{12}B'_w=B_w\),
since the row is not saturated; and
\(q_1/P_{\mathrm{sat}}=\delta/(\delta,P_{\mathrm{sat}})\) is composed of
primes \(p\nmid P_{\mathrm{sat}}\), i.e.~with \(v_p(N)=1\) and
\(p\nmid B_{\mathrm{bad}}\), so it is squarefree and coprime to
\(N/q_1\). So \(q_1\) is admissible, contradicting badness. Hence
\(m\in B_m\) and \(x\in B_X\). These are separate conditions on \(m\)
and on \(x\): \(\mathfrak B_{\mathrm{bad}}\) lies in a product set.

\textbf{Window inequalities.} Since \(\theta=\log M/\log K\),
\(M=K^\theta\); with \(X=K^{1/2}\), \(A_w=c_1K^{\gamma'}L^{124}\) and
\(B'_w=(c_2/C^{\mathrm{sat}}_f)K^{1/2}L^{-136}\). Each of the following
is a comparison of a power of \(K\) with a power of \(L\), and
\(\log K\) is bounded below by (11.2):

\begin{itemize}
\tightlist
\item
  for \(-C_-\ell_0<\gamma'\le\gamma_H\): \(A_w\le B'_w\);
  \(A_w^2\le M/2\) and \(2M\le B_w'^2\); \(A_w^3\le M/2\); \(M\ge16\).
  The first four follow from
  \((\frac12-2\gamma_H)\log K\ge372\log L+\kappa_f\), which is condition
  c8 (the worst case is \(A_w^3\le M/2\),
  i.e.~\((\frac12-2\gamma')\log K\ge372\log L+3\log c_1+\log2\); when
  \(\gamma'<0\) every inequality is easier); the last follows from
  \(\theta\ge\frac13\) (condition c7(i)) and
  \(K\ge K_{\mathrm{cut}}/4>L^{20}\) (condition c20);
\item
  for \(-C_-\ell_0<\gamma'\le\frac16+\tau_0\): \(A_w\le B'_w\) and
  \(A_w^2\le c_0X\) (condition c23, whose worst case is
  \(\gamma'=\frac16+\tau_0\)); and \(C_0X\le B_w'^2\),
  \((z^*)^3\le c_0X\) (condition c21), with
  \(z^*=C_0X/B'_w=(C_0C^{\mathrm{sat}}_f/c_2)L^{136}\ge2\) (identically:
  \(C_0C^{\mathrm{sat}}_f/c_2=4(C_0/c_0)\operatorname{rad}(B_{\mathrm{bad}})^2\ge4\sqrt8\cdot36\),
  since \(C_0/c_0\ge\sqrt8\) by §6.1 and \(6\mid B_{\mathrm{bad}}\)).
  Condition c21 also gives \(c_0X\ge X^{1/2}\) and \(C_0X\ge X^{1/2}\),
  and \(B'_w\ge1\) (from \(C_0X\le B_w'^2\)).
\end{itemize}

\textbf{(b1)} If \(A_w<1\), every \(m\) has the divisor \(1\) in the
reduced window (which contains \(1\), as \(B'_w\ge1\)), so \(\Psi_m=0\).
Let \(A_w\ge1\) and \(M/2<m<2M\). Lemma 6.21(i) applies to \(n=m\) with
\(A=A_w\), \(B=B'_w\), and \(z=\min(A_w,m/B'_w)\le A_w\). Put
\(z_1=\max(2,A_w)\); then \(z_1\le\sqrt m\) and \(z_1^3\le m\) (as
\(A_w^3\le M/2<m\) and \(m>M/2\ge8\)), so by Lemma 6.21(iii) an
\(m\in B_m\) has no divisor in \([z_1,m/z_1]\), and by Lemma 6.21(ii)
\(m=sp\) with \(s<z_1\) and \(p>m/z_1\ge z_1^2>s\) prime; then
\(p\nmid s\), the representation is unique, and \(a_f(m)=a_f(s)a_f(p)\).
For \(N_1\in\{M/2,M\}\) (these two ranges cover \((M/2,2M)\)), using
\(a_f(p)=\frac{2p}{p-4}\le10\), Chebyshev's bound
\(\pi(y)\le2y/\log y\), and
\(\log(2N_1/s)\ge\log(2N_1/z_1)\ge\frac23\log N_1\) (as
\(z_1^3<2M\le4N_1\)):
\[\sum_{\substack{N_1<m\le2N_1,\ m<2M\\ m\in B_m}}a_f(m)\le\sum_{s<z_1}a_f(s)\sum_{p\le2N_1/s}a_f(p)\le\frac{60N_1}{\log N_1}\sum_{s<z_1}\frac{a_f(s)}s\le C_f\frac{N_1(1+\log z_1)}{\log N_1},\]
by Lemma 2.2(c). Dividing by \(M\) gives
\(\Psi_m\le C_f(1+\log z_1)/\log(M/2)\). Finally
\(\log z_1\le\log2+|\log c_1|+\max(\gamma',0)\log K+124\log L\), while
in the central band \(\log K\le L+20\log L\) and
\(\log(M/2)\ge\frac12\theta\log K\ge\frac16\log K\ge\frac1{12}(L-\log2-20\log L)\)
(as \(\frac13\le\theta\le1\) and \(M\ge16\)); so
\(\Psi_m\ll_f\max(\gamma',0)+\log L/L\), using c24.

\textbf{(b2)} The same argument, unweighted, for \(n=|x|\) with
\(c_0X\le|x|\le C_0X\). If \(A_w<1\) then \(\Psi_X=0\). Otherwise Lemma
6.21(i) applies with \(A=A_w\), \(B=B'_w\), because \(A_w\le B'_w\) and
\(A_w^2\le c_0X\le|x|\le C_0X\le B_w'^2\). Here
\(z=\min(A_w,|x|/B'_w)\le|x|/B'_w\le z^*\); with \(z_2=\max(2,z^*)=z^*\)
we have \(z_2\le\sqrt{|x|}\) and \(z_2^3\le c_0X\le|x|\), so by Lemma
6.21(iii),(ii) a bad \(x\) has \(|x|=sp\) with \(s<z_2\) and
\(p>|x|/z_2\) prime, and
\[\#\{x\in B_X:c_0X\le|x|\le C_0X\}\le2\sum_{s<z_2}\pi\bigl(\frac{C_0X}s\bigr)\le\frac{16C_0X}{\log X}\sum_{s<z_2}\frac1s\le\frac{16C_0X(1+\log z_2)}{\log X}\le C_f\frac{X\log L}L,\]
as
\(\log(C_0X/s)\ge\log(C_0X/z^*)=\log B'_w\ge\frac12\log(C_0X)\ge\frac14\log X\)
(condition c21), \(\log z_2\le C_f\log L\), and
\(\log X=\frac12\log K\ge\frac14(L-\log2-20\log L)\ge L/9\) (as
\(\theta\le1\); c24). Dividing by \(X\) gives \(\Psi_X\ll_f\ell_0\).

\textbf{(c)} For \(0<\theta\le\frac12-C_-\ell_0\):
\((1+\theta)\log K\ge L-\log2-20\log L\) (central band) gives
\(\log K\ge\frac23(L-\log2-20\log L)\), and
\(\log A_w=\log c_1+(\theta-\frac12)\log K+124\log L\le\log c_1-C_-\ell_0\log K+124\log L<0\)
by condition c7(ii) (\(\frac23C_-=266.7>124\)). For \(\theta\le0\),
i.e.~\(M\le1\) (blocks with \(M=\frac12\) are empty, since \(V(2m)=0\)
for every integer \(m\ge1\)), \(A_w\le c_1X^{-1}L^{124}<1\) by condition
c27. In both cases \(q_1=P_{\mathrm{sat}}\) is admissible for every
non-saturated row: \(P_{\mathrm{sat}}\mid q_1\),
\(q_1/P_{\mathrm{sat}}=1\), and
\(A_w<1\le P_{\mathrm{sat}}\le C^{\mathrm{sat}}_fL^{12}\le c_2XL^{-124}=B_w\)
(condition c27).

\textbf{(d)} \emph{Bad part.} By Lemma 5.3(a),
\(|E^{\mathrm{full}}[\mathfrak B_{\mathrm{bad}}]|\le C_f\min(\Lambda,1)\frac1{MK}\sum_{(m,x)}a_f(m)\mathcal M_{\mathfrak B_{\mathrm{bad}}}(m,x)\).
Here \(\mathcal M_{\mathfrak B_{\mathrm{bad}}}(m,x)=0\) unless
\((m,\mathfrak r)\in\operatorname{supp}c\) for some \(\mathfrak r\) with
long coordinate \(x\), which forces \(M/2<m<2M\) and
\(c_0X\le|x|\le C_0X\) (§6.1); and by (a) it vanishes unless
\(m\in B_m\) and \(x\in B_X\). For every \((m,x)\),
\(\mathcal M_{\mathfrak B_{\mathrm{bad}}}(m,x)\le\sum_h\sum_o\mathcal M_{h,o}(x)\),
where \(\mathcal M_{h,o}(x)\) is the row mass of Lemma 6.22 for the row
\((h,o,x)\): the pairs in \(\operatorname{supp}c\) with long coordinate
\(x\) have their other coordinate in \(I_x\) and \((Q,Q_f)=1\). The sum
has \(2h^{\pm}(\Delta)\) terms (the number of classes of §5.2 times the
two orientations; the weights \(\mu(\mathfrak r)\le1\) were already
dropped in Lemma 5.3), and Lemma 6.22 with \(|I_x|\le C_rX\) and
\((\log2K)^8\le(2L)^8\le X\) (condition c6) gives
\(\mathcal M_{h,o}(x)\le C_fX\). Hence, with \(X^2=K\),
\[\begin{aligned}
|E^{\mathrm{full}}[\mathfrak B_{\mathrm{bad}}]|&\le C_f\min(\Lambda,1)\frac X{MK}\bigl(\sum_{\substack{M/2<m<2M\\ m\in B_m}}a_f(m)\bigr)\#\{x\in B_X:c_0X\le|x|\le C_0X\}\\
&=C_f\min(\Lambda,1)\frac{X\cdot M\Psi_m\cdot X\Psi_X}{MK}\\
&=C_f\min(\Lambda,1)\Psi_m\Psi_X .
\end{aligned}\] This is a bound by the measure of a product set, with
the original nonnegative weights; no independence of \(m\) and \(x\) is
assumed.

\emph{Saturated part.} For a saturated row,
\(P_{\mathrm{sat}}(N)>C^{\mathrm{sat}}_fL^{12}\), so Lemma 6.3 gives
\(\operatorname{Pow}(|x|)\gcd(m,|x|)^2>L^{12}\); hence
\(\operatorname{Pow}(|x|)>L^4\) or \(\gcd(m,|x|)>L^4\). As in the bad
part,
\(|E^{\mathrm{full}}[\mathfrak B_{\mathrm{sat}}]|\le C_f\min(\Lambda,1)\frac X{MK}S\),
with
\[S=\sum_{M/2<m<2M}a_f(m)\,\#\{x:c_0X\le|x|\le C_0X,\ \operatorname{Pow}(|x|)>T\ \text{or}\ \gcd(m,|x|)>T\},\qquad T=L^4.\]
Since the number of powerful \(q\le t\) is \(\ll t^{1/2}\), partial
summation gives
\(\#\{|x|\le C_0X:\operatorname{Pow}(|x|)>T\}\le\sum_{q\ \text{powerful},\,q>T}2C_0X/q\ll XT^{-1/2}\);
with \(\sum_{M/2<m<2M}a_f(m)\le C_fM\) this part of \(S\) is
\(\le C_fMXL^{-2}\). Next, \(\gcd(m,|x|)>T\) forces \(m>T\), so this
event is empty unless \(2M>T\). In that case
\[\sum_{M/2<m<2M}a_f(m)\#\{x:\gcd(m,|x|)>T\}\le\sum_{T<d<2M}\ \sum_{\substack{M/2<m<2M\\ d\mid m}}a_f(m)\cdot2\bigl(\frac{C_0X}d+1\bigr).\]
For \(d\mid m\), \(a_f(m)\le a_f(d)a_f(m/d)\) (\(a_f\) is nonnegative,
multiplicative and supported on squarefree integers; equality holds when
\(m\) is squarefree), so the inner sum is
\(\le a_f(d)A_f(2M/d)\le C_fa_f(d)(M/d+1)\) (Lemma 2.2(b)). Hence this
part of \(S\) is
\[\le C_f\sum_{T<d<2M}a_f(d)\bigl(\frac Md+1\bigr)\bigl(\frac Xd+1\bigr)\le C_f\bigl(\frac{MX}T+(M+X)\log(2M)+M\bigr)\le C_fMX\bigl(\frac1T+\frac{\log2M}M+\frac{L}X\bigr),\]
using \(\sum_{d>T}a_f(d)/d^2\le C_f/T\) (partial summation from Lemma
2.2(b)), \(\sum_{d<2M}a_f(d)/d\le C_f\log(2M)\) and
\(\sum_{d<2M}a_f(d)\le C_fM\). As \(M>T/2\),
\(\frac{\log2M}M\le C\frac{\log T}T\); and \(L/X\le L^{-2}\) (c6). So
\(S\le C_fMXL^{-2}\), and
\(|E^{\mathrm{full}}[\mathfrak B_{\mathrm{sat}}]|\le C_f\min(\Lambda,1)\frac{X\cdot MX}{MK}L^{-2}=C_f\min(\Lambda,1)L^{-2}\).

\emph{Fourier tail of the good part.} By Lemma 5.3(b) with
\(\mathfrak B=\mathfrak G\), and
\(\sum_{(m,x)}a_f(m)\mathcal M_{\mathfrak G}(m,x)\le C_fM\cdot X\cdot X\)
as above,
\(|E^{\mathrm{full}}[\mathfrak G]-E^{\le J}[\mathfrak G]|\le C_f\frac\Lambda J\frac{MX^2}{MK}=C_f\Lambda/J\).
\ensuremath{\blacksquare}

\textbf{Proposition 6.24 (Kloosterman domain).} The blocks with
\(\theta\le\frac12+\gamma_H\) (item 6 of §8) contribute
\[O_f\bigl((\log L)^2\gamma_H^2+(\log L)^3\gamma_H/L+(\log L)^4/L^2+L^{-1}\log L\bigr)\]
in total, and in particular \(O((\log\log H)^{-2\varepsilon_0})\).

\emph{Proof.} Use (6.0). The good part is bounded by Corollary 6.20
(\(O(L^{-1})\)), its Fourier tail and the saturated part by Lemma
6.23(d): summed over the item-6 blocks they give \(O(L^{-3})\) and
\(\sum C_f\min(\Lambda,1)L^{-2}\le C_fL^{-2}(29\log L+3)\cdot3L=O(L^{-1}\log L)\)
(Lemma 8.0(b),(c)). By Lemma 6.23(c) the bad part vanishes unless
\(-C_-\ell_0<\gamma'\le\gamma_H\). This range lies in the ranges of
Lemma 6.23(b1) and (b2): conditions c7(i) and c24 give
\(L\ge2400\log L\) and \(L\ge200\), hence \(L\ge L_+=24228.70\ldots\)
(the larger root of \(L=2400\log L\)), so \(\log L\ge10.09>10\) and
\(\gamma_H\le1/\log L<\frac1{10}<\frac16+\tau_0\). There Lemma
6.23(b1),(b2),(d) give
\(|E^{\mathrm{full}}[\mathfrak B_{\mathrm{bad}}]|\le C_f\min(\Lambda,1)\phi(\theta)\)
with \(\phi(\theta)=(\max(\theta-\frac12,0)+\ell_0)\ell_0\),
nondecreasing. At a fixed central level apply Lemma 8.0(e) with
\(I=(\frac12-C_-\ell_0,\frac12+\gamma_H]\),
\(\theta_a=\frac12-C_-\ell_0\ge\frac13\) (condition c7(i)),
\(\Delta_a=\log2\,(1+\theta_a)^2/(L+20\log L)\ge\frac{1.23}{L+20\log L}\ge\frac1{1.6L}\)
(condition c24: \(20\log L\le0.96L\)):
\[\begin{aligned}\sum_{\theta(\mu)\in I}\phi(\theta(\mu))&\le1.6L\int_{-C_-\ell_0}^{\gamma_H}\bigl(\max(g,0)+\ell_0\bigr)\ell_0\,dg+\phi(\tfrac12+\gamma_H+\Delta_a)\\ &\ll\log L\bigl(\gamma_H^2+\ell_0\gamma_H+C_-\ell_0^2\bigr)+\ell_0(\gamma_H+\ell_0),\end{aligned}\]
using \(L\ell_0=\log L\). Summing over the levels with
\(\sum_{\mathrm{levels}}\min(\Lambda,1)\le29\log L+3\) (Lemma 8.0(c))
gives
\[\ll(\log L)^2\gamma_H^2+\frac{(\log L)^3\gamma_H}L+\frac{(\log L)^4}{L^2}.\]
With \(\gamma_H=(\log L)^{-1-\varepsilon_0}\) the first term is
\((\log L)^{-2\varepsilon_0}\), and the total is
\(O((\log\log H)^{-2\varepsilon_0})\), as \(L=\log2H\).
\ensuremath{\blacksquare}

\subsection{7. Bilinear cells, exceptional windows and the
endpoint}\label{bilinear-cells-exceptional-windows-and-the-endpoint}

\subsubsection{7.1 Cell classification}\label{cell-classification}

Fix an M-route block (§8 items 3, 7 and 8), and fix \(k\) and \(j\) with
\(|j|\le J\). After Lemmas 5.7 and 5.11 and the rewritings of §5.4, the
\(m\)-sum is a combination of \emph{Mellin cells}. A Mellin cell is a
choice of:

\begin{itemize}
\tightlist
\item
  \(d\le D_{\mathrm{conv}}\);
\item
  dyadic \(U,V\) with \(u\asymp U\), \(v\asymp V\) and \(UV\asymp M/d\);
\item
  residue classes of \(u\) and \(v\) modulo \(Q_f\);
\item
  a Mellin frequency \(t\).
\end{itemize}

The sum attached to a cell is
\[\sum_{u,v}c_1(u)c_2(v)e_q(a\bar u\bar v),\] where \(q=k/(j,k)\), \(a\)
is a unit modulo \(q\), and \(|c_i|\le1\). Put
\(\alpha_1=\log U/\log q\) and \(\alpha_2=\log V/\log q\); ``the
variable \(u\) has length \(U\)''. Then, for every non-empty cell of a
central block with \(\theta\ge0\),
\[\begin{aligned}|\alpha_1+\alpha_2-\theta|&\le\mathrm{disc}(\theta):=\frac{(24\theta+40)\log L+\theta\log2+\log8}{\log q_{\min}(\theta)},\\ \log q_{\min}(\theta)&=\frac{L-\log2-20\log L}{1+\theta}-\log2-24\log L.\end{aligned}\tag{7.0}\]
\emph{Proof of (7.0).} A non-empty cell has \(u\in[U/2,2U]\),
\(v\in[V/2,2V]\) and \(m=duv\in(M/2,2M)\), so \(UV\in[M/(8d),8M/d]\);
moreover \(k\in(K/2,2K)\), \(q=k/g\) with \(g=(j,k)\le|j|\le L^{24}\),
and \(d\le L^{40}\). With \(\log M=\theta\log K\),
\[(\alpha_1+\alpha_2-\theta)\log q=\log(UV)-\theta\log q=\theta\log g-\theta\log\frac kK-\log d+\log\frac{UVd}M,\]
which has modulus \(\le24\theta\log L+\theta\log2+40\log L+\log8\).
Finally \(\log q\ge\log\frac K2-24\log L\), and in the central band
\((1+\theta)\log K=\log(MK)\ge\log(HL^{-20})=L-\log2-20\log L\); so
\(\log q\ge\log q_{\min}(\theta)\). \ensuremath{\blacksquare}

The numerator of \(\mathrm{disc}\) increases with \(\theta\) and its
denominator decreases and is positive for \(0\le\theta\le1+\tau_0\)
(conditions c24 and c15: \(\log q_{\min}(1+\tau_0)\ge L/3\)). Hence
\(\mathrm{disc}(\theta)\le\mathrm{disc}(1+\tau_0)\) for
\(0\le\theta\le1+\tau_0\), and
\(\mathrm{disc}(1+\tau_0)=(128+o(1))\log L/L\).

The cell is classified as follows.

\begin{itemize}
\tightlist
\item
  \textbf{Type I.} Some variable has length at least \(q^{1/2+\eta}\),
  i.e.~\(\max(\alpha_1,\alpha_2)\ge\frac12+\eta\). Such cells are
  bounded by Lemmas 5.9 and 5.10, after the dyadic \(k\)-sum.
\item
  \textbf{Grid-exceptional variable.} A variable is grid-exceptional
  with index \(\ell\) if \(|\alpha_i-1/(2\ell)|\le\eta\) for an integer
  \(\ell\ge1\).
\item
  \textbf{Bilinear cell.} A cell that is not Type I; so
  \(\alpha_1,\alpha_2<\frac12+\eta\). If moreover
  \(\frac12+\delta_M<\theta\le1+\tau_0\), then by (7.0), for \(i=1,2\)
  (with \(i'\) the other index),
  \[\alpha_i=(\alpha_1+\alpha_2)-\alpha_{i'}>\theta-\mathrm{disc}(1+\tau_0)-\bigl(\tfrac12+\eta\bigr)>\delta_M-\eta-\mathrm{disc}(1+\tau_0)\ge\frac{\delta_M}2+\eta,\tag{7.1}\]
  by condition c19
  (\(\frac{\delta_M}2\ge2\eta+\mathrm{disc}(1+\tau_0)\)). In particular
  \(\alpha_i\ge\delta_M/2\), and \(\alpha_i>\eta\).
\end{itemize}

\textbf{Theorem (Bourgain--Garaev {[}BG, Thm 3, p.~44{]}).} Let
\(I_i=[1,N_i]\), let \(|\alpha_i(x)|\le1\), and let \(\gcd(a,m)=1\).
Write \(x^*\) for the inverse of \(x\) modulo \(m\); sums run over \(x\)
coprime to \(m\). Then, uniformly over all positive integers
\(k_1,k_2\),
\[\bigl|\sum_{x_1\in I_1}\sum_{x_2\in I_2}\alpha_1(x_1)\alpha_2(x_2)e_m(ax_1^*x_2^*)\bigr|<C(k_1,k_2;m)\,N_1N_2\,B_1B_2,\]
where
\[C(k_1,k_2;m)=(2k_1)^{45k_1^2/k_2}(2k_2)^{45k_2^2/k_1}(\log m)^{2(k_1/k_2+k_2/k_1)},\qquad B_i=\bigl(\frac{N_i^{k_i-1}}{m^{1/2}}+\frac{m^{1/2}}{N_i^{k_i}}\bigr)^{1/(2k_1k_2)}.\]
\emph{Range of validity.} The statement of {[}BG, Thm 3{]} puts no
restriction on \(N_1,N_2\). Its proof (pp.~50--51) bounds the moments
\(J_{2k_i}(N_i)\) by {[}BG, Thm 1{]}, which carries the factor
\((\log N_i)^{4k_i^2}\), and then replaces \(\log N_i\) by \(\log m\).
{[}BG, Thm 1{]} as printed does not cover \(N=1\) (the left side is
\(1\), the right side \(0\)), while at \(N=2\) the needed bound follows
directly (\(J_{2k}(2)\le2^{2k}\), since
\((2k)^{90k^3}(\log2)^{4k^2}2^k>2^{2k}\)); and \(\log N_i\le\log m\)
needs \(N_i\le m\). So Theorem 3 is used here only for
\(2\le N_i\le m\), where its proof is valid as written. The following
derivation of a numerical exponent from {[}Ka{]} is our reconstruction,
not an explicit assertion of {[}BG, Lemma 3{]}. (For \(N\ge3\), {[}BG,
Thm 1{]} rests on {[}BG, Lemma 3{]}, which is due to Karatsuba {[}Ka{]}:
it counts the solutions of
\(\frac1{x_1}+\dots+\frac1{x_k}=\frac1{x_{k+1}}+\dots+\frac1{x_{2k}}\)
in \([1,N]^{2k}\), and in the present reconstruction we apply the
original lemma {[}Ka, p.~972{]}, which assumes \(0<x_j\le X_j\) and
\(X_j\ge3\), with \(X_j=N\ge3\). A solution of the reciprocal equation
has \(x_j^2\mid x_1\cdots x_{2k}\) for every \(j\), so it is counted by
that lemma with \(2k\) variables, and
\((2(2k)^8)^{8k^3}(2k)^{4k^2}\le(2k)^{76k^3}<(2k)^{80k^3}\). In the
application below \(N_i\ge3\).)

\emph{Application.} {[}BG{]} is applied in Lemma 7.2 to the bilinear
cells of item-7 blocks (\(\frac12+\delta_M<\theta\le1+\tau_0\)), with
modulus \(m=q\) and with \(a\) a unit modulo \(q\) (§5.4). A cell
variable \(u\asymp U\) (support in \([U/2,2U]\)) is placed in
\(I_1=[1,N_1]\) with \(N_1=\lfloor2U\rfloor\), its coefficient extended
by \(0\) outside the support; likewise \(N_2=\lfloor2V\rfloor\). Then
\(U_i\le N_i\le2U_i\) (\(U_1=U\), \(U_2=V\); \(U_i\ge1\) by (7.1)). The
coefficients have modulus \(\le1\): they are products of \(u^{it}\),
\(v^{it}\), \(\chi_{D_0}(v)\), the dyadic cut-offs, class indicators
modulo \(Q_f\) and coprimality indicators; and the convention of
{[}BG{]} that \(x_i\) runs over integers coprime to \(m\) is the zero
extension of the inverses (§5.4). Since \(\log q\ge L/3\) (condition
c15), (7.1) and condition c22 (\(q^{\delta_M/2}\ge\frac32\)) give
\(N_i\ge\lfloor2q^{\delta_M/2}\rfloor\ge3\), and condition c26
(\(q^{1/2-\eta}>2\)) gives \(N_i\le2q^{\alpha_i}<2q^{1/2+\eta}<q\). The
parameters \(k_1,k_2\le2/\delta_M\) grow with \(H\); this is allowed,
since Theorem 3 is uniform over all positive integers \(k_1,k_2\).

\textbf{Lemma 7.1 (generic and singly exceptional cells).} Suppose
\(\frac12+\delta_M<\theta\le1+\tau_0\), and consider a bilinear cell in
which at most one variable is grid-exceptional. Then there are
\(k_1,k_2\le2/\delta_M\) with \[B_1B_2\le2\,q^{-\eta\delta_M^2/8}.\]
Moreover
\(\log C(k_1,k_2;q)=O(\delta_M^{-2}\log\delta_M^{-1}+\delta_M^{-1}\log L)\).

\emph{Proof.} Write \(U_1=U\) and \(U_2=V\). Then \(q^{\alpha_i}=U_i\),
and with \(U_i\le N_i\le2U_i\) (§7.1, Application):
\[N_i^{k-1}\le2^{k-1}q^{\alpha_i(k-1)},\qquad N_i^{-k}\le q^{-\alpha_ik}\qquad(k\ge1).\]
By (7.1), \(\frac{\delta_M}2+\eta\le\alpha_i<\frac12+\eta\) in a
bilinear cell; in particular \(\alpha_i>\eta\), and
\(\eta\le\delta_M^2/16<\delta_M/4\) by condition c5.

\textbf{Non-exceptional variable.} Suppose \(\alpha_i\) is not
grid-exceptional. Then \(|\alpha_i-\frac12|>\eta\) (the case
\(\ell=1\)), so \(\alpha_i<\frac12-\eta\). As \(\alpha_i\) avoids every
interval \([\frac1{2\ell}-\eta,\frac1{2\ell}+\eta]\), there is
\(k_i\ge2\) with \[\frac1{2k_i}+\eta<\alpha_i<\frac1{2(k_i-1)}-\eta.\]
Indeed, since \(\alpha_i>\eta\), the set of integers \(\ell\ge1\) with
\(\frac1{2\ell}+\eta<\alpha_i\) is non-empty; let \(k_i\) be its least
element. Then \(k_i\ge2\), because
\(\alpha_i<\frac12-\eta<\frac12+\eta\); by minimality
\(\alpha_i\le\frac1{2(k_i-1)}+\eta\); and since
\(\alpha_i\notin[\frac1{2(k_i-1)}-\eta,\frac1{2(k_i-1)}+\eta]\),
\(\alpha_i<\frac1{2(k_i-1)}-\eta\). Then
\(N_i^{k_i-1}q^{-1/2}\le2^{k_i-1}q^{-\eta(k_i-1)}\) and
\(q^{1/2}N_i^{-k_i}\le q^{-\eta k_i}\). So
\[B_i\le(2^{k_i}q^{-\eta})^{1/(2k_1k_2)}\le2^{1/2}q^{-\eta/(2k_1k_2)}.\]

\textbf{Exceptional variable.} Suppose \(\alpha_1\) is within \(\eta\)
of \(1/(2\ell)\).

\begin{itemize}
\tightlist
\item
  If \(\alpha_1\ge1/(2\ell)\), take \(k_1=\ell\).
\item
  If \(\alpha_1<1/(2\ell)\), take \(k_1=\ell+1\).
\end{itemize}

From \(\alpha_1\ge\delta_M/2\) we get
\(\ell\le1/(\delta_M-2\eta)\le2/\delta_M\). Hence
\(\eta\ell(\ell+1)\le8\eta\delta_M^{-2}\le\frac12\) for \(H\ge H_0\)
(constraint c5). In both cases this gives
\[\alpha_1(k_1-1)\le\tfrac12,\qquad\alpha_1k_1\ge\tfrac12.\] If
\(k_1=\ell\), the second inequality is the case assumption, and
\(\alpha_1(\ell-1)\le\frac12-\frac1{2\ell}+\eta(\ell-1)\le\frac12\). If
\(k_1=\ell+1\), the first is the case assumption, and
\(\alpha_1(\ell+1)\ge\frac12+\frac1{2\ell}-\eta(\ell+1)\ge\frac12\). So
both terms of \(B_1\) are at most \(2^{k_1-1}\) and \(1\), respectively,
and \(B_1\le(2^{k_1})^{1/(2k_1k_2)}\le2^{1/2}\).

\textbf{Conclusion.} In all cases \(k_i\le\frac1{\delta_M}+1\): for a
non-exceptional variable, \(\alpha_i<\frac1{2(k_i-1)}\) gives
\(k_i<1+\frac1{2\alpha_i}\le1+\frac1{\delta_M}\), as
\(\alpha_i\ge\delta_M/2\); for the exceptional one, \(k_1\le\ell+1\),
and \(\frac1{2\ell}\ge\alpha_1-\eta\ge\frac{\delta_M}2\) by (7.1), so
\(\ell\le\frac1{\delta_M}\). As \(\delta_M\le1\),
\(k_i\le1/\delta_M+1\le2/\delta_M\), so \(k_1k_2\le4\delta_M^{-2}\).
Since at most one variable is exceptional (each non-exceptional factor
is \(\le2^{1/2}q^{-\eta/(2k_1k_2)}\), the exceptional one
\(\le2^{1/2}\)),
\[B_1B_2\le2\,q^{-\eta/(2k_1k_2)}\le2\,q^{-\eta\delta_M^2/8},\] which
implies the claim. For \(\log C\):
\(45k_1^2/k_2\le45k_1^2\le180\delta_M^{-2}\) and
\(\log(2k_1)\le\log(4/\delta_M)\), and the same for the second factor;
\(2(k_1/k_2+k_2/k_1)\le2(k_1+k_2)\le8/\delta_M\); and
\(\log\log q\le\log(2L)\), since \(\log q\le\log2K\le2L\) in the central
band. Hence
\[\log C(k_1,k_2;q)\le360\,\delta_M^{-2}\log\frac4{\delta_M}+8\,\delta_M^{-1}\log(2L).\qquad\ensuremath{\blacksquare}\]

\textbf{Doubly exceptional cells.} Put
\(\theta_\ell=\frac12+\frac1{2\ell}\) and
\(W_\ell=\{\theta:|\theta-\theta_\ell|\le\tau_0\}\). Consider a bilinear
cell of a block with \(\frac12+\delta_M<\theta\le1+\tau_0\) in which
both variables are grid-exceptional, with indices \(\ell_1\le\ell_2\)
(after renaming the variables).

\begin{itemize}
\tightlist
\item
  If \(\ell_1\ge2\), then \(\alpha_1+\alpha_2\le\frac14+\frac14+2\eta\),
  so by (7.0)
  \(\theta\le\frac12+2\eta+\mathrm{disc}(1+\tau_0)<\frac12+\delta_M\)
  (condition c19), a contradiction. Such cells do not occur in these
  blocks.
\item
  If \(\ell_1=1\) and \(\ell_2=\ell\), then
  \(|\alpha_1+\alpha_2-\theta_\ell|\le2\eta\), so by (7.0)
  \(|\theta-\theta_\ell|\le2\eta+\mathrm{disc}(1+\tau_0)\le\tau_0\) by
  condition c17 (\(2\eta+\mathrm{disc}(1+\tau_0)\le\tau_0\); this is
  where \(C'>2\) and \(C''>128\) in the definition of \(\tau_0\) are
  used). So the block lies in \(W_\ell\). Moreover
  \(\ell\le\ell_{\max}\): by (7.1),
  \(\frac1{2\ell}\ge\alpha_2-\eta\ge\frac{\delta_M}2\), so
  \(\ell\le1/\delta_M\), and
  \(\ell\le\lfloor1/\delta_M\rfloor=\ell_{\max}\) because \(\ell\) is an
  integer.
\end{itemize}

Hence a block with \(\frac12+\delta_M<\theta\le1+\tau_0\) that lies in
no window \(W_\ell\) with \(1\le\ell\le\ell_{\max}\) has no doubly
exceptional bilinear cell.

\textbf{The windows.} For \(1\le\ell<\ell'\le\ell_{\max}\),
\[\theta_\ell-\theta_{\ell'}\ge\theta_{\ell'-1}-\theta_{\ell'}=\frac1{2\ell'(\ell'-1)}>\frac1{2\ell_{\max}(\ell_{\max}+1)}>2\tau_0\]
by condition c4, so \(W_1,\dots,W_{\ell_{\max}}\) are pairwise disjoint.
Also
\(\tau_0<\frac1{4\ell_{\max}(\ell_{\max}+1)}<\frac1{2\ell_{\max}}\le\frac1{2\ell}\)
(c4), so \(W_\ell\subset(\frac12,1+\tau_0]\) for
\(1\le\ell\le\ell_{\max}\), and
\(W_\ell\subset(\frac12,\frac23+\tau_0]\) for
\(3\le\ell\le\ell_{\max}\).

\textbf{Lemma 7.2 (generic M-route blocks: item 7).} Let \((M,K)\) be a
central block with \(\frac12+\gamma_H<\theta\le1+\tau_0\) lying in no
window \(W_\ell\) with \(1\le\ell\le\ell_{\max}\). After steps 1--3 of
the order of operations (§5.4) and the Mellin step (Lemma 5.7), its
Type-I cells are bounded by Lemma 5.10, and its bilinear cells
contribute at most
\[C_f\Lambda L^{120}\max_{q\in\mathcal Q_{M,K}}\exp\bigl(-\frac{\eta\delta_M^2}8\log q+\widehat C(\delta_M,L)\bigr)\le C_f\Lambda L^{-180}\exp\bigl(-\frac{\eta\delta_M^2L}{48}\bigr),\]
where \(\mathcal Q_{M,K}\) is the set of moduli \(q=k/(j,k)\) arising in
the block and
\(\widehat C(\delta_M,L)=360\delta_M^{-2}\log(4/\delta_M)+8\delta_M^{-1}\log(2L)\)
bounds \(\log C(k_1,k_2;q)\) uniformly over \textbf{all} cell-dependent
choices of \(k_1,k_2\) in Lemma 7.1. If the block contains no such
modulus, its bilinear contribution is zero. Summed over all such blocks,
the bilinear parts total at most
\(C_fL^{-150}\exp\bigl(-\frac1{48}L^{5/12+2\sigma}(\log L)^{-2-2\varepsilon_0}\bigr)\).

\emph{Proof.} By §5.2 and §5.4, for every coefficient sequence \(c\),
\[E^{\le J}[c]=\frac{G_{\mathrm{reg}}Q_f}{4\pi^2H}\sum_{0<|j|\le J}\frac1{j^2}\sum_k\psi(k)V\bigl(\frac kK\bigr)h(k)\sum_mc(m)V\bigl(\frac mM\bigr)\bigl(1-e\bigl(-\frac{jH}{mkQ_f}\bigr)\bigr)W_k\bigl(j\overline{mQ_f}\bigr)\widehat P\bigl(j\overline{mk}\bigr),\]
because \(g_1(m)g_2(k)\cdot mkQ_f=Q_fa_f(m)h(k)\) (and by the definition
of \(E[c]\) in general). Fix \((k,j)\), write
\(W_k(j\overline{mQ_f})=\rho(g)\sum_{\nu\in\mathcal R(q)}e_q(j_0\nu\overline{mQ_f})\)
(§5.4), insert \(c=a_f^{\le}\), fix the classes of \(d,u,v\) modulo
\(Q_f\) (this fixes \(\widehat P\)), decompose \(u\) and \(v\)
dyadically and apply Lemma 5.7. The \(m\)-sum becomes a combination of
cell sums \(\sum_{u,v}c_1(u)c_2(v)e_q(a\bar u\bar v)\), with
\(a=j_0\nu\overline{dQ_f}\) a unit modulo \(q\) and \(|c_i|\le1\), and
with total weight at most
\[\rho(g)\rho(q)\cdot\sum_{d\le D_{\mathrm{conv}}}|e_f(d)|\cdot O(L^2)\cdot O_f(1)\cdot\int|c(t)|\,dt\le C_f\,\rho(k)\,L^{30}\cdot L^2\cdot L^{88}\]
(the dyadic pairs \((U,V)\), the residue classes, the Mellin norm;
\(\rho(g)\rho(q)=\rho(k)\) because \(k=gq\) is squarefree, and
\(\sum_{d\le L^{40}}|e_f(d)|\le L^{30}\sum_d|e_f(d)|d^{-3/4}\)). Every
non-empty cell has \(UV\le8M/d\le8M\).

\begin{itemize}
\tightlist
\item
  \emph{Type-I cells} are bounded by Lemmas 5.9--5.10.
\item
  \emph{Bilinear cells.} By §7.1 (the block lies in no \(W_\ell\),
  \(\ell\le\ell_{\max}\)), at most one variable of a bilinear cell is
  grid-exceptional. By Lemma 7.1 and {[}BG, Thm 3{]}, whose hypotheses
  were checked in §7.1, each cell sum is at most
  \(C(k_1,k_2;q)N_1N_2B_1B_2\le C(k_1,k_2;q)\cdot4UV\cdot2q^{-\eta\delta_M^2/8}\le64M\,C(k_1,k_2;q)\,q^{-\eta\delta_M^2/8}\).
\end{itemize}

Hence the bilinear part of the \(m\)-sum for fixed \((k,j)\) is
\(\le C_f\rho(k)\,M\,L^{120}\exp(-\frac{\eta\delta_M^2}8\log q+\widehat C(\delta_M,L))\),
uniformly over all its cells. Summing with the weights \(h(k)/H\) and
\(j^{-2}\), with
\(\sum_{k\asymp K}h(k)\rho(k)=\sum_{k\asymp K}b_f(k)\le C_fK\) (Lemma
2.2(b); \(b_f=a_f\) on \(\mathscr S\)) and \(\sum_jj^{-2}\le4\), gives
the first bound, as \(MK/H=\Lambda\). For the second: \(\log q\ge L/3\)
(condition c15), and by Lemma 7.1 and condition c3,
\(\frac{\eta\delta_M^2}8\log q-\widehat C(\delta_M,L)\ge\frac{\eta\delta_M^2}{16}\log q+300\log L\ge\frac{\eta\delta_M^2L}{48}+300\log L\).
Finally there are at most \(180L\log L\) central blocks, each with
\(\Lambda\le L^{20}\) (Lemma 8.0), and
\(\eta\delta_M^2L=L^{5/12+2\sigma}(\log L)^{-2-2\varepsilon_0}\).
\ensuremath{\blacksquare}

\subsubsection{\texorpdfstring{7.2 The windows \(W_\ell\),
\(3\le\ell\le\ell_{\max}\) (item
5)}{7.2 The windows W\_\textbackslash ell, 3\textbackslash le\textbackslash ell\textbackslash le\textbackslash ell\_\{\textbackslash max\} (item 5)}}\label{the-windows-w_ell-3leellleell_max-item-5}

These blocks are treated by the row route (§6). By §7.1 they satisfy
\(\frac12<\theta\le\frac23+\tau_0\),
i.e.~\(0<\gamma'\le\frac16+\tau_0\), so Lemma 6.23(b2) applies to them.
In particular the reduced window is non-empty there: \(A_w\le B'_w\) by
condition c23 (the ratio of its ends is
\(\asymp_fK^{1-\theta}L^{-260}\ge K^{1/3-\tau_0}L^{-260}\)).

By (6.0), each block is the sum of four parts:

\begin{itemize}
\tightlist
\item
  \textbf{Good part.} \(E^{\le J}[\mathfrak G]\) is bounded by
  Proposition 6.19; summed over all row-route blocks, by Corollary 6.20.
\item
  \textbf{Fourier tail and saturated part.} By Lemma 6.23(d) they are at
  most \(C_f\Lambda/J\) and \(C_f\min(\Lambda,1)L^{-2}\) per block.
  Summed over all central blocks (Lemma 8.0(b),(c)) they are
  \(O(L^{-3})\) and \(O(L^{-1}\log L)\).
\item
  \textbf{Bad part.} By Lemma 6.23(d),(b2) and the trivial bound
  \(\Psi_m\le C_f\) (Lemma 2.2(b)), it is at most
  \(C_f\min(\Lambda,1)\ell_0\) per block. At a fixed central level,
  Lemma 8.0(e) with \(|I|=2\tau_0\), \(\theta_a\ge\frac13\) and
  \(1/\Delta_a\le1.6L\) (condition c24) gives at most \(4\tau_0L+1\)
  positions in each \(W_\ell\), hence at most
  \(\ell_{\max}(4\tau_0L+1)\) in
  \(\bigcup_{3\le\ell\le\ell_{\max}}W_\ell\). With
  \(\sum_{\mathrm{levels}}\min(\Lambda,1)\le29\log L+3\) (Lemma 8.0(c)):
  \[\begin{aligned}\sum_{3\le\ell\le\ell_{\max}}\ \sum_{\text{blocks in }W_\ell}|E^{\mathrm{full}}[\mathfrak B_{\mathrm{bad}}]|&\le C_f(29\log L+3)\,\ell_{\max}(4\tau_0L+1)\frac{\log L}L\\ &\ll\ell_{\max}\eta(\log L)^2+\ell_{\max}\frac{(\log L)^3}L=o(1),\end{aligned}\]
  as \(\tau_0=3\eta+200\log L/L\) and
  \(\ell_{\max}\le(\log L)^{1+\varepsilon_0}\).
\end{itemize}

\subsubsection{\texorpdfstring{7.3 The window \(W_2\) (item
4)}{7.3 The window W\_2 (item 4)}}\label{the-window-w_2-item-4}

These blocks (\(|\theta-\frac34|\le\tau_0\)) are treated by the row
route (§6), and (6.0) and Lemma 6.23(d) apply. Only the bad part needs a
new argument: Lemma 6.23(b2) does not cover \(W_2\) (its range ends at
\(\theta=\frac23+\tau_0\)), so instead we use large divisors of \(x\).

\textbf{Decomposition of \(x\).} Fix a central block in \(W_2\) and a
non-saturated row datum \((m,h,o,x)\), \(x\) its long coordinate, with
\(N=Q_fam|x|\). Put
\[u=\prod_{\substack{p\mid x\\ p\mid B_{\mathrm{bad}}\ \text{or}\ v_p(N)\ge2}}p^{v_p(x)},\qquad x^\flat=\frac{|x|}u=\prod_{\substack{p\mid x\\ p\nmid B_{\mathrm{bad}},\ v_p(N)=1}}p .\]
For every prime \(p\mid u\), \(p^{v_p(N)}\) divides
\(P_{\mathrm{sat}}(N)\) and \(v_p(x)\le v_p(N)\); so
\(u\mid P_{\mathrm{sat}}(N)\) and
\(u\le P_{\mathrm{sat}}(N)\le C^{\mathrm{sat}}_fL^{12}\), with
\(C^{\mathrm{sat}}_f=Q_fa\operatorname{rad}(B_{\mathrm{bad}})^2\)
(non-saturation). The number \(x^\flat\) is squarefree and coprime to
\(P_{\mathrm{sat}}(N)\), and every prime \(p\mid x^\flat\) has
\(v_p(N)=1\). \textbf{Both \(u\) and \(x^\flat\) depend on \(m\)} (a
prime of \(x\) that divides \(m\) belongs to \(u\)); the argument below
is uniform in \(m\).

\textbf{Parameters.} Put
\[L_1=\frac{C_0C^{\mathrm{sat}}_f}{c_2}L^{136},\qquad Y_2=\frac{c_0}{c_1}K^{1-\theta}L^{-136},\qquad L_2=C^{\mathrm{sat}}_fL^{12}L_1 .\]

\textbf{An admissible \(q_1\) from a divisor of \(x^\flat\).} If
\(x^\flat\) has a divisor \(d'\in[L_1,Y_2]\), then
\(q_1=P_{\mathrm{sat}}(N)\,x^\flat/d'\) is admissible. Indeed,
\(q_1\mid N\), because \(P_{\mathrm{sat}}\mid N\), \(x^\flat/d'\mid N\)
and \((x^\flat,P_{\mathrm{sat}})=1\);
\(q_1/P_{\mathrm{sat}}=x^\flat/d'\) is squarefree and composed of primes
with \(v_p(N)=1\), hence coprime to \(N/q_1\); and, using
\(u\le P_{\mathrm{sat}}\), \(X^{2(1-\theta)}=K^{1-\theta}\) and
\(MX^{-1}=X^{2\theta-1}\),
\[q_1\le P_{\mathrm{sat}}\frac{|x|}{d'}\le C^{\mathrm{sat}}_fL^{12}\frac{C_0X}{L_1}=c_2XL^{-124},\qquad q_1\ge u\frac{x^\flat}{d'}=\frac{|x|}{d'}\ge\frac{c_0X}{Y_2}=c_1X^{2\theta-1}L^{136}\ge c_1MX^{-1}L^{124}.\]
So, for a bad row, \(x^\flat\) has no divisor in \([L_1,Y_2]\).

\textbf{Shape of a bad \(x^\flat\).} On \(W_2\), condition c9 gives
\(L_1^2\le Y_2\) and \(Y_2^3>C_0X\), and condition c28 gives
\(x^\flat\ge c_0X/(C^{\mathrm{sat}}_fL^{12})\ge L_1\). Every prime
factor of a bad \(x^\flat\) is \(<L_1\) or \(>Y_2\). Let \(s\) be the
product of those \(<L_1\) and \(t\) the product of those \(>Y_2\). If
\(s\ge L_1\), multiplying the prime factors of \(s\) one at a time we
reach a first partial product \(\ge L_1\); it is
\(<L_1\cdot L_1\le Y_2\), so it is a divisor of \(x^\flat\) in
\([L_1,Y_2]\), which is impossible. So \(s<L_1\le x^\flat\), hence
\(t=x^\flat/s>1\); and \(t\le C_0X<Y_2^3\), so \(t\) has one or two
prime factors. Thus
\[|x|=s'\,t,\qquad s'=us<L_2,\qquad t\in\{P,\ P_1P_2\},\quad P,P_1,P_2>Y_2\ \text{primes}.\]
Let \(\mathcal X_2\) be the set of integers \(x\) with
\(c_0X\le|x|\le C_0X\) of this form. \textbf{It does not depend on
\(m\)} (nor on \(h\), \(o\)): for every \(m\), the long coordinates of
the bad rows lie in \(\mathcal X_2\).

\textbf{Count.} By Chebyshev's bound \(\pi(t)\le2t/\log t\) and Mertens'
theorem,
\[\#\mathcal X_2\le2\sum_{s'<L_2}\bigl(\pi\bigl(\frac{C_0X}{s'}\bigr)+\sum_{Y_2<P_1\le\sqrt{C_0X}}\pi\bigl(\frac{C_0X}{s'P_1}\bigr)\bigr)\le\sum_{s'<L_2}\frac{16C_0X}{s'\log X}\bigl(1+\sum_{Y_2<P_1\le\sqrt{C_0X}}\frac1{P_1}\bigr)\le C_f\frac{X\log L}L .\]
Here \(\log(C_0X/(s'P_1))\ge\frac14\log X\) for \(s'<L_2\) and
\(P_1\le\sqrt{C_0X}\) (condition c28);
\(\sum_{Y_2<P\le\sqrt{C_0X}}1/P=\log\frac{\log\sqrt{C_0X}}{\log Y_2}+O(1/\log Y_2)\le\log\frac32+\frac C{\log Y_2}\le C\)
(Mertens), because \(\log Y_2>\frac13\log(C_0X)\) (c9) and
\(Y_2\ge L_1^2\ge e\); \(\sum_{s'<L_2}1/s'\le1+\log L_2\le C_f\log L\);
and \(\log X\ge\frac14(L-\log2-20\log L)\ge L/9\) (c24).

\textbf{Bad mass.} The pairs
\((m,\mathfrak r)\in\mathfrak B_{\mathrm{bad}}\) of the block lie in the
product set \(\{M/2<m<2M\}\times\{x(\mathfrak r)\in\mathcal X_2\}\). As
in the proof of Lemma 6.23(d) (bad part), with \(\#\{x\in B_X\}\)
replaced by \(\#\mathcal X_2\) and \(\sum_{m\in B_m}\) by the full sum
\(\sum_{M/2<m<2M}a_f(m)\le C_fM\):
\[|E^{\mathrm{full}}[\mathfrak B_{\mathrm{bad}}]|\le C_f\min(\Lambda,1)\frac X{MK}\bigl(\sum_{M/2<m<2M}a_f(m)\bigr)\#\mathcal X_2\le C_f\min(\Lambda,1)\frac{\log L}L .\]

\textbf{Contributions.} At a fixed central level, Lemma 8.0(e) gives at
most \(4\tau_0L+1\) positions in \(W_2\) (c24). With Lemma 8.0(c),
\[\sum_{\text{blocks in }W_2}|E^{\mathrm{full}}[\mathfrak B_{\mathrm{bad}}]|\le C_f(29\log L+3)(4\tau_0L+1)\frac{\log L}L\ll\eta(\log L)^2+\frac{(\log L)^3}L,\]
which is within the bound \(O(\eta(\log L)^3+(\log L)^4/L)\) recorded in
Proposition 8.1. The good part, the Fourier tail and the saturated part
are bounded as in §7.2.

\subsubsection{\texorpdfstring{7.4 The endpoint \(W_1\) (item
3)}{7.4 The endpoint W\_1 (item 3)}}\label{the-endpoint-w_1-item-3}

Take a cell of a block with \(|\theta-1|\le\tau_0\). If the cell is Type
I, Lemmas 5.9--5.10 apply. Otherwise both \(\alpha_i<\frac12+\eta\), and
by (7.0)
\(\alpha_1+\alpha_2\ge\theta-\mathrm{disc}(1+\tau_0)\ge1-\tau_0-\mathrm{disc}(1+\tau_0)\),
so
\[\tfrac12-\xi<\alpha_i<\tfrac12+\eta,\qquad\xi:=\eta+\tau_0+\mathrm{disc}(1+\tau_0)\le2\tau_0\ \ (\text{by c17}).\]
A one-root cell sum then has the form
\[S=\sum_{u\in\mathcal A}\alpha_u\sum_{v\in\mathcal B}\beta_ve_q(a\bar u\bar v),\]
where \(\mathcal A\subseteq[U/2,2U]\) and
\(\mathcal B\subseteq[V/2,2V]\) are the supports of the cell
coefficients (so \(|\mathcal A|\le\frac32U+1\le2U\), as
\(U=q^{\alpha_1}>q^{1/2-\xi}\ge e^{5L/36}\ge2\) by c15 and the bound
\(\xi<\frac1{12}\) below), \(|\alpha_u|,|\beta_v|\le1\), \((uv,q)=1\) on
the supports, \(a\) is a unit mod \(q\), and \(2U,2V<2q^{1/2+\eta}<q\)
by condition c26 (\(\log q\ge L/3\) by c15).

\textbf{Fourth moment.} Put \(K_{\mathrm{FS}}=\lfloor2V\rfloor\) and
extend the coefficients \(\beta_v\) by \(0\) for integers
\(1\le v\le K_{\mathrm{FS}}\) outside \(\mathcal B\). Since
\(V>q^{1/2-\xi}\ge2\) (c15, c17, c4, c24) and \(2V<q\) (c26), we have
\(1\le K_{\mathrm{FS}}\le q\) and
\(\mathcal B\subseteq[1,K_{\mathrm{FS}}]\). The \(u\in\mathcal A\) are
distinct modulo \(q\) (as \(2U<q\)) and coprime to \(q\), so
\(u\mapsto a\bar u\) is injective modulo \(q\). By Hölder's inequality
and extension to all \(w\bmod q\), then orthogonality, \[\begin{aligned}
|S|^4&\le|\mathcal A|^3\sum_{u\in\mathcal A}\Bigl|\sum_{1\le v\le K_{\mathrm{FS}}}\beta_ve_q(a\bar u\bar v)\Bigr|^4\\
&\le|\mathcal A|^3\sum_{w\bmod q}\Bigl|\sum_{1\le v\le K_{\mathrm{FS}}}\beta_ve_q(w\bar v)\Bigr|^4\\
&=|\mathcal A|^3q\!\!\sum_{\substack{1\le v_i\le K_{\mathrm{FS}},\ (v_i,q)=1\\\bar v_1+\bar v_2\equiv\bar v_3+\bar v_4\ (\bmod q)}}\!\!\beta_{v_1}\beta_{v_2}\overline{\beta_{v_3}\beta_{v_4}}\\
&\le8U^3q\,J_{K_{\mathrm{FS}}}(q),
\end{aligned}\] where \(J_{K_{\mathrm{FS}}}(q)\) counts ordered
quadruples \((v_1,v_2,v_3,v_4)\in[1,K_{\mathrm{FS}}]^4\cap\mathbb Z^4\),
with \((v_i,q)=1\) and
\(\bar v_1+\bar v_2\equiv\bar v_3+\bar v_4\pmod q\). Here
\(|\mathcal A|\le2U\), \(|\beta_v|\le1\), and \(\beta_v=0\) unless
\((v,q)=1\).

\textbf{Cayley's congruence (Fouvry--Shparlinski).} Fix
\(\varepsilon_{\mathrm{FS}}=\frac1{16}\) and let \(c_{\mathrm{FS}}\ge1\)
be an absolute constant in {[}FS, Lemma 2.2{]} for this fixed value of
\(\varepsilon\). For every integer modulus \(q\ge1\) and
\(1\le K_{\mathrm{FS}}\le q\), the published lemma gives
\[J_{K_{\mathrm{FS}}}(q)\le c_{\mathrm{FS}}\bigl(K_{\mathrm{FS}}^{7/2}q^{-1/2}+K_{\mathrm{FS}}^2\bigr)q^{\varepsilon_{\mathrm{FS}}}\le12c_{\mathrm{FS}}q^{\varepsilon_{\mathrm{FS}}}\bigl(V^2+V^{7/2}q^{-1/2}\bigr).\]
The underlying method goes back to Heath-Brown {[}HB, pp.~367--368{]};
the general-modulus statement used here is that of {[}FS{]}.

\textbf{Saving.} Combining these estimates and dividing by \((UV)^4\),
one obtains \[\begin{aligned}
\frac{|S|^4}{(UV)^4}
&\le96c_{\mathrm{FS}}q^{\varepsilon_{\mathrm{FS}}}\Bigl(\frac q{UV^2}+\frac{q^{1/2}}{UV^{1/2}}\Bigr)\\
&\le96c_{\mathrm{FS}}q^{\varepsilon_{\mathrm{FS}}}\bigl(q^{-\frac12+3\xi}+q^{-\frac14+\frac32\xi}\bigr)\\
&\le192c_{\mathrm{FS}}q^{-\frac14+\varepsilon_{\mathrm{FS}}+\frac32\xi},
\end{aligned}\] using \(U,V\ge q^{1/2-\xi}\) and
\(\xi\le2\tau_0<\frac1{12}\) (conditions c17, c4 and c24). Thus
\[\frac{|S|}{UV}\le(192c_{\mathrm{FS}})^{1/4}q^{-\frac1{16}+\frac{\varepsilon_{\mathrm{FS}}}{4}+\frac38\xi}\le q^{-1/32}\]
by condition c14. Indeed, after taking logarithms and dividing by
\(\log q\), the last inequality is implied by
\[\frac{\log(192c_{\mathrm{FS}})}{4\log q}+\frac{\varepsilon_{\mathrm{FS}}}{4}+\frac38\xi\le\frac1{32}.\]
Since \(c_{\mathrm{FS}}\ge1\), its left side is nonincreasing in
\(\log q\); condition c15 gives \(\log q\ge L/3\), and its value at
\(\log q=L/3\) is bounded by the left side of c14.

\textbf{The block.} Summing over the roots, the cells, \(d\), the Mellin
integral and \((k,j)\) exactly as in the proof of Lemma 7.2 (with
\(|S|\le UVq^{-1/32}\le8Mq^{-1/32}\) in place of Lemma 7.1), the
bilinear part of an item-3 block is at most
\(C_f\Lambda L^{120}\max_qq^{-1/32}\le C_f\Lambda L^{120}e^{-L/96}\), as
\(\log q\ge L/3\) (c15). Summed over the at most \(180L\log L\) central
blocks (\(\Lambda\le L^{20}\), Lemma 8.0), this is
\(\le C_fL^{142}e^{-L/96}\).

\subsection{8. The owner partition}\label{the-owner-partition}

\textbf{Lemma 8.0 (block geometry).} Write a block as
\((M,K)=(2^\mu,2^\kappa)\), with \(\mu\ge-1\) and
\(\kappa\ge\kappa_{\min}:=\lceil\log_2(K_{\mathrm{cut}}/4)\rceil\). Its
\emph{level} is \(t=\mu+\kappa\), so that \(\Lambda=2^t/H\) (a power of
\(2\) only when \(H\) is one) and \(\theta=\mu/\kappa\). For \(L\ge86\)
(implied by condition c24):

\begin{itemize}
\tightlist
\item
  \textbf{(a)} there are at most \(40\log_2L+1\le60\log L\) central
  levels (\(L^{-20}\le\Lambda\le L^{20}\));
\item
  \textbf{(b)} level \(t\) carries \(P(t)=\max(0,t-\kappa_{\min}+2)\)
  blocks. At central levels \(P(t)\le1.4427(L+20\log L)+3\le3L\). At the
  level with \(\Lambda\in(2^sL^{20},2^{s+1}L^{20}]\), \(s\ge0\),
  \(P(t)\le3L+s+1\);
\item
  \textbf{(c)}
  \(\sum_{\text{central }t}\min(\Lambda,1)\le20\log_2L+3\le29\log L+3\)
  and \(\sum_{\text{central }t}\Lambda\le2L^{20}\). Hence
  \(\sum_{\text{central blocks}}\Lambda\le6L^{21}\), and there are at
  most \(180L\log L\) central blocks;
\item
  \textbf{(d)} at a fixed central level, \(\theta\) is increasing in
  \(\mu\), and
  \(\theta(\mu+1)-\theta(\mu)>(1+\theta(\mu))^2/t\ge\log2\,(1+\theta(\mu))^2/(L+20\log L)\);
\item
  \textbf{(e)} let \(I\) be an interval with \(\inf I=\theta_a\ge0\),
  put \(\Delta_a=\log2\,(1+\theta_a)^2/(L+20\log L)\), and let \(f\ge0\)
  be nondecreasing. Then at each central level
  \[\sum_{\theta(\mu)\in I}f(\theta(\mu))\le\frac1{\Delta_a}\int_If+f(\sup I+\Delta_a),\qquad\#\{\mu:\theta(\mu)\in I\}\le\frac{|I|}{\Delta_a}+1 .\]
\end{itemize}

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  \textbf{(a)} The central band is
  \(t\in[\log_2H-20\log_2L,\ \log_2H+20\log_2L]\), and
  \(40\log_2L\le57.8\log L\).
\item
  \textbf{(b)} \(\mu\) runs over \([-1,t-\kappa_{\min}]\). Use
  \(\kappa_{\min}\ge\log_2K_{\mathrm{cut}}-2\) and
  \(\log_2H=(L-\log2)/\log2\). At an item-2 level,
  \(t\le\log_2H+20\log_2L+s+1\).
\item
  \textbf{(c)} The central levels with \(\Lambda\le1\) form a geometric
  series with largest term \(\le1\), and at most \(20\log_2L+1\) central
  levels have \(\Lambda>1\). The sum of \(\Lambda\) is geometric with
  largest term \(\le L^{20}\). Combine with (a) and (b).
\item
  \textbf{(d)} With \(\kappa=t-\mu\),
  \(\theta(\mu+1)-\theta(\mu)=t/(\kappa(\kappa-1))>t/\kappa^2=(1+\theta(\mu))^2/t\),
  and \(t\le(L+20\log L)/\log2\) at central levels.
\item
  \textbf{(e)} By (d), the intervals \([\theta_i,\theta_i+\Delta_a)\)
  attached to the points \(\theta_i\in I\) are disjoint, and
  \(f\ge f(\theta_i)\) on each. Only the last one leaves \(I\), by less
  than \(\Delta_a\). \ensuremath{\blacksquare}
\end{itemize}

\textbf{Proposition 8.1.}
\[\bigl|\sum_{\mathrm{blocks}}E_{M,K}(H)\bigr|=O_{f,\sigma,\varepsilon_0}\bigl((\log\log H)^{-2\varepsilon_0}\bigr).\]

\emph{Proof.} Each block is assigned to the \textbf{first} applicable
item below. The items are disjoint by construction and exhaustive. Each
total in the last column is the sum of the per-block bounds, with the
multiplicities of Lemma 8.0.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Item
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Blocks
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Bound used
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Total
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(\Lambda<L^{-20}\) & Lemma 5.4 & \(O(L^{-19})\) \\
2 & \(\Lambda>L^{20}\) (contains every \(M>H\) and every
\(K>a^2H^2+\vert\Delta\vert\)) & Lemma 5.5 & \(O(L^{-20/3})\) \\
--- & central band \(L^{-20}\le\Lambda\le L^{20}\): Fourier tail
\(\vert j\vert>J\) & Lemma 5.6 (M-route), Lemma 6.23(d) (row route) &
\(O(L^{-3})\) \\
--- & central band: \(e_f\) tail in M-route blocks & Lemma 5.11 &
\(O(L^{-8}\log L)\) \\
--- & central band: Mellin truncation (M-route blocks) & Lemma 5.7
(\(A_{\mathrm{Mel}}=60\)) & \(O(L^{-7})\) \\
3 & \(\vert\theta-1\vert\le\tau_0\) & §7.4 & super-polylogarithmic \\
4 & \(\vert\theta-\frac34\vert\le\tau_0\) (\(W_2\)) & §7.3 (row route) &
\(O(\eta(\log L)^3+(\log L)^4/L)+O(L^{-1}\log L)\) \\
5 & \(\vert\theta-\theta_\ell\vert\le\tau_0\),
\(3\le\ell\le\ell_{\max}\) & §7.2 (row route) &
\(O(\ell_{\max}\eta\log^2L+\ell_{\max}\log^3L/L)\) \\
6 & \(\theta\le\frac12+\gamma_H\) & Proposition 6.24 (row route) &
\(O((\log L)^2\gamma_H^2+\dots)\) \\
7 & \(\frac12+\gamma_H<\theta\le1+\tau_0\), outside items 3--5 & Lemma
7.2 & super-polylogarithmic \\
8 & \(\theta>1+\tau_0\) & Lemma 5.10 (the long variable is Type I) &
super-polylogarithmic \\
\end{longtable}

The central band also carries the row-route good and saturated parts of
items 4--6; their total is \(O(L^{-1}\log L)\) by Corollary 6.20 and
Lemma 6.23.

\textbf{Boundary checks.}

\begin{itemize}
\tightlist
\item
  Items 1--2 are closed under the strict inequalities, and the central
  band is everything else.
\item
  The windows \(W_1,\dots,W_{\ell_{\max}}\) of items 3--5 are pairwise
  disjoint and contained in \((\frac12,1+\tau_0]\) (§7.1, condition c4).
  Windows \(W_\ell\) with \(\ell\) close to \(\ell_{\max}\) may meet
  \(\{\theta\le\frac12+\gamma_H\}\), since
  \(\theta_{\ell_{\max}}-\frac12=\frac1{2\ell_{\max}}\ge\frac{\delta_M}2\)
  can be smaller than \(\gamma_H=\delta_M\). Such blocks are owned by
  item 5, which has priority, and the item-5 bound is valid there: §7.2
  uses only \(3\le\ell\le\ell_{\max}\),
  \(W_\ell\subset(\frac12,\frac23+\tau_0]\), \(\Psi_m\le C_f\) and Lemma
  6.23(b2), whose range contains these windows. Item 6 then bounds the
  remaining blocks with \(\theta\le\frac12+\gamma_H\); the bound of
  Proposition 6.24 is a sum of nonnegative per-block bounds, hence an
  upper bound for any subset of these blocks.
\item
  Item 7 contains no doubly exceptional bilinear cell (§7.1): by (7.0)
  and condition c19, a cell with indices \(\ell_1,\ell_2\ge2\) would
  force
  \(\theta\le\frac12+2\eta+\mathrm{disc}(1+\tau_0)<\frac12+\delta_M\),
  and a cell with indices \((1,\ell)\) forces \(\ell\le\ell_{\max}\) and
  \(\theta\in W_\ell\), i.e.~membership in items 3--5. So Lemma 7.1
  applies to every bilinear cell of item 7.
\item
  Item 8's Type-I property. Here \(UV\ge cM/d\ge cK^\theta L^{-40}\) for
  an absolute \(c>0\), and \(q^{1+2\eta}\le(2K)^{1+2\eta}\). Moreover
  \[(\theta-1-2\eta)\log K\ge(\tau_0-2\eta)\log\tfrac{K_{\mathrm{cut}}}4\ge(C'-2)\,\eta\,\bigl(L^{11/12+\sigma}-\log4\bigr)=(C'-2)\bigl(L^{1/3+3\sigma}-\eta\log4\bigr),\]
  and \((C'-2)L^{1/3+3\sigma}\) exceeds
  \(40\log L+\log8+(1+2\eta)\log2+(C'-2)\eta\log4\) by condition c10
  (\((C'-2)L^{1/3+3\sigma}>40\log L+10\), \(C'=3\), \(\eta\le1\)). Since
  every non-empty cell has \(UV\ge M/(8d)\ge K^\theta/(8L^{40})\), and
  \(q^{1+2\eta}\le(2K)^{1+2\eta}\), this gives \(UV>q^{1+2\eta}\); so
  one of \(U,V\) is \(\ge q^{1/2+\eta}\), and every cell is Type I.
\item
  The blocks that meet \(K\approx K_{\mathrm{cut}}\) and are not in item
  1 have \(\theta\gg L^{1/12-\sigma}\), because
  \(\log K\le L^{11/12+\sigma}+O(1)\) and
  \(\log M\ge L-\log K-20\log L-O(1)\). So, for \(H\ge H_0\) (constraint
  c18), they lie in item 8 or item 2. This remark is not used anywhere:
  the owner rule assigns every block by its \((\theta,\Lambda)\).
\end{itemize}

\textbf{Dominant term.} With \(\gamma_H=(\log L)^{-1-\varepsilon_0}\),
the dominant term is
\((\log L)^2\gamma_H^2=(\log L)^{-2\varepsilon_0}=(\log\log2H)^{-2\varepsilon_0}\).
\ensuremath{\blacksquare}

\textbf{Centering.} Let \(E_k=E_k(H)\) and \(C_k=C_{\mathrm{off}}(k)\).
By Lemma 5.1,
\[E_{\mathrm{off}}(H)-\sum_kC_k=\sum_k(1-\psi(k))(E_k-C_k)+\sum_{\mathrm{blocks}}E_{M,K}-\sum_k\psi(k)C_k.\]
The three terms are bounded as follows.

\begin{itemize}
\tightlist
\item
  The first term is \(\ll K_{\mathrm{cut}}^7H^{-1/10}\), by Corollary
  3.3.
\item
  The second term is bounded by Proposition 8.1.
\item
  The third term is
  \(\le\sum_{k\ge K_{\mathrm{cut}}/4}|C_k|\ll K_{\mathrm{cut}}^{-1/2}\),
  by Theorem 1(2).
\end{itemize}

The last bound uses
\(|C_k|\ll g_2(k)\rho(k)\tau(k)\log k/\varphi(k)\ll k^{-2+o(1)}\).

\subsection{9. The finite-prime
remainder}\label{the-finite-prime-remainder}

\textbf{Proposition 9.1.} \(R_0(H)=C_{R_0}+O_f(H^{-1/5})\), where
\[C_{R_0}=\frac12+G_{\mathrm{reg}}\sum_{r\bmod Q_f}c_r\int_0^1\Psi_r(1/t)\,dt-\frac1{2P_f(0)\mathfrak S_f},\]
with
\[\Psi_r(u)=\frac{Q_f}{4\pi^2}\sum_{j\ne0}\frac{1-e(-ju/Q_f)}{j^2}\widehat P(j\bar r),\qquad c_r=\lim_x\frac1x\sum_{m\le x,\ m\equiv r\,(Q_f)}a_f(m).\]

\emph{Proof.} We have \(\mathrm{Osc}_{m,1}(H)=\frac mH\Psi_m(H/m)\) by
Lemma 2.4 with \(k=1\). Here \(\Psi_r\) is a finite combination of
shifted \(\overline B_2\) by (2.16a\('\)), so it is bounded and globally
Lipschitz.

\textbf{Middle range.} Split at \(m=\epsilon H\). Stieltjes summation
with Lemma 3.2 (\(R=Q_f\)) gives an error
\[\ll\epsilon+H^{-1/4}\epsilon^{-1/4}.\] Take \(\epsilon=H^{-1/5}\).

\textbf{Tail.} Also
\(\sum_{m\ge H}a_f(m)/m^2=C_{\mathcal A}/H+O(H^{-5/4})\), and Lemma
2.2(d) turns \(\frac{G_{\mathrm{reg}}C_{\mathcal A}}2\) into
\(\frac1{2P_f(0)\mathfrak S_f}\). \ensuremath{\blacksquare}

\subsection{10. Positive discriminant}\label{positive-discriminant}

Let \(\Delta>0\) be a nonsquare, and let \(Q_h\) be a narrow-class
representative.

\begin{itemize}
\tightlist
\item
  Let \((T,U)\) be the least positive solution of \(T^2-\Delta U^2=4\).
\item
  Then
  \(\gamma_0=\begin{pmatrix}(T-B_hU)/2&-C_hU\\A_hU&(T+B_hU)/2\end{pmatrix}\)
  generates \(\mathrm{Aut}^+(Q_h)/\{\pm I\}\), and
  \(\operatorname{tr}\gamma_0=T>2\).
\item
  Let \(L_1,L_2\) be its eigen-linear forms, so that
  \(L_1\circ\gamma_0=\varepsilon_hL_1\) and
  \(L_2\circ\gamma_0=\varepsilon_h^{-1}L_2\), with
  \(\varepsilon_h=(T+U\sqrt\Delta)/2>1\).
\item
  Define
  \(\mathcal S_h=\{v:\ Q_h(v)>0,\ \operatorname{sgn}(A_h)L_1(v)>0,\ u_0\le\log|L_1/L_2|<u_0+2\log\varepsilon_h\}\).
\end{itemize}

\textbf{Lemma 10.1.}

\begin{itemize}
\tightlist
\item
  \textbf{(a)} Every \(\mathrm{Aut}^+(Q_h)\)-orbit of vectors \(v\) with
  \(Q_h(v)>0\) meets \(\mathcal S_h\) exactly once.
\item
  \textbf{(b)} \(c_h|v|^2\le Q_h(v)\le c_h'|v|^2\) on \(\mathcal S_h\),
  with constants \(c_h,c_h'>0\). (These are not the coefficient \(C_h\)
  of \(Q_h\).) Explicitly, fix a normalisation of \(L_1,L_2\) (by (c)
  one may take
  \(\{L_1,L_2\}=\{2A_hx+(B_h+\sqrt\Delta)y,\ 2A_hx+(B_h-\sqrt\Delta)y\}\),
  ordered so that \(L_1\circ\gamma_0=\varepsilon_hL_1\); then
  \(\kappa_h=1/(4A_h)\)). If \(M_h\) is the matrix with rows
  \(L_1,L_2\), \(\|\cdot\|\) is the operator norm for the euclidean
  norm, \(\kappa_h\) is defined by \(Q_h=\kappa_hL_1L_2\) (see the
  proof) and \(U_h=\max(|u_0|,|u_0+2\log\varepsilon_h|)\), one can take
  \[c_h=\frac{|\kappa_h|e^{-U_h}}{2\|M_h^{-1}\|^2},\qquad c'_h=\frac{|\kappa_h|\,\|M_h\|^2}2 .\]
\item
  \textbf{(c)} \(L_1\) and \(L_2\) are, up to nonzero real factors, the
  two linear factors of \(Q_h\) over \(\mathbb R\); the lines
  \(\{L_1=0\}\), \(\{L_2=0\}\) are the isotropic lines of \(Q_h\).
\end{itemize}

\emph{Proof.} We use the classical description of the proper automorphs
(Appendix A.5): for a primitive form of nonsquare discriminant
\(\Delta>0\), \(\mathrm{Aut}^+(Q_h)=\{\pm\gamma_0^n:n\in\mathbb Z\}\),
with \(\gamma_0\) as above.

\begin{itemize}
\tightlist
\item
  \textbf{(c)} Since \(\Delta>0\) is not a square and \(A_h\ne0\),
  \(Q_h=A_h(x-\omega_1y)(x-\omega_2y)\) with distinct real
  \(\omega_{1,2}=(-B_h\pm\sqrt\Delta)/(2A_h)\). Let \(\ell_1,\ell_2\) be
  these two linear factors. From \(Q_h\circ\gamma_0=Q_h\) and unique
  factorisation in \(\mathbb R[x,y]\),
  \(\{\ell_1\circ\gamma_0,\ell_2\circ\gamma_0\}\) is
  \(\{\lambda\ell_1,\lambda^{-1}\ell_2\}\) or
  \(\{\lambda\ell_2,\lambda^{-1}\ell_1\}\) for some \(\lambda\ne0\). In
  the second case \(\ell_1\circ\gamma_0^2=\ell_1\), so \(1\) would be an
  eigenvalue of \(\gamma_0^2\), whose eigenvalues are
  \(\varepsilon_h^{\pm2}\ne1\). So
  \(\ell_i\circ\gamma_0=\lambda_i\ell_i\), i.e.~\(\ell_1,\ell_2\) are
  left eigenvectors of \(\gamma_0\), with eigenvalues
  \(\{\varepsilon_h,\varepsilon_h^{-1}\}\). Since the eigenvalues are
  distinct, the eigen-linear forms are unique up to scalars, so
  \(L_1,L_2\) are multiples of \(\ell_1,\ell_2\) (in some order), and
  \(Q_h=\kappa_hL_1L_2\) for a real \(\kappa_h\ne0\).
\item
  \textbf{(a)} In the coordinates
  \((\ell_1,\ell_2)=(L_1(v),L_2(v))=M_hv\) (\(M_h\) invertible by (c)),
  \(\{Q_h>0\}=\{\kappa_h\ell_1\ell_2>0\}\) is the union of the two open
  quadrant-cones
  \(\mathcal K_s=\{\operatorname{sgn}\ell_1=s,\ \operatorname{sgn}\ell_2=s\operatorname{sgn}\kappa_h\}\),
  \(s=\pm1\). The map \(-I\) swaps them. Since
  \(L_1\circ\gamma_0=\varepsilon_hL_1\) and
  \(L_2\circ\gamma_0=\varepsilon_h^{-1}L_2\) with \(\varepsilon_h>0\),
  \(\gamma_0\) preserves each \(\mathcal K_s\) and acts by
  \((\ell_1,\ell_2)\mapsto(\varepsilon_h\ell_1,\varepsilon_h^{-1}\ell_2)\).
  The condition \(\operatorname{sgn}(A_h)L_1(v)>0\) selects one cone
  \(\mathcal K\). On \(\mathcal K\), the map
  \(v\mapsto(r,Q)=(\log|\ell_1/\ell_2|,Q_h(v))\) is a bijection onto
  \(\mathbb R\times(0,\infty)\) (given \((r,Q)\):
  \(|\ell_1|=e^{r/2}(Q/|\kappa_h|)^{1/2}\),
  \(|\ell_2|=e^{-r/2}(Q/|\kappa_h|)^{1/2}\), signs fixed), and
  \(\gamma_0\) acts by \((r,Q)\mapsto(r+2\log\varepsilon_h,Q)\). Now let
  \(v\) have \(Q_h(v)>0\). Exactly one of \(\pm v\) lies in
  \(\mathcal K\), say \(v'\); the orbit \(\{\pm\gamma_0^nv\}\) meets
  \(\mathcal K\) exactly in \(\{\gamma_0^nv':n\in\mathbb Z\}\), and
  exactly one \(n\) puts \(r(\gamma_0^nv')=r(v')+2n\log\varepsilon_h\)
  in \([u_0,u_0+2\log\varepsilon_h)\). By Lemma 6.1(c) no nontrivial
  automorph fixes \(v\), so this orbit point corresponds to exactly one
  element of \(\mathrm{Aut}^+(Q_h)\).
\item
  \textbf{(b)} On \(\mathcal S_h\),
  \(r\in[u_0,u_0+2\log\varepsilon_h)\), so
  \(\ell_1^2+\ell_2^2=|\ell_1\ell_2|(e^r+e^{-r})\le2e^{U_h}|\ell_1\ell_2|=2e^{U_h}Q_h(v)/|\kappa_h|\).
  Hence
  \(|v|^2\le\|M_h^{-1}\|^2(\ell_1^2+\ell_2^2)\le2e^{U_h}\|M_h^{-1}\|^2Q_h(v)/|\kappa_h|\),
  which is the lower bound. The upper bound follows from
  \(Q_h(v)=|\kappa_h||\ell_1\ell_2|\le\frac{|\kappa_h|}2(\ell_1^2+\ell_2^2)\le\frac{|\kappa_h|}2\|M_h\|^2|v|^2\).
  (With the symmetric choice \(u_0=-\log\varepsilon_h\),
  \(U_h=\log\varepsilon_h\), so \(c_h^{-1/2}\) and \(C_{\mathrm{box}}\)
  grow like \(\varepsilon_h^{1/2}\).) \ensuremath{\blacksquare}
\end{itemize}

\textbf{Lemma 10.2 (row geometry, \(\Delta>0\)).} On a block, every
representation datum \((h,o,x,y)\) with \(K/2\le Q_h(x,y)\le2K\)
satisfies \(|x|,|y|\le C_{\mathrm{box}}X\) and
\(c_0X\le|\text{long coordinate}|\le C_0X\) (constants of §6.1). For a
fixed long coordinate, the admissible set of the other coordinate is a
union of at most \(2\) intervals of total length \(\le C_rX\). This
holds for both orientations \(\{|x|\ge|y|\}\) and \(\{|y|>|x|\}\).

\emph{Proof.} The size bounds are those of §6.1, with
\(c_h|v|^2\le Q_h(v)\le c'_h|v|^2\) on \(\mathcal S_h\) (Lemma 10.1(b)).
Fix the long coordinate, say \(x\) (the \(y\)-long case is symmetric).
In the notation of the proof of Lemma 10.1, \(\mathcal S_h\) is the
intersection of the open convex cone \(\mathcal K\) (an intersection of
two open half-planes) with
\(\{e^{u_0}|L_2|\le|L_1|<e^{u_0+2\log\varepsilon_h}|L_2|\}\); on
\(\mathcal K\) the signs of \(L_1,L_2\) are fixed, so this set is the
intersection of two half-planes through \(0\). Hence \(\mathcal S_h\) is
convex, and its intersection with the line \(\{(x,y):y\in\mathbb R\}\)
is an interval. On it, \(K/2\le Q_h(x,y)\le2K\) is a condition on a
quadratic polynomial in \(y\) with leading coefficient \(C_h\ne0\); one
of the two inequalities defines an interval and the other the complement
of an open interval, so together they define a union of at most \(2\)
intervals. The orientation condition \(|y|\le|x|\) is an interval. So
the admissible set is a union of at most \(2\) intervals, contained in
\([-C_{\mathrm{box}}X,C_{\mathrm{box}}X]\), of total length
\(\le2C_{\mathrm{box}}X\le C_rX\). \ensuremath{\blacksquare}

\emph{Formal correspondence.} In the terminal proof the sector is fixed
before the blocks, with the symmetric choice \(u_0=-\log\varepsilon_h\).
The row interval and coercivity estimates are used for that fixed choice
and both orientations. The more general sector statement and the
identification of the explicit inverse matrix with \(M_h^{-1}\) are
separately proved; the terminal proof uses the explicit inverse matrix
estimates directly. The root/representation correspondence used in the
terminal proof includes the unrestricted-datum root construction.

\textbf{Proposition 10.3 (transport).} For \(\Delta>0\), every statement
of §§5--8 holds, with constants depending on \(f\) (through the class
representatives, the sectors \(\mathcal S_h\) and the constants of
§6.1). The proofs in §§5--8 use only ingredients of the following kinds,
none of which depends on the sign of \(\Delta\):

\begin{itemize}
\tightlist
\item
  polynomial identities in \(A_h,B_h,C_h,x,y,D\) with
  \(B_h^2-4A_hC_h=\Delta\): the identities
  \(\mathcal L^2=4C_hQ+\Delta x^2\) and
  \(\mathcal L(y+D)Q(y)-\mathcal L(y)Q(y+D)=DN_D(y)\) (Lemma 6.14), and
  the resultants and the collision formula (Lemma 6.15), all derived
  there for general \(A_h,B_h,C_h\);
\item
  local statements at primes \(p\nmid B_{\mathrm{bad}}\), where only
  \(p\ge5\) and \(\Delta\not\equiv0\pmod p\) are used;
\item
  anisotropy of \(Q_h\) over \(\mathbb Q\) (\(\Delta\) is not a square)
  together with \(|Q_h(v)|\le C_Q|v|^2\) (Lemma 6.18);
\item
  statements about the integers \(m\) and \(x\) only (densities,
  windows, M-route);
\item
  row geometry: \(k=Q_h(x,y)>0\); \(|x|,|y|\le C_{\mathrm{box}}X\) and
  \(c_0X\le|\text{long coordinate}|\le C_0X\); \(I_x\) a union of at
  most \(2\) intervals of total length \(\le C_rX\) (§6.1, Lemmas
  10.1--10.2).
\end{itemize}

Signs enter only through \(|x|\), \(|C_h|\) and \(|A_h|\) in \(g_x\) and
\(g_Y\), and through \(\varepsilon=\operatorname{sgn}(x)\) (resp.
\(\varepsilon'=\operatorname{sgn}(y)\)). The latter enters only in the
reciprocity step of Lemma 6.2, whose proof uses only \(k>0\), \(N>0\)
and \(\varepsilon^2=1\), and is therefore valid for both signs of
\(\Delta\) (proof of (R1)). The weight is \(\mu(\mathfrak r)=1\), and by
Lemma 6.1 and Lemma 10.1(a) each root has total weight \(1\).
\ensuremath{\blacksquare}

\subsection{11. Proof of Theorem 2; DAG; error
ledger}\label{proof-of-theorem-2-dag-error-ledger}

\subsubsection{11.1 Proof, dependency DAG and error
ledger}\label{proof-dependency-dag-and-error-ledger}

\textbf{Proof of Theorem 2.} By Proposition 2.5,
\[W_f(H)=D_f+E_{\mathrm{off}}+R_0.\] The three pieces are handled as
follows:

\begin{itemize}
\tightlist
\item
  Lemma 2.6 gives
  \(D_f=-\frac{\log H}{2\mathfrak S_f}+C_{\mathrm{diag}}+O(H^{-1/4})\);
\item
  Proposition 9.1 gives \(R_0=C_{R_0}+O(H^{-1/5})\);
\item
  the centering of §8 gives
  \(E_{\mathrm{off}}=\sum_{k>1}C_{\mathrm{off}}(k)+O((\log\log H)^{-2\varepsilon_0})\).
\end{itemize}

Hence Theorem 2 holds, for \(H\ge H_0\), with
\[C^\star_f=C_{\mathrm{diag}}+C_{R_0}+\sum_{k>1}C_{\mathrm{off}}(k).\tag{11.1}\]
Equivalently, by the explicit evaluation (3.13) of the fixed-modulus
constants,
\[C^\star_f=C_{\mathrm{diag}}+C_{R_0}-\frac1{\mathfrak S_f}\sum_{\substack{p\ \mathrm{regular}\ \mathrm{split}}}\frac{\log p}{(p-1)(p-2)}.\tag{11.1a}\]
The prime sum is absolutely convergent. Equation (11.1) remains the
defining expression for \(C^\star_f\). Each error term above, and each
entry of the error ledger below, is
\(O_{f,\sigma,\varepsilon_0}((\log L)^{-2\varepsilon_0})\) for
\(H\ge H_0\), and
\((\log L)^{-2\varepsilon_0}=(\log\log2H)^{-2\varepsilon_0}\le(\log\log H)^{-2\varepsilon_0}\).
The finitely many integers \(16\le H<H_0\) are absorbed into the implied
constant (remark after Theorem 2). \(C^\star_f\) does not depend on
\(\sigma\), \(\varepsilon_0\) or the auxiliary choices, because it is
the limit of \(W_f(H)+\frac{\log H}{2\mathfrak S_f}\).
\ensuremath{\blacksquare}

\newpage

\textbf{Dependency DAG.}

\begin{verbatim}
Theorem 2
 |- Prop 2.5 (exact decomposition) -- Lemma 2.3 (2.16b) -- Lemma 2.1
     ;  Lemma 2.4(ii) (2.16a,
     even h)
 |- Lemma 2.6 (D_f) -- Lemma 2.2
 |- Prop 9.1 (R_0) -- Lemma 2.4(ii),(iii), Lemma 3.2
 `- centering (§8)
     |- Cor 3.3 -- Theorem 1 -- Lemmas 3.1, 3.2, Lemma 2.4(ii)
     |- Theorem 1(2) (closed form (3.13), summability) -- Lemma
         2.2(d), Lemma 3.2 (c_0(k))
     `- Prop 8.1 (owner partition) -- Lemma 5.1 (rearrangement),
         Lemma 8.0 (block geometry)
         |- (2.17a) per-root form -- Lemma 2.4(i),(iii), CRT phase
             identity (§2.3)
         |- item 1: Lemma 5.4 -- Lemma 5.2 -- Lemma 2.4(i)
         |- item 2: Lemma 5.5 -- Prop 4.2 -- [NT Cor 3], Lemma 4.1
         |- central band: Lemma 5.6 (Fourier tail), Lemma 5.11 (e_f),
             Lemma 5.7 (Mellin)
         |- items 3,7,8 (M-route): §5.4, Lemmas 5.2, 5.7-5.11,
             (7.0)-(7.1), Lemma 7.1, Lemma
             7.2, [BG Thm 3],
         |                         §7.4 -- [FS Lemma 2.2,
             eps_FS=1/16; HB method], Lemma 5.8 --
             [MM Thm 2]
         `- items 4,5,6 (row route):
              (6.0) partition -- Lemma 6.4 (row form R) -- Lemmas
                  6.1, 6.2 (Gauss, phases),
                  (5.0)
              good:  Prop 6.19 (BI), Cor 6.20 -- Prop 6.9 (row
                  estimate (6.9), any amplitude)
                  -- Lemma 6.8A (Abel), Prop 6.8
                         -- Lemmas 6.3, 6.5-6.7 (admissible q_1,
                             supports), 6.10-6.17
                             (classes, mask (6.1), vdC, phase, MM,
                                 levels) -- [MM Thm 2]
                     -- Lemma 6.18 (averaged large squares)
              bad / saturated / Fourier tail: Lemma 6.23 -- Lemma 5.3
                  (Transfer T), Lemma 6.3
                  (P_sat bound), Lemma 6.22 (R2), Lemma 6.21(i)-(iii)
              item 4: §7.3 (own count of X_2) ; item 5: §7.2 -- Lemma
                  6.23(b2) ; item 6: Prop
                  6.24 -- Lemma 6.23(b1),(b2),(c)
 Delta>0: Lemmas 10.1-10.2, Prop 10.3 feed Lemmas 6.1, 6.18, 6.22 and
     the row geometry of §6.1.
 Thresholds: conditions c1-c28 and Lemma 11.3 (§11.2) feed every "for
     H >= H_0".
\end{verbatim}

\textbf{Error ledger.} The totals below are derived in §§5--8, with the
multiplicities of Lemma 8.0. Every \(o(1)\) holds uniformly in one
simultaneous range \(H\ge H_0(f,\sigma,\varepsilon_0)\), made explicit
in §11.2.

Each entry below gives a contribution, its bound and the statement
establishing it.

\textbf{\(D_f\)}

\emph{Bound:} \[O(H^{-1/4})\]

\emph{Source:} Lemma 2.6

\textbf{\(R_0\)}

\emph{Bound:} \[O(H^{-1/5})\]

\emph{Source:} Prop 9.1

\textbf{\(k\le4K_{\mathrm{cut}}\)}

\emph{Bound:} \[O(K_{\mathrm{cut}}^7H^{-1/10})\]

\emph{Source:} Cor 3.3

\textbf{constant tail}

\emph{Bound:} \[O(K_{\mathrm{cut}}^{-1/2})\]

\emph{Source:} Theorem 1(2)

\textbf{items 1, 2}

\emph{Bound:} \(O(L^{-19})\), \(O(L^{-20/3})\)

\emph{Source:} Lemmas 5.4, 5.5

\textbf{Fourier tail}

\emph{Bound:} \[O(L^{-3})\]

\emph{Source:} Lemma 5.6 (M-route), Lemma 6.23(d) (row route)

\textbf{\(e_f\) tail}

\emph{Bound:} \[O(L^{-8}\log L)\]

\emph{Source:} Lemma 5.11

\textbf{Mellin truncation}

\emph{Bound:} \(O(L^{53-A_{\mathrm{Mel}}})=O(L^{-7})\)
(\(A_{\mathrm{Mel}}=60\))

\emph{Source:} Lemma 5.7

\textbf{Type-I cells (items 3, 7, 8)}

\emph{Bound:} \(O(\exp(-L^{1/3+3\sigma}+252\log L))\), \(=O(L^{-3})\) by
c2

\emph{Source:} Lemma 5.10

\textbf{saturation}

\emph{Bound:} \[O(L^{-1}\log L)\]

\emph{Source:} Lemma 6.23(d)

\textbf{good rows, main channel}

\emph{Bound:} \[O(L^{-1})\]

\emph{Source:} Cor 6.20

\textbf{good rows, large squares}

\emph{Bound:} \[O(L^{56}(\log L)^5e^{-\frac12L^{11/12+\sigma}})\]

\emph{Source:} Cor 6.20

\textbf{bad rows, critical window (item 6)}

\emph{Bound:}
\(O((\log L)^2\gamma_H^2+(\log L)^3\gamma_H/L+(\log L)^4/L^2)=O((\log L)^{-2\varepsilon_0})\)
(\textbf{dominant})

\emph{Source:} Prop 6.24

\textbf{bad rows, \(W_\ell\), \(3\le\ell\le\ell_{\max}\) (item 5)}

\emph{Bound:} \[O(\ell_{\max}\eta\log^2L+\ell_{\max}\log^3L/L)\]

\emph{Source:} §7.2

\textbf{bad rows, \(W_2\) (item 4)}

\emph{Bound:} \[O(\eta\log^2L+\log^3L/L)\]

\emph{Source:} §7.3

\textbf{item 3, bilinear cells}

\emph{Bound:} \[O(L^{142}e^{-L/96})\]

\emph{Source:} §7.4

\textbf{item 7, bilinear cells}

\emph{Bound:}
\[O(L^{-150}\exp(-\frac1{48}L^{5/12+2\sigma}(\log L)^{-2-2\varepsilon_0}))\]

\emph{Source:} Lemma 7.2

\textbf{item 8}

\emph{Bound:} Type-I cells only

\emph{Source:} Prop 8.1

Every entry is
\(O_{f,\sigma,\varepsilon_0}((\log L)^{-2\varepsilon_0})\): each is an
explicit function of \(L\) (or \(H\)) times an \(f\)-constant, and for
\(L\ge L^*\) (Lemma 11.3) it is at most
\(C_{f,\sigma,\varepsilon_0}(\log L)^{-2\varepsilon_0}\): the item-6
entry is \(O((\log L)^{-2\varepsilon_0})\) (the dominant entry), and
every other entry is \(o((\log L)^{-2\varepsilon_0})\) as
\(L\to\infty\).

\subsubsection{11.2 Parameter constraints and the explicit
threshold}\label{parameter-constraints-and-the-explicit-threshold}

\textbf{What is claimed.} Every inequality that the proof uses ``for
\(H\ge H_0\)'' is one of the conditions c1--c28 below or one of the
consequences recorded in their entries (\emph{Consequence and use}).
Condition c16 is superseded by c23; it is kept for reference only.
Condition c18 is used only in the non-portant remark in §8. The formal
proof uses a normalized threshold family for the row estimates
(c12--c13) and a single fixed witness for the FS estimate and c14.
Separate literal threshold lemmas are not necessarily dependencies of
the terminal proof. No parameter is defined through a bound that is
still to be proved.

\textbf{Notation.} \(C'=3\), \(C''=200\), \(C_-=400\), \(L=\log2H\),
\(\eta=L^{-7/12+2\sigma}\),
\(\gamma_H=\delta_M=(\log L)^{-1-\varepsilon_0}\),
\(\tau_0=3\eta+200\log L/L\), \(\ell_{\max}=\lfloor1/\delta_M\rfloor\),
\(\ell_0=\log L/L\), \(K_{\mathrm{cut}}=\exp(L^{11/12+\sigma})\);
\(\log q_{\min}(\theta)\) and \(\mathrm{disc}(\theta)\) are as in (7.0).
The \(f\)-constants are those of §6.1
(\(c_0,C_0,C_{\mathrm{box}},C_r,C_Q\)), \(c_1=2Q_faC_0\),
\(c_2=Q_fac_0/4\),
\(C^{\mathrm{sat}}_f=Q_fa\operatorname{rad}(B_{\mathrm{bad}})^2\), and
\[\kappa_f=3|\log c_1|+2|\log(c_2/C^{\mathrm{sat}}_f)|+|\log c_0|+\log16,\qquad L_2=C_0(C^{\mathrm{sat}}_f)^2c_2^{-1}L^{148}\ (=C^{\mathrm{sat}}_fL^{12}L_1\text{ of §7.3}).\]
\(C_R\) is the absolute constant of the Rankin bound in Proposition 6.9,
Step 1, and the \(C_f\) in c12, c13 are the \(f\)-constants of Steps 1
and 6 there. \(\varepsilon_{\mathrm{FS}}=1/16\), and
\(c_{\mathrm{FS}}\ge1\) is an absolute constant such that {[}FS, Lemma
2.2{]} gives
\(J_K(q)\le c_{\mathrm{FS}}(K^{7/2}q^{-1/2}+K^2)q^{\varepsilon_{\mathrm{FS}}}\)
for every integer \(q\ge1\) and every \(1\le K\le q\).

\textbf{Reduction to \(L\).} In a central block with \(\theta\ge0\) (so
\(L^{-20}\le\Lambda\le L^{20}\), \(M=K^\theta\ge\frac12\)):
\[\log K\ge\frac{L-\log2-20\log L}{1+\theta},\qquad\log K\le L+20\log L,\qquad X=\sqrt K\ge\tfrac12K_{\mathrm{cut}}^{1/2}=\tfrac12e^{\frac12L^{11/12+\sigma}}.\tag{11.2}\]
By (11.2), each condition that is needed ``for all central blocks with
\(\theta\) in a range'' follows from the inequality in \(L\) alone
stated in its entry below (the worst case is indicated); and each
condition needed ``for all moduli \(q\) with \(\log q\ge L/3\)'' follows
from its case \(\log q=L/3\), because its left side is monotone in
\(\log q\) in the required direction (increasing for c3, c22, c26; the
error side decreasing for c14). In every M-route block with
\(\theta\le1+\tau_0\), \(\log q\ge L/3\) by c15.

\textbf{Parameter conditions c1--c28.} Each condition is an inequality
in \(L\) (required for all \(L\ge L_i\)), together with its consequences
and the reason it holds for sufficiently large \(L\). The entries
reproduce the constraints of the proof.

\textbf{Condition c1.}

\[7L^{11/12+\sigma}+\log L\le\frac1{10}(L-\log2)\]

\emph{Consequence and use:} \(K_{\mathrm{cut}}^7H^{-1/10}\le L^{-1}\);
Cor 3.3, centering (§8)

\emph{Asymptotic justification:} \(\frac{11}{12}+\sigma<1\)

\textbf{Condition c2.}

\[L^{-7/12+2\sigma}(L^{11/12+\sigma}-\log4)\ge255\log L\]

\emph{Consequence and use:}
\(\eta\log(K_{\mathrm{cut}}/4)\ge255\log L\); Lemma 5.10

\emph{Asymptotic justification:} left side \(\sim L^{1/3+3\sigma}\)

\textbf{Condition c3.}

\[\frac{\eta\delta_M^2}{48}L\ge360\delta_M^{-2}\log\frac4{\delta_M}+8\delta_M^{-1}\log(2L)+300\log L\]

\emph{Consequence and use:}
\(\frac{\eta\delta_M^2}{16}\log q\ge\log C(k_1,k_2;q)+300\log L\) for
\(\log q\ge L/3\) (Lemma 7.1 bound on \(\log C\)); Lemma 7.2

\emph{Asymptotic justification:} left
\(=\frac1{48}L^{5/12+2\sigma}(\log L)^{-2-2\varepsilon_0}\), right
\(\ll(\log L)^{2+2\varepsilon_0}\log\log L\)

\textbf{Condition c4.}

\[6\eta+400\frac{\log L}L<\frac14\delta_M^2\]

\emph{Consequence and use:}
\(2\tau_0<\frac1{2\ell_{\max}(\ell_{\max}+1)}\) (as
\(\ell_{\max}(\ell_{\max}+1)\le2\delta_M^{-2}\)); windows disjoint and
\(W_\ell\subset(\frac12,1+\tau_0]\) (§7.1), §7.2, §7.4, Prop 8.1

\emph{Asymptotic justification:} left \(\ll L^{-7/12+2\sigma}\), right
\(\asymp(\log L)^{-2-2\varepsilon_0}\)

\textbf{Condition c5.}

\[16\eta\delta_M^{-2}\le1\]

\emph{Consequence and use:} \(8\eta\delta_M^{-2}\le\frac12\); Lemma 7.1,
(7.1); with c24, \(\eta\le\delta_M^2/16\le\frac1{64}\), so
\(q^{-1/2}\le q^{-\eta}\) (Lemma 5.9)

\emph{Asymptotic justification:}
\(\eta\delta_M^{-2}=L^{-7/12+2\sigma}(\log L)^{2+2\varepsilon_0}\to0\)

\textbf{Condition c6.}

\[\frac12e^{\frac12L^{11/12+\sigma}}\ge L^{200}\]

\emph{Consequence and use:} \(X\ge L^{200}\); Prop 6.9 Steps 1, 6; Cor
6.20; Lemma 6.23(d); \(Y_{\mathrm{lev}}=XL^{-33}\ge1\) (Lemma 6.18, Prop
6.9 Step 3)

\emph{Asymptotic justification:} exponential vs power

\textbf{Condition c7.}

(i) \(400\log L\le L/6\); (ii)
\(\lvert\log c_1\rvert+124\log L<\frac{800}3\frac{\log L}L(L-\log2-20\log L)\)

\emph{Consequence and use:} (i) \(C_-\ell_0\le\frac16\), so
\(\theta>\frac13\) in Lemma 6.23(b1),(b2) and Prop 6.24; (ii) \(A_w<1\)
for \(0<\theta\le\frac12-C_-\ell_0\); Lemma 6.23(c); (i) with c24:
\(\log L>10\), so \(\gamma_H<\frac1{10}<\frac16+\tau_0\) and the item-6
range lies in the range of Lemma 6.23(b2) (Prop 6.24)

\emph{Asymptotic justification:} (ii): right \(\sim266.7\log L\)

\textbf{Condition c8.}

\[(\frac12-2\gamma_H)\frac{L-\log2-20\log L}{3/2+\gamma_H}\ge372\log L+\kappa_f\]

\emph{Consequence and use:} all window inequalities of Lemma 6.23(b1)
(worst case \(A_w^3\le M/2\) at \(\gamma'=\gamma_H\))

\emph{Asymptotic justification:} left \(\sim L/3\)

\textbf{Condition c9.}

\[(\frac14-3\tau_0)\frac{L-\log2-20\log L}{7/4+\tau_0}>408\log L+2\lvert\log\frac{C_0C^{\mathrm{sat}}_f}{c_2}\rvert+3\lvert\log\frac{c_1}{c_0}\rvert+\lvert\log C_0\rvert\]

\emph{Consequence and use:} \(L_1^2\le Y_2\) and \(Y_2^3>C_0X\) on
\(W_2\); §7.3

\emph{Asymptotic justification:} left \(\sim L/7\)

\textbf{Condition c10.}

\[L^{1/3+3\sigma}>40\log L+10\]

\emph{Consequence and use:} \((C'-2)L^{1/3+3\sigma}>40\log L+10\); Prop
8.1, item 8

\emph{Asymptotic justification:} power vs log

\textbf{Condition c11.}

\[1.4427(L+20\log L)+3\le3L\]

\emph{Consequence and use:} Lemma 8.0(b)

\emph{Asymptotic justification:} implied by c24

\textbf{Condition c12.}

\[C_fC_R(32\log L)^8\le L\]

\emph{Consequence and use:} Prop 6.9, Step 1

\emph{Asymptotic justification:} power vs log

\textbf{Condition c13.}

\[L^{1/2}\ge C_f(32\log L)^2\]

\emph{Consequence and use:} Prop 6.9, Step 6

\emph{Asymptotic justification:} power vs log

\textbf{Condition c14.} Fix \(\varepsilon_{\mathrm{FS}}=1/16\) and the
absolute constant \(c_{\mathrm{FS}}\ge1\) of {[}FS, Lemma 2.2{]} as
specified above. Require, for every
\(L\ge L_{14}(\sigma,c_{\mathrm{FS}})\),

\[\frac{3\log(192c_{\mathrm{FS}})}{4L}+\frac{\varepsilon_{\mathrm{FS}}}{4}+\frac38\bigl(\eta+\tau_0+\mathrm{disc}(1+\tau_0)\bigr)\le\frac1{32}.\]

\emph{Consequence and use:} \(\lvert S\rvert\le UVq^{-1/32}\) for every
non-Type-I cell of each item-3 block, uniformly over \(q=k/(k,j)\) with
\(\log q\ge L/3\) (c15); moreover \(\xi\le1/24\); §7.4.

\emph{Asymptotic justification:} left side
\(\to\varepsilon_{\mathrm{FS}}/4=1/64<1/32\).

\textbf{Condition c15.}

\[\frac{L-\log2-20\log L}{2+\tau_0}-\log2-24\log L\ge\frac L3\]

\emph{Consequence and use:} \(\log q_{\min}(1+\tau_0)\ge L/3\):
\(\log q\ge L/3\) for all \((k,j)\) of central blocks with
\(0\le\theta\le1+\tau_0\); (7.0), §7.1, Lemma 7.2, §7.4; with c4, c17
and c24 (\(\ell_{\max}\ge2\), so \(\xi\le2\tau_0<\frac1{12}\)),
\(U,V>q^{1/2-\xi}\ge e^{5L/36}\ge2\) in §7.4

\emph{Asymptotic justification:} left \(\sim L/2\)

\textbf{Condition c16.}

\[(\frac16-2\tau_0)\frac{L-\log2-20\log L}{5/3+\tau_0}\ge248\log L+2\lvert\log c_1\rvert\]

\emph{Consequence and use:} \(A_w^2\le X\) at
\(\theta\le\frac23+\tau_0\); superseded by c23, no longer used

\emph{Asymptotic justification:} left \(\sim L/10\)

\textbf{Condition c17.}

\[2\eta+\mathrm{disc}(1+\tau_0)\le\tau_0\]

\emph{Consequence and use:} window landing of index-\((1,\ell)\) cells;
\(\xi\le2\tau_0\) in §7.4

\emph{Asymptotic justification:}
\(\mathrm{disc}(1+\tau_0)\cdot\frac L{\log L}\to128<200\), and
\(3\eta>2\eta\)

\textbf{Condition c18.}

\[\frac{L-21\log L}{L^{11/12+\sigma}+\log4}-1>1+\tau_0\]

\emph{Consequence and use:} Prop 8.1, junction remark only (not used)

\emph{Asymptotic justification:} left \(\to\infty\)

\textbf{Condition c19.}

\[\frac12\delta_M\ge2\eta+\mathrm{disc}(1+\tau_0)\]

\emph{Consequence and use:} (7.1): \(\alpha_i\ge\frac{\delta_M}2+\eta\)
in item 7; no \((\ell_1,\ell_2\ge2)\) cells there;
\(\ell\le\ell_{\max}\) for \((1,\ell)\) cells; Lemma 7.1, Prop 8.1

\emph{Asymptotic justification:} left
\(\asymp(\log L)^{-1-\varepsilon_0}\), right
\(\ll L^{-7/12+2\sigma}+\frac{\log L}L\)

\textbf{Condition c20.}

(i) \(L^{11/12+\sigma}-\log4>20\log L\); (ii)
\(L+2\log a-\log4>20\log L\)

\emph{Consequence and use:} (i) \(K_{\mathrm{cut}}/4>L^{20}\); (ii)
\(a^2H/2>L^{20}\); Lemma 5.5 (containment of the large blocks);
\(M\ge16\) in Lemma 6.23(b1); \(K\ge K_{\mathrm{cut}}/4>L^{20}\ge16\)
(Lemma 6.18)

\emph{Asymptotic justification:} power vs log

\textbf{Condition c21.}

\(\frac12e^{\frac12L^{11/12+\sigma}}\ge\kappa'_fL^{408}\),
\(\kappa'_f=\max\bigl(\frac1{c_0}(\frac{C_0C^{\mathrm{sat}}_f}{c_2})^3,\ C_0(\frac{C^{\mathrm{sat}}_f}{c_2})^2,\ c_0^{-2},\ C_0^{-2}\bigr)\)

\emph{Consequence and use:} \((z^*)^3\le c_0X\), \(C_0X\le B_w'^2\),
\(c_0X,C_0X\ge X^{1/2}\); Lemma 6.23(b2) (and \(B'_w\ge1\) in (b1))

\emph{Asymptotic justification:} exponential vs power

\textbf{Condition c22.}

\[\frac{\delta_M}6L\ge\log\frac32\]

\emph{Consequence and use:} \(q^{\delta_M/2}\ge\frac32\) for
\(\log q\ge L/3\): \(N_i\ge3\) in {[}BG{]}; §7.1

\emph{Asymptotic justification:} \(\delta_ML\to\infty\)

\textbf{Condition c23.}

\[(\frac16-2\tau_0)\frac{L-\log2-20\log L}{5/3+\tau_0}\ge260\log L+\kappa_f\]

\emph{Consequence and use:} \(A_w\le B'_w\) and \(A_w^2\le c_0X\) for
all central blocks with \(0\le\theta\le\frac23+\tau_0\) (worst case
\(\theta=\frac23+\tau_0\)); Lemma 6.23(b2), §7.2

\emph{Asymptotic justification:} left \(\sim L/10\)

\textbf{Condition c24.}

\[L\ge200\]

\emph{Consequence and use:} \(L\ge86\) (Lemma 8.0, hence c11);
\(L-\log2-20\log L>0\); \(\log2K\le L+20\log L+2\log2\le2L\) in the
central band ((H2) of Prop 6.9; Lemmas 5.9, 5.10, 6.16, 7.1; §7.1; Prop
6.19); the multiplicities of Lemma 8.0 (Lemmas 5.5, 5.6, 5.10, 5.11,
7.2, §7.4); \(20\log L\le0.96L\) (so \(1/\Delta_a\le1.6L\));
\(\frac14(L-\log2-20\log L)\ge L/9\); \(\delta_M\le\frac12\),
\(\ell_{\max}\ge2\); Lemmas 5.4, 6.23, Cor 6.20, Prop 6.24, §§7.1--7.4

\emph{Asymptotic justification:} each implied inequality holds at
\(L=200\) and has increasing difference for \(L\ge200\)

\textbf{Condition c25.}

\[(\log L)^5\le L\]

\emph{Consequence and use:} Prop 6.9, Step 3

\emph{Asymptotic justification:} power vs log

\textbf{Condition c26.}

\[(\frac12-\eta)\frac L3>\log2\]

\emph{Consequence and use:} \(q^{1/2-\eta}>2\) for \(\log q\ge L/3\):
\(N_i<q\) in {[}BG{]} (§7.1); \(2U,2V<q\) and
\(K_{\mathrm{FS}}=\lfloor2V\rfloor\le q\) in {[}FS, Lemma 2.2{]} (§7.4)

\emph{Asymptotic justification:} left \(\to\infty\)

\textbf{Condition c27.}

\[\frac12e^{\frac12L^{11/12+\sigma}}>\max\bigl(c_1,\frac{C^{\mathrm{sat}}_f}{c_2}\bigr)L^{136}\]

\emph{Consequence and use:} \(A_w<1\) when \(M\le1\), and
\(C^{\mathrm{sat}}_fL^{12}\le B_w\); Lemma 6.23(c)

\emph{Asymptotic justification:} exponential vs power

\textbf{Condition c28.}

\[\frac12e^{\frac12L^{11/12+\sigma}}\ge\max\bigl(\frac{L_2}{c_0},\frac{L_2^4}{C_0^2}\bigr)\]

\emph{Consequence and use:} \(x^\flat\ge L_1\) (from \(c_0X\ge L_2\))
and \(\log\frac{C_0X}{s'P_1}\ge\frac14\log X\) (from
\(C_0^{1/2}X^{1/4}\ge L_2\)); §7.3

\emph{Asymptotic justification:} exponential vs power

\textbf{Lemma 11.3 (existence of \(H_0\)).} For every admissible
irreducible \(f\), every \(\sigma\in(0,\frac1{100})\) and every
\(\varepsilon_0>0\) there is \(L^*=L^*(f,\sigma,\varepsilon_0)\) such
that c1--c28 hold for every \(L\ge L^*\). Consequently
\(H_0(f,\sigma,\varepsilon_0)=\frac12e^{L^*}\) is a valid threshold: for
\(H\ge H_0\), \(L=\log2H\ge L^*\), and every statement of §§3--10 proved
``for \(H\ge H_0\)'' holds.

\emph{Proof.} Each of c1--c28 has the form \(F_i(L)\ge G_i(L)\) (or
\(>\)), with \(F_i,G_i\) explicit functions of \(L\) built from \(L\),
\(\log L\), \(\log\log L\), \(\eta\), \(\delta_M\), \(\tau_0\),
\(\mathrm{disc}(1+\tau_0)\), \(e^{\frac12L^{11/12+\sigma}}\) and fixed
positive \(f\)-constants or absolute constants. In each case
\(F_i(L)-G_i(L)\) is positive for all large \(L\), for the reason given
in its \emph{Asymptotic justification} entry: either
\(F_i/G_i\to+\infty\) with \(G_i>0\) (c3, c4, c5, c19, and the
conditions of type \emph{exponential vs power} or \emph{power vs log}),
or \(F_i-G_i\to+\infty\) (c1, c2, c7--c9, c11, c15, c16, c18, c20, c22,
c23, c26), or \(F_i-G_i\) tends to the positive constant \(\frac1{64}\)
(c14), or \((F_i-G_i)L/\log L\to+\infty\) (c17:
\(F_{17}-G_{17}=\tau_0-2\eta-\mathrm{disc}(1+\tau_0)=\eta+(72+o(1))\log L/L\));
c24 is the numerical condition \(L\ge200\). These limits follow from the
elementary facts \(L^{-\alpha}(\log L)^\beta\to0\) (\(\alpha>0\)),
\(L^\beta e^{-cL^\alpha}\to0\) (\(c,\alpha>0\)), \(\eta\to0\),
\(\tau_0\to0\), \(\delta_M\to0\), \(\tau_0/\delta_M^2\to0\),
\(\delta_ML\to\infty\),
\(\eta\delta_M^2L=L^{5/12+2\sigma}(\log L)^{-2-2\varepsilon_0}\to\infty\)
(for every \(\sigma\ge0\)), and
\(\mathrm{disc}(1+\tau_0)\,L/\log L\to128\) (numerator \(\sim64\log L\),
denominator \(\sim L/2\)). In each case there is \(L_i\) with
\(F_i(L)\ge G_i(L)\) (resp. \(>\)) for all \(L\ge L_i\); take
\(L^*=\max_{1\le i\le28}L_i\). For c24 take \(L_{24}=200\); the
inequalities it is said to imply hold at \(L=200\)
(e.g.~\(20\log200=105.97\le0.96\cdot200\);
\(5\cdot200-6.2-180\log200=40.1>0\)) and their differences are
increasing for \(L\ge200\). \ensuremath{\blacksquare}

\emph{Remarks.} (1) The thresholds are not needed for the final
statement when \(16\le H<H_0\): those finitely many \(H\) are absorbed
into the implied constant of Theorem 2. (2) A numerical evaluation of
the \(L_i\) for sample values of \(\sigma,\varepsilon_0\) and of the
\(f\)-constants is a diagnostic only, not part of the proof.

\emph{Effectivity.} For fixed computable auxiliary choices and
parameters and effective constants in the cited estimates, the
elementary threshold comparisons give an effective upper threshold in
principle. For instance, \(L^{-a}(\log L)^b\) is eventually decreasing
for \(a>0\), and \(L^b\exp(-cL^a)\) is eventually decreasing for
\(a,c>0\); explicit larger thresholds can be chosen for these
comparisons. This is a mathematical observation about the estimates, not
an extraction of an algorithm from the formal proof. The constants
\(C_f\), the witness \(c_{\mathrm{FS}}\) of {[}FS, Lemma 2.2{]} and the
implied constant of {[}NT{]} have not all been numerically evaluated
here, and no global numerical \(H_0\) is claimed.

\subsection{Appendix A. External theorem statements
used}\label{appendix-a.-external-theorem-statements-used}

The four numbered literature inputs {[}NT{]}, {[}MM{]}, {[}BG{]},
{[}FS{]} correspond respectively to the explicit formal propositions
\texttt{g9s\_E\_NT\_r}, \texttt{g9s\_E\_MM\_r}, \texttt{g9s\_E\_BG\_r},
\texttt{g9s\_E\_FS\_integer\_r}. Their formal versions are restricted to
the forms used: two coprime polynomials and a fixed-polynomial threshold
for NT; prime fields with a rational simple pole and coprime numerator
and denominator for MM; integer lengths at least 3 and below the modulus
for BG; integer cutoff and fixed exponent \(1/16\) for FS. The classical
facts below are not a fifth external proposition. The final statement
assumes these four propositions, as described in the verification
section.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{{[}NT{]}} M. Nair and G. Tenenbaum, \emph{Short sums of
  certain arithmetic functions}, Acta Math. \textbf{180} (1998),
  Corollary 3, p.~126. Used in Prop 4.2.
\item
  \textbf{{[}MM{]}} C. J. Moreno and O. Moreno, \emph{Exponential sums
  and Goppa codes I}, Proc. AMS \textbf{111} (1991), Theorem 2, p.~524.
  Used in Lemmas 5.8 and 6.15. Statement: let \(\mathbb F_q\) have
  characteristic \(p\), let \(\psi\) be a nontrivial additive character
  of \(\mathbb F_q\), and let \(R=F/G\) with \(F,G\in\mathbb F_q[x]\)
  and \(G\ne0\) satisfy \(R\ne h^p-h\) for every
  \(h\in\overline{\mathbb F}_q(x)\). Then
  \(|\sum_{x\in\mathbb F_q,\,G(x)\ne0}\psi(R(x))|\le(\max(\deg F,\deg G)+s^*-2)q^{1/2}+\delta\).
  Here \(s\) is the number of distinct roots of \(G\) in
  \(\overline{\mathbb F}_q\), \(s^*=s\) and \(\delta=1\) if
  \(\deg F\le\deg G\), and \(s^*=s+1\) and \(\delta=0\) otherwise.
\item
  \textbf{{[}BG{]}} J. Bourgain and M. Z. Garaev, \emph{Kloosterman sums
  in residue rings}, Acta Arith. \textbf{164} (2014), 43--64, Theorem 3,
  p.~44 (quoted in §7.1). Used in Lemma 7.2, only in the range
  \(2\le N_i\le m\) (here \(3\le N_i<q\)), in which its proof
  (pp.~50--51, through {[}BG, Thm 1{]}) is valid as written; see §7.1.
  The bound is uniform in \(k_1,k_2\), which grow with \(H\) here.
  {[}BG, Thm 1{]} rests on {[}BG, Lemma 3{]}, which is due to
  \textbf{{[}Ka{]}} A. A. Karatsuba, \emph{Analogues of Kloosterman
  sums}, Izv. Math. \textbf{59} (1995), 971--981 (the lemma on p.~972
  requires \(X_j\ge3\), and here \(X_j=N_i\ge3\)). The auxiliary
  \(N_i\ge3\) restriction and the reconstruction of a numerical exponent
  in §7.1 concern the author's use of {[}Ka{]}, not hypotheses
  explicitly stated in {[}BG, Lemma 3{]}.
\item
  \textbf{{[}FS{]}} É. Fouvry and I. E. Shparlinski, \emph{On a ternary
  quadratic form over primes}, Acta Arith. \textbf{150} (2011),
  285--314, Lemma 2.2 in the published paper (Lemma 2 in the authors'
  version dated 24 November 2010). For every \(\varepsilon>0\), every
  integer \(q\ge1\), and every real \(K\) with \(1\le K\le q\), the
  number \(J_K(q)\) of ordered quadruples
  \((n_1,\ldots,n_4)\in([1,K]\cap\mathbb Z)^4\) satisfying
  \((n_1n_2n_3n_4,q)=1\) and
  \(\bar n_1+\bar n_2\equiv\bar n_3+\bar n_4\pmod q\) is
  \(\ll_{\varepsilon}(K^{7/2}q^{-1/2}+K^2)q^{\varepsilon}\); the implied
  constant depends only on \(\varepsilon\). Used in §7.4 with
  \(\varepsilon=\varepsilon_{\mathrm{FS}}=1/16\). The proof in {[}FS{]}
  describes its result as an extension of Garaev's lemma and follows the
  argument of \textbf{{[}HB{]}} D. R. Heath-Brown, \emph{Almost-primes
  in arithmetic progressions and short intervals}, Math. Proc. Cambridge
  Philos. Soc. \textbf{83} (1978), 357--375, pp.~367--368; no unverified
  precise statement is attributed here to {[}HB{]}.
\item
  \textbf{Classical facts.}

  \begin{itemize}
  \tightlist
  \item
    Chebyshev's bound \(\pi(t)\le2t/\log t\) for \(t\ge2\) (e.g.~from
    Rosser--Schoenfeld, \(\pi(t)<1.26\,t/\log t\) for \(t>1\)).
  \item
    Mertens' theorems \(\sum_{p\le x}1/p=\log\log x+O(1)\),
    \(\prod_{p\le x}(1-1/p)^{-1}\asymp\log x\); and, for the fixed
    modulus \(|D_0|\),
    \(\sum_{p\le x,\ \chi_{D_0}(p)=1}1/p=\frac12\log\log x+O_f(1)\)
    (Dirichlet--Mertens in progressions; used for the split primes in
    Proposition 6.19). The prime number theorem in progressions modulo
    \(|D_0|\) (natural-order products, Lemma 2.2(d)).
  \item
    The number of powerful integers \(\le t\) is \(\ll t^{1/2}\) (Lemma
    6.23(d)).
  \item
    Hensel's lemma; the divisor bound \(\tau(n)=n^{o(1)}\).
  \item
    The planar Hermite bound \(\lambda_1^2\le\frac2{\sqrt3}\det\Lambda\)
    (Hermite's constant \(\gamma_2=2/\sqrt3\); Lemma 6.18).
  \item
    Binary quadratic forms: for \(\Delta<0\),
    \(|\mathrm{Aut}^+(Q_h)|=w_h\in\{2,4,6\}\); for \(\Delta>0\)
    nonsquare, \(\mathrm{Aut}^+(Q_h)=\{\pm\gamma_0^n:n\in\mathbb Z\}\)
    with \(\gamma_0\) built from the least positive solution of
    \(T^2-\Delta U^2=4\) (§10; Gauss, Lagrange --- e.g.~D. A. Buell,
    \emph{Binary Quadratic Forms}, Springer 1989, Ch. 3).
  \end{itemize}

  Pólya--Vinogradov is not used (Lemma 3.2 uses the trivial character
  bound). Weil's bound enters only through {[}MM{]}.
\end{enumerate}

\subsection{References}\label{references}

\begin{itemize}
\tightlist
\item
  \textbf{{[}BG{]}} J. Bourgain and M. Z. Garaev, \emph{Kloosterman sums
  in residue rings}, Acta Arithmetica \textbf{164} (2014), 43--64. DOI:
  10.4064/aa164-1-4.
\item
  \textbf{{[}BH{]}} P. T. Bateman and R. A. Horn, \emph{A heuristic
  asymptotic formula concerning the distribution of prime numbers},
  Mathematics of Computation \textbf{16} (1962), 363--367. DOI:
  10.1090/S0025-5718-1962-0148632-7.
\item
  \textbf{{[}Bu{]}} D. A. Buell, \emph{Binary Quadratic Forms: Classical
  Theory and Modern Computations}, Springer-Verlag, New York, 1989.
\item
  \textbf{{[}FG{]}} J. B. Friedlander and D. A. Goldston, \emph{Some
  singular series averages and the distribution of Goldbach numbers in
  short intervals}, Illinois Journal of Mathematics \textbf{39} (1995),
  no. 1, 158--180. DOI: 10.1215/ijm/1255986635.
\item
  \textbf{{[}FS{]}} É. Fouvry and I. E. Shparlinski, \emph{On a ternary
  quadratic form over primes}, Acta Arithmetica \textbf{150} (2011),
  285--314. DOI: 10.4064/aa150-3-5. (Lemma 2.2 in the published paper;
  Lemma 2 in the authors' version dated 24 November 2010:
  \url{https://www.imo.universite-paris-saclay.fr/~etienne.fouvry/Fou-Shpar-Ternary-form.pdf}.)
\item
  \textbf{{[}GS1{]}} D. A. Goldston and A. I. Suriajaya, \emph{The error
  term in the Cesàro mean of the prime pair singular series}, Journal of
  Number Theory \textbf{227} (2021), 144--157. DOI:
  10.1016/j.jnt.2021.03.004.
\item
  \textbf{{[}GS2{]}} D. A. Goldston and A. I. Suriajaya, \emph{A
  singular series average and the zeros of the Riemann zeta-function},
  Acta Arithmetica \textbf{200} (2021), 71--90. DOI:
  10.4064/aa200821-24-2.
\item
  \textbf{{[}HB{]}} D. R. Heath-Brown, \emph{Almost-primes in arithmetic
  progressions and short intervals}, Mathematical Proceedings of the
  Cambridge Philosophical Society \textbf{83} (1978), 357--375. DOI:
  10.1017/S0305004100054657.
\item
  \textbf{{[}HL{]}} G. H. Hardy and J. E. Littlewood, \emph{Some
  problems of `Partitio numerorum'; III: On the expression of a number
  as a sum of primes}, Acta Mathematica \textbf{44} (1923), 1--70.
\item
  \textbf{{[}Ka{]}} A. A. Karatsuba, \emph{Analogues of Kloosterman
  sums}, Izvestiya: Mathematics \textbf{59} (1995), no. 5, 971--981.
  DOI: 10.1070/IM1995v059n05ABEH000044.
\item
  \textbf{{[}MM{]}} C. J. Moreno and O. Moreno, \emph{Exponential sums
  and Goppa codes. I}, Proceedings of the American Mathematical Society
  \textbf{111} (1991), no. 2, 523--531. DOI:
  10.1090/S0002-9939-1991-1028291-1.
\item
  \textbf{{[}MS{]}} H. L. Montgomery and K. Soundararajan, \emph{Primes
  in short intervals}, Communications in Mathematical Physics
  \textbf{252} (2004), 589--617. DOI: 10.1007/s00220-004-1222-4.
\item
  \textbf{{[}NT{]}} M. Nair and G. Tenenbaum, \emph{Short sums of
  certain arithmetic functions}, Acta Mathematica \textbf{180} (1998),
  119--144. DOI: 10.1007/BF02392880.
\item
  \textbf{{[}Re1{]}} J. Reichardt, \emph{The pair singular series of a
  polynomial: an exact identity, its Dedekind zeta function, and the
  variance of prime values}, research preprint, 13 September 2026;
  \url{https://github.com/gewure/ulamnd} (directory research/paper-I;
  repository commit 45e2b085c67bbdf72bfe277c307dd68964b2ebb9, documented
  on 26 October 2026; repository dates are those recorded in Git
  metadata).
\item
  \textbf{{[}Re2{]}} J. Reichardt, \emph{The pair singular series of a
  polynomial II: zeros of Dedekind zeta functions in the second moment
  of prime values}, research preprint, 13 September 2026; DOI:
  10.5281/zenodo.22710733; \url{https://www.academia.edu/178733684}.
\item
  \textbf{{[}Re3{]}} J. Reichardt, \emph{The pair singular series of a
  polynomial III: the off-diagonal in Cesàro form}, research preprint,
  13 September 2026, revised 15 September 2026;
  \url{https://www.academia.edu/178733715} (author's collection:
  \url{https://independentresearcher.academia.edu/JasperReichardt}).
\item
  \textbf{{[}Re4{]}} J. Reichardt, \emph{The pair singular series of a
  polynomial IV: the second spectrum}, working draft, 13 September 2026;
  \url{https://github.com/gewure/ulamnd} (directory research/paper-IV;
  repository commit 45e2b085c67bbdf72bfe277c307dd68964b2ebb9, documented
  on 26 October 2026).
\item
  \textbf{{[}Re5{]}} J. Reichardt, \emph{The pair singular series of a
  polynomial V: the dilated pieces below \(H^{1/2}\)}, draft dated 1
  October 2026; \url{https://github.com/gewure/ulamnd}
  (research/paper-V/main.pdf; SHA-256
  dc16987996ae36bbb4aaae3798a5d9eabdd8c338b00bda2a0fcbf17657f50005;
  repository commit 45e2b085c67bbdf72bfe277c307dd68964b2ebb9, documented
  on 26 October 2026).
\end{itemize}

\end{document}